\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,graphicx,booktabs}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Singular limits of maximal Lyapunov exponents under arbitrary impulsive switching},
 pdfauthor={Haibo Lu},
 pdfkeywords={singular perturbation, impulsive switched system, Lyapunov exponent, averaging, product boundedness}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\alg}{alg}
\newcommand{\R}{\mathbb R}
\newcommand{\e}{\varepsilon}
\newcommand{\E}{\mathrm e}

\newcommand{\ds}{\,\mathrm ds}
\newcommand{\dr}{\,\mathrm dr}
\newcommand{\du}{\,\mathrm du}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\K}{\mathcal K}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\Ss}{\mathcal S}
\newcommand{\Rs}{\mathcal R}
\newcommand{\Ts}{\mathcal T}
\newcommand{\Ds}{\mathcal D}
\newcommand{\ls}{\lambda_\e}
\newcommand{\lb}{\bar\lambda}
\newcommand{\lt}{\widetilde\lambda}

\newcommand{\step}[1]{\par\noindent\textbf{#1.}\enspace}
\title[Singular limits under impulsive switching]{Singular limits of maximal Lyapunov exponents under arbitrary impulsive switching}
\author{Haibo Lu}
\thanks{Shanghai Institute of Technology.}
\date{December 24, 2026}
\begin{document}
\begin{abstract}
Does the maximal Lyapunov exponent of a switched linear slow--fast
system converge as the time-scale ratio vanishes? We assume Hurwitz
fast blocks and allow arbitrarily short dwells, resets and changes
of splitting. We construct two rational modes whose fast system
has zero growth rate per unit fast time at switching marks. Both slow
reductions, with and without intervening fast transitions, have
exponent $-1$. Yet in physical time the exponent has a cluster
interval containing both signs.
One rational mode with an idempotent reset and four rational modes
without resets yield the same interval. For bounded products of fast
flow--reset pairs we prove convergence and characterize the limit
by a norm and a Lipschitz function. With bounded reset products,
traces at marks over fixed horizons and individual spectral abscissae
determine the cluster interval. For rational data of variable
dimension, convergence is undecidable even with all cluster values
in $[-1/2,-1/4]$.
\end{abstract}
\maketitle
\section{Which growth rates survive the fast motion?}\label{sec:intro}

Suppose that the fast dynamics in each mode are exponentially stable.
As the time-scale ratio tends to zero, the fast variables have time
to relax during any dwell of fixed positive length. A reset before
relaxation can transfer a fast transient to the slow variables.
With no minimum dwell time, can the slow dynamics still predict
long-time growth?

Haidar, Chitour, Daafouz, Mason and Sigalotti~\cite[Sections 2--3]{HCDMS}
ask when the full system is exponentially stable or exponentially
unstable for every sufficiently small value of the parameter.
Their lower and upper bounds on the maximal Lyapunov exponent
involve two slow systems and have different hypotheses.
One system uses the fast equilibria at switches. The other allows
any finite sequence of fast motions and resets between slow motions.

We ask whether the exponent itself converges. We show that even when
the two slow systems have the same strictly negative exponent, the
full system can alternate infinitely often between exponential
stability and exponential instability as the parameter tends to zero.
In the counterexamples, fast transfers can have arbitrarily large
norms at switching times despite a zero exponential growth rate.

\subsection{Modes and signals}\label{sec:setup}
We use the model of \cite[Sections 1.1 and 2.1]{HCDMS}. Fix $d\ge2$ and let
$\K$ be a nonempty compact set of modes
$i=(\ell_i,P_i,\Lambda_i,R_i)$ with $1\le\ell_i<d$,
$P_i\in{\rm GL}_d(\R)$ and $\Lambda_i,R_i\in\R^{d\times d}$.
On a marked interval in mode $i$ we have
\begin{equation}\label{eq:original}
 \begin{aligned}
 \diag(I_{\ell_i},\e I_{d-\ell_i})P_i\dot X(t)&=\Lambda_i X(t)
       &&(t_{k-1}\le t<t_k),\\
 X(t_k)&=R_i X(t_k^-) .
 \end{aligned}
\end{equation}
The signal $\sigma$ specifies the marks $t_k$ and the mode on each
interval. The outgoing mode determines the reset. Intervals have
positive length, and marks are locally finite. A final interval may
last forever, with no reset. As in \cite[Section 1.1]{CDHMS}, a mark
triggers a reset even if the adjacent intervals have the same label.
We hold $\e>0$ fixed throughout each evolution.

Let $\Phi_\sigma^\e(t)$ map the initial state at time zero to the state
at time $t$, after the reset if $t$ is a mark. We study the maximal
Lyapunov exponent and its lower and upper limits
\begin{equation}\label{eq:question}
 \ls=\limsup_{t\to\infty}\frac1t\log\sup_\sigma\norm{\Phi_\sigma^\e(t)},
 \qquad
 \lambda_-=\liminf_{\e\downarrow0}\ls,\qquad
 \lambda_+=\limsup_{\e\downarrow0}\ls .
\end{equation}
We take the supremum separately for each $t$ and $\e$. At a fixed
$\e$, exponential stability means that some $C,\gamma>0$ satisfy
$\norm{\Phi_\sigma^\e(t)}\le C\E^{-\gamma t}$ for every $\sigma$
and $t\ge0$. We say that stability is \emph{eventual} if this
holds for each sufficiently small $\e$, with $C,\gamma$ allowed to
depend on $\e$, and \emph{uniform in $\e$} if one pair works for
all such $\e$. Exponential instability means that there exist a
signal $\sigma$, an initial state $x_0\ne0$ and $c,\delta>0$ such
that
\[
 \abs{\Phi_\sigma^\e(t)x_0}\ge c\E^{\delta t}\abs{x_0}
 \qquad\text{for all }t\ge0
\]
as in \cite[Definition 1]{HCDMS}.

To separate the time scales, write
\begin{equation}\label{eq:split}
 \begin{gathered}
 \Lambda_i P_i^{-1}=\begin{pmatrix}A_i&B_i\\ C_i&D_i\end{pmatrix},
 \\
 F_i=P_i^{-1}\begin{pmatrix}0&0\\ C_i&D_i\end{pmatrix}P_i,\qquad
 G_i=P_i^{-1}\begin{pmatrix}A_i&B_i\\0&0\end{pmatrix}P_i .
 \end{gathered}
\end{equation}
The first block has size $\ell_i$. The physical generator is
$F_i/\e+G_i$, and on the fast clock $s=t/\e$ it is $F_i+\e G_i$.
We assume, as in \cite[Assumption 1]{HCDMS}, that every $D_i$ is
Hurwitz. In Section~\ref{sec:grids} we also give trace and grid
estimates for general compact families of triples $(F_i,G_i,R_i)$
with bounded reset products.

\subsection{The two slow systems}\label{sec:slow}
With the slow part of $P_iX$ fixed at $x$, the fast equation has
equilibrium $X=J_i x$. Both reductions use the same equilibrium
graph and the same slow dynamics on it, given by
\begin{equation}\label{eq:slowdata}
 \begin{gathered}
 q_i=(I_{\ell_i}\ \ 0)P_i,\qquad
 J_i=P_i^{-1}\binom{I_{\ell_i}}{-D_i^{-1}C_i},\\
 \Pi_i=J_iq_i,\qquad M_i=A_i-B_iD_i^{-1}C_i .
 \end{gathered}
\end{equation}
In particular, $q_iJ_i=I_{\ell_i}$ and
$\E^{sF_i}\to\Pi_i$ as $s\to\infty$. A fast motion followed by its
reset and a slow motion followed by its reset give the respective maps
\begin{equation}\label{eq:letters}
 U_i(s)=R_i\E^{sF_i},\qquad L_i(t)=R_iJ_i\E^{tM_i}q_i
 \quad(s,t\ge0).
\end{equation}
Write $\Rs$ for the closure of the products of resets $R_i$ and
$\Ss$ for the closure of the products of $U_i(s)$, including $I$ in
both sets. We call the latter products \emph{fast products}.

The traditional reduction $\bar\Sigma$ of
\cite[Section 3.2]{HCDMS} has flow $\dot x=M_i x$ and jump
$x^+=q_jR_iJ_i x^-$ from mode $i$ to $j$. In the augmented reduction
$\widetilde\Sigma$ of \cite[Section 3.3]{HCDMS} the jump is
$x^+=q_j W R_iJ_i x^-$, with an independent $W\in\Ss$ at each mark.
Taking the closure leaves suprema over finite products unchanged.
We define the reduced exponents as in \eqref{eq:question}, using the
appropriate initial and terminal dimensions, and denote them by
$\lb$ and $\lt$, respectively. Let
$a=\max_{i\in\K}\alpha(M_i)$, where $\alpha$ is the spectral
abscissa. For any fixed $\tau>0$, imposing the same minimum dwell
time $\tau$ on \eqref{eq:original} and on $\bar\Sigma$ gives
$\lim_{\e\downarrow0}\lambda_{\e,\tau}=\bar\lambda_\tau$
\cite[Corollary 1]{HCDMS}. We impose no such restriction below.

A fast word $w$ consists of modes $i_1,\ldots,i_k$ with respective
durations $s_j>0$. Write $|w|=\sum_j s_j$ for its fast duration
and $U_w=U_{i_k}(s_k)\cdots U_{i_1}(s_1)$ for its transfer.
Following \cite[Section 3.3]{HCDMS}, we measure growth just after
resets, per unit fast time, by
\[
 \chi=\limsup_{S\to\infty}\frac1S\log\sup_{|w|=S}\norm{U_w}.
\]
With no minimum dwell time, the bounds of
\cite[Section 3.4, Theorems 1(ii) and 2(ii)]{HCDMS} are
\begin{equation*}\tag{\theequation a}\label{eq:priorbounds}
 \begin{aligned}
 \lb&\le\lambda_- &&\text{if products of $R_i$ and products of
 $R_i\Pi_i$ are bounded},\\
 \lambda_+&\le\lt &&\text{if $\chi<0$}.
 \end{aligned}
\end{equation*}
If $\chi<0$, then $R_i\Pi_i=0$ for every $i$
\cite[Remark 2]{HCDMS}. Both slow jumps vanish, so $\lb=\lt=a$.
We show in Section~\ref{sec:strict} that $\chi<0$ also implies
boundedness of $\Rs$. Thus both bounds in \eqref{eq:priorbounds}
apply and coincide.

Allowing observations between marks can change the fast exponent.
For $z\ge0$ let $\theta(z)$ be the exponent for $F_i+zG_i$ and
$R_i$, measured at arbitrary fast times as in \eqref{eq:question}.
If $\Rs$ is bounded, time rescaling and
\cite[Proposition 1]{HCDMS} give
\[
 \e\ls=\theta(\e)\longrightarrow\theta(0).
\]
For a fixed splitting without resets, Chitour et al.~\cite[Proposition 6]{CHMS} obtained the maximum of zero and the
exponent of the homogeneous switched fast block. Here an unfinished
flow at $z=0$ is uniformly bounded and preserves its slow coordinates.
Hence $\theta(0)=\max\{0,\chi\}$ (see \eqref{eq:scaledlimit}).

Thus $\chi>0$ implies $\ls\to+\infty$. Unbounded reset products
already imply $\ls=+\infty$ at each $\e>0$ (Section~\ref{sec:rates}).
For both $\chi<0$ and $\chi=0$ we have $\e\ls\to0$. The bounds in
\eqref{eq:priorbounds} settle the first case. What happens in
physical time when $\chi=0$?

\subsection{Oscillation, convergence and the cluster interval}\label{sec:results}
Convergence can fail even for two modes. We compute $\ls$ exactly
for small parameters and find an oscillation in $\log(1/\e)$
(Proposition~\ref{prop:exactq}).
\begin{theorem}\label{thm:osc}
There are two modes of \eqref{eq:original} with rational entries,
$d=56$, $\ell_i=28$, $P_i=I$ and a common $\Lambda_i$.
The fast block is Hurwitz, the idempotent resets generate a finite semigroup,
and $R_i\Pi_i=0$ for both modes. We have $\lb=\lt=-1$ and
\begin{equation}\label{eq:profile}
 \begin{aligned}
 \ls&=-\tfrac18 + P\left(\tfrac1{16}\log(1/\e)\right)
            +O\bigl(\e\log(1/\e)\bigr),\\
 P(\phi)&=\max_{u\ge0}
 \left(\E^{-u}\abs{\cos(\phi+u/8)}-\E^{-2u}\right).
 \end{aligned}
\end{equation}
The cluster set of $\ls$ is
$[\min P-1/8,\,1/8]$, with $\min P<1/8$.
\end{theorem}

The phase in \eqref{eq:profile} comes from fast durations
$s=\ell+u$, where $\ell=\log(1/\sqrt{\e})$. In the formula
for $\ls$, the envelope $\sqrt{\e}\,s\E^{-s}$ of a rotating term
equals the loss $s\E^{-2s}$ at $s=\ell$. The lower bound
uses periodic words obtained by subdividing such intervals.

We can obtain the same cluster interval with a single mode and a
fixed idempotent reset by varying only the impulse times
(Theorem~\ref{thm:timing}(1)). The supremum of periodic rates with
at most two distinct spacings differs from the full exponent by
$O(1/\ell)$. The spacings may depend on $\e$ and the desired
accuracy. For all sufficiently small $\e$, the supremum over
all positive constant spacings is $-1/8$.

The oscillation also occurs with continuous trajectories.
\begin{theorem}\label{thm:nojumps}
There are four rational modes with $d=112$, $\ell_i=56$ and
$P_i=R_i=I$. They have a common equilibrium graph, Hurwitz fast
blocks and $\lb=\lt=-1$. For $\ell=\log(1/\sqrt{\e})$ they satisfy
\begin{equation}\label{eq:continuousprofile}
 \ls=-\tfrac18+P(\ell/8)+O(\ell^{-1/2}).
\end{equation}
In fast time $s$, the homogeneous switched system
$v'=D_{i(s)}v$ on $\R^{56}$ has maximal Lyapunov exponent zero.
\end{theorem}

For the lower bound, rapid alternation approximates the motion on
a neutral subspace of the mean of two Hurwitz matrices. For the
upper bound, we expand the perturbed flow in products with
projections. The absolute values of the complex weights factor
into a Poisson density and an exponential term
(Section~\ref{sec:sumgaps}).

In all three examples $\chi=0$ and the reset products are bounded.
The maps $R_i\Pi_i$ vanish in the impulsive examples and equal a
common projection in Theorem~\ref{thm:nojumps}. Thus all three
satisfy the hypotheses of \cite[Theorem 1(ii)]{HCDMS} but fall
outside the strict hypothesis of \cite[Theorem 2(ii)]{HCDMS}.
If we require boundedness of the fast products themselves,
the physical exponent always converges.

\begin{theorem}\label{thm:summary}
If $\Ss$ is bounded then $\ls$ has a finite limit $\lambda_*$ and
\begin{equation}\label{eq:order}
 a\le\lb\le\lt\le\lambda_* .
\end{equation}
Each of the last two inequalities can be strict.
For every $r>\lambda_*$ there are $C,\e_0>0$ such that
$\norm{\Phi_\sigma^\e(t)}\le C\E^{rt}$ for every $t\ge0$, every signal
and $0<\e<\e_0$. Conversely, a bound of this form for any finite $r$
requires $\Ss$ to be bounded.
\end{theorem}

Why can the limit exceed even $\lt$? In the augmented system
a fast word of duration $S$ costs no physical time. In the full
system it takes time $\e S$. Even as $\e S\to0$ with $S\to\infty$,
a change of order $\e S$ in the transfer can affect the growth
rate per unit physical time.

In Theorem~\ref{thm:contact} we characterize $\lambda_*$ as the
infimum of the rates $b\ge a$ for which a norm $N$ satisfies three
conditions. The first two are $\norm{U_i(s)}_N\le1$ and
$\norm{L_i(t)}_N\le\E^{bt}$ for every $i$ and $s,t\ge0$, in the
operator norm induced by $N$. For the third, let $Y_w(z)$ be the transfer along a fast word
with generators $F_i+zG_i$. Take any limit $(U,D)$ of the pairs
$(Y_w(0),Y_w'(0)/|w|)$ as $|w|\to\infty$. Whenever
$N(Ux)=N(x)=1$, the right derivative of $N(Ux+hDx)$ at $h=0$
must be at most $b$.

To prove necessity, we average over the positions of a short window
in a long fast word (Lemma~\ref{lem:slide}). A Lipschitz function
allows us to test one dwell at a time without changing the infimum
(Theorem~\ref{thm:potential}).

Suppose that $\Rs$ is bounded. Consider a chain of subspaces from
$0$ to $\R^d$, each invariant under all products $R_iZ_1\cdots Z_k$
with $k\ge0$ and $Z_j\in\{F_i,G_i\}$ for the same mode $i$
as in \eqref{eq:algebra}. By Theorem~\ref{thm:flags}(2), $\ls$
converges if fast products are bounded on every successive quotient
of this chain.

In two classes we can identify the limit more directly. For a fixed
splitting without resets, Chitour, Haidar, Mason and
Sigalotti~\cite[Assumption 7 and Theorem 9]{CHMS} assumed uniform
exponential stability of the homogeneous switched fast system.
They obtained a lower bound from periodic responses with the slow
state held fixed. We prove that this bound is exact
(Theorem~\ref{thm:periodic}).

The second class comes from structurally aligned perturbations of
switched differential-algebraic equations \cite[Definition 7]{THMS}.
For finite families without external resets,
\cite[Theorem 1.2 and Corollary 2.3]{Aligned} gives the limit for
mode-dependent relaxation rates tending to infinity.
In Theorem~\ref{thm:aligned} we take rates $c_i/\e$ with
$\inf_i c_i>0$ and assume $F_i=c_i(\Pi_i-I)$ and
$G_i=\Pi_iG_i\Pi_i$. We allow compact families with external
resets whose products are bounded.

What remains true when only the reset products are bounded? For
a fixed physical horizon $T$, we estimate $\ls$ to within $C_d/T$
uniformly in $\e$ (Theorem~\ref{thm:horizon}). We use the spectral
abscissae of the individual generators and the traces of products
ending at marks by time $T$, with no bound on the number of marks.
For a word ending with a reset at physical time $t_w$, write
$Y_w=Y_w(\e)$. The empty word has $Y_w=I$ and $t_w=0$.
For finite $\lb$, Corollary~\ref{cor:horizon} gives
\[
 \lim_{\e\downarrow0}\ls=\lb
 \quad\Longleftrightarrow\quad
 \lim_{\e\downarrow0}\left(\sup_{0\le t_w\le T}
       \E^{-\lb t_w}\abs{\tr Y_w}\right)=d
       \quad\text{for every fixed }T>0 .
\]

Grids over increasingly long intervals of fast time determine the
entire cluster interval and give exact tests for eventual exponential
stability even when $\lambda_+=0$ (Theorem~\ref{thm:grid} and
Corollary~\ref{cor:sign}). The tests involve unbounded integer
quantifiers. For rational data of variable dimension, convergence
is undecidable even if all cluster values are known to lie in
$[-1/2,-1/4]$ (Theorems~\ref{thm:boundeddecision} and~\ref{thm:timing}).

\step{Organization}
In Section~\ref{sec:products} we compare the two reductions by
closing products into cycles. Section~\ref{sec:osc} computes the
exponent in Theorem~\ref{thm:osc}. Appendices~\ref{sec:nojumps}
and~\ref{sec:timing} adapt that construction to continuous
trajectories and to a single mode. In Section~\ref{sec:contact}
we use first variations to prove convergence under product
bounds. Section~\ref{sec:reduction} examines equality in
\eqref{eq:order}. Section~\ref{sec:grids} recovers both endpoints
without assuming bounded fast products. Section~\ref{sec:decision}
shows why the resulting tests need not yield decision algorithms.

\step{Conventions and notation}
All spaces are real. Vectors are columns and covectors are rows.
We use Euclidean norms and their induced matrix norms unless a
different norm is specified. We write $\rho$ for spectral radius,
$E_{ij}$ for a matrix unit and $\tr$ for trace. Products act from
right to left, the empty product is $I$, and $\log 0=-\infty$.
A family is product bounded if the norms of all its finite products
have a common bound. Limits and suprema may take extended real values,
and the supremum of the empty set is $-\infty$.
{}
\section{Growth of products ending at marks}\label{sec:products}

A signal can repeat any finite sequence of dwells ending at a mark,
including the last reset. It can also stay in one mode indefinitely.
We use these two possibilities to compare the full exponent with the
reduced exponents. At a mark the distinction between the full state
and its slow coordinates will matter.

\subsection{Periodic rates and bounds on products}\label{sec:rates}
For a nonempty bounded family of generator and reset pairs $(H_i,R_i)$,
a \emph{completed word} is a finite product
\begin{equation}\label{eq:completed}
 Y=R_{i_k}\E^{s_k H_{i_k}}\cdots R_{i_1}\E^{s_1 H_{i_1}},
 \qquad |w|=s_1+\cdots+s_k,\qquad s_j>0 .
\end{equation}
We also allow the empty word at time zero. A general transition is a
completed word followed by one flow without a reset, possibly of length
zero. In suprema at a fixed positive time we may admit zero lengths in
a finite word by taking limits, shortening a positive interval to keep
the total time unchanged.

Write $\lambda$ for the maximal exponent of this family, defined
as in \eqref{eq:question}. If $\Rs$ is unbounded, the supremum of
transition norms is infinite
at every positive time. Indeed, in the limit we may follow any
string of instantaneous resets by the same invertible flow of the
prescribed duration. If $\Rs$ is bounded by $K_R\ge1$, we use
the norm
\begin{equation*}\tag{\theequation a}\label{eq:resetnorm}
 \abs x\le N_R(x)\coloneqq\sup_{W\in\Rs}\abs{Wx}\le K_R\abs x .
\end{equation*}
In $N_R$ every reset is nonexpansive and a flow of duration $s$
has norm at most $\E^{s\sup_i\norm{H_i}_{N_R}}$. Thus $\lambda$
is finite.
The impulsive Berger--Wang formula
\cite[Theorem 1]{CDHMS}, also stated in \cite[Lemma 1]{HCDMS},
then gives, for zero minimum dwell time,
\begin{equation}\label{eq:bw}
 \lambda=\max\left\{\sup_i\alpha(H_i),\
              \sup_{w:\,|w|>0}\frac{\log\rho(Y)}{|w|}\right\}.
\end{equation}
For bounded $\Rs$, $\lambda<0$ is equivalent to exponential
stability and $\lambda>0$ to exponential instability in the sense
of Section~\ref{sec:setup} \cite[Corollary 1]{CDHMS}.
In the positive case either a mode without marks or a periodically
repeated completed word suffices. In the latter case, take the real
invariant line or plane of a multiplier of modulus greater than one.
Every prefix is injective there since the period map is. On the
unit sphere of this subspace the norm of the evolving state has a
positive minimum over one period, by compactness of each closed
flow interval with both values at a mark included. Thus growth at
the endpoints yields the required bound for all times.
We use \eqref{eq:bw} for $H_i=F_i/\e+G_i$ and $H_i=F_i+zG_i$.

For products with different durations, including zero, we will use a
norm obtained by grouping factors. For a nonempty bounded set
$\mathcal P$ of square matrices of the same size, the discrete
Berger--Wang formula \cite[Theorem IV]{BW} gives
\begin{equation*}\tag{\theequation a}\label{eq:discretebw}
 \widehat\rho(\mathcal P)
 =\lim_{k\to\infty}\sup_{Y\in\mathcal P^k}\norm{Y}^{1/k}
 =\limsup_{k\to\infty}\sup_{Y\in\mathcal P^k}\rho(Y)^{1/k}.
\end{equation*}
Here $\mathcal P^k$ consists of all products of length $k$, and
$\widehat\rho$ denotes the joint spectral radius.

\begin{lemma}\label{lem:norm}
Let $b_0\in\R$ and let $\Ts$ be a family of pairs $(Y,t)$ of matrices and nonnegative
durations on a fixed finite-dimensional space. In products, multiply
the matrices and add the durations. Suppose all products of total
duration at most $1$ are bounded, and for every $c>b_0$,
\[
 \sup_{(Y,t)\in\Ts,\, t\ge1}\E^{-ct}\norm{Y}<\infty .
\]
If every product $(Y,t)$ satisfies $\rho(Y)\le\E^{b_0 t}$, then for
each $b>b_0$ there is a norm $N$ with
$\norm{Y}_N\le\E^{bt}$ for every $(Y,t)\in\Ts$.
\end{lemma}
\begin{proof}
Fix $b_0<c<b$. We multiply each factor by $\E^{-ct}$ and group
successive factors until the duration first reaches $1$, then
start a new group. In each complete group the prefix before the last
factor has duration less than $1$. The short-product bound controls
this prefix, and the two duration bounds together control the
discounted last factor. Thus the family of complete groups is bounded.

If the family of complete groups is nonempty, every product of its
members has spectral radius at most $1$. By \eqref{eq:discretebw}
the joint spectral radius is at most $1$. Discounting at $b$ instead
of $c$ contributes at most $\E^{-(b-c)}$ per group, so the joint
spectral radius becomes strictly less than $1$. Hence these products
are bounded. The short-product bound covers the final incomplete
group, even when it is the entire product. We can therefore take
\[
 N(x)=\sup_{(Y,t)}\E^{-bt}\abs{Yx},
\]
where the supremum includes all products and the empty product.
Indeed, for $(A,s)\in\Ts$ each pair $(YA,t+s)$ occurs in the
supremum, so $N(Ax)\le\E^{bs}N(x)$.
\end{proof}

\subsection{An isolated dwell}\label{sec:single}
To use \eqref{eq:bw} for the full system, we need the individual
spectral abscissae and the limit of each flow. We also need a bound
valid for arbitrarily long final dwells. Write
$Z_i^\e(t)=\E^{t(F_i/\e+G_i)}$.
\begin{lemma}\label{lem:single}
Under the Hurwitz assumption,
\begin{align}
 \max_i\alpha(F_i/\e+G_i)&\longrightarrow a,\label{eq:alpha}\\
 \sup_{i,\,h\le t\le H}\norm{Z_i^\e(t)-J_i\E^{tM_i}q_i}
   &\longrightarrow0\qquad(0<h<H<\infty).\label{eq:slowlimit}
\end{align}
For every $r>a$ there are $C,\e_0>0$ such that
$\norm{Z_i^\e(t)}\le C\E^{rt}$ for all $i\in\K$, $t\ge0$ and
$0<\e<\e_0$. Also $\norm{\E^{s F_i}-\Pi_i}\le C\E^{-\gamma s}$
for all $i\in\K$ and $s\ge0$ with suitable $C,\gamma>0$.
\end{lemma}
\begin{proof}
In a fixed mode we suppress $i$ and write $P X=(x,y)$,
$K=D^{-1}C$ and $z=y+Kx$. The equations are
\begin{equation}\label{eq:xz}
 \dot x=Mx+Bz,\qquad
 \dot z=(D/\e+KB)z+KMx .
\end{equation}
The changes of coordinates and their inverses are uniformly bounded.
By compactness, both $\E^{sD}$ and, for small $\e$,
$\E^{s(D+\e KB)}$ satisfy a uniform bound $C_0\E^{-\gamma s}$.
Indeed, the spectral abscissae are uniformly negative. Reducing the
decay rate absorbs the fixed polynomial factor from triangularization.
In fast time at $\e=0$, $x$ is constant and $z$ has generator $D$,
which proves the last assertion.

For $r>a$ we have $\norm{\E^{tM}}\le C_r\E^{r' t}$ with $a<r'<r$.
Let $X_T=\sup_{0\le t\le T}\E^{-rt}\abs{x(t)}$. Variation of constants
in \eqref{eq:xz} gives
\begin{equation*}\tag{\theequation a}\label{eq:dwellest}
 \E^{-rt}\abs{z(t)}
 \le C\E^{-\gamma t/(2\e)}\abs{z(0)}+C\e X_T,\qquad
 X_T\le C\abs{x(0)}+C\e\abs{z(0)}+C\e X_T .
\end{equation*}
In the convolution for $X_T$ we use
$\int_0^t\E^{-(r-r')u}\du\le1/(r-r')$ for the term $C\e X_T$
in the bound for $z$. For the initial layer we bound the slow
kernel by one and use
$\int_0^t\E^{-\gamma u/(2\e)}\du\le2\e/\gamma$.
Absorbing $C\e X_T$ on the left gives a bound independent of $T$.
For unit initial data the integral for $x(t)-\E^{tM}x(0)$ is $O(\e)$
on bounded intervals. Together with the decay of the initial fast
component away from time zero, this proves \eqref{eq:slowlimit}.

The upper limit in \eqref{eq:alpha} is at most $a$ by the bound at
every $r>a$. For a mode attaining $a$, the characteristic determinant,
multiplied by $\e^{d-\ell}$, is
\[
 \det\begin{pmatrix}\xi I-A&-B\\-C&\e\xi I-D\end{pmatrix}
 \longrightarrow \det(-D)\det(\xi I-M)
\]
locally uniformly in $\xi$. Each root of the limit is approached by
roots of the determinants, which proves the reverse inequality.
\end{proof}

\subsection{Free fast motions and reduced exponents}\label{sec:pulses}
Between two slow intervals we can insert any fixed finite sequence
of fast motions in vanishing physical time. We use spectral radii
of finite products to obtain a lower bound that remains valid even
when $\Ss$ is unbounded.
\begin{definition}\label{def:beta}
Let $\Ts_0$ consist of the pairs $(L_i(t),t)$, $t\ge0$.
Let $\Ts_1$ also include $(U_i(s),0)$, $s\ge0$. For $j=0,1$ put
\begin{equation}\label{eq:beta}
 \beta_j=\max\left\{a,\ \sup_{(Y,t),\,t>0}
           \frac{\log\rho(Y)}{t}\right\},
\end{equation}
where the supremum is over finite products from $\Ts_j$. Set
$\beta_j=+\infty$ if a zero-duration product has spectral radius
greater than $1$.
\end{definition}
Durations add by definition, and $L_i(0)=\lim_{s\to\infty}U_i(s)$.
For $W\in\Ss$ we can read the slow coordinates after a dwell in
mode $i$ by using $q_iJ_i=I$ to obtain
\[
 q_j W L_i(t)J_i=q_j W R_iJ_i\E^{tM_i}.
\]
\begin{proposition}\label{prop:comparison}
One has $a\le\beta_0\le\beta_1\le\lambda_-$.
If $\{R_i\Pi_i\}$ is product bounded then $\lb=\beta_0<\infty$.
Otherwise $\lb=+\infty$. If $\Ss$ is bounded then $\lt=\beta_1<\infty$.
Under the respective boundedness assumptions, $\beta_j$ is the
infimum of the numbers $b\ge a$
for which some norm $N$ satisfies $\norm{Y}_N\le\E^{bt}$ for all
$(Y,t)\in\Ts_j$.
\end{proposition}
\begin{proof}
We first approximate each fixed product by a full trajectory.
We then estimate the two reduced systems, where the terminal
observation is in slow coordinates.

\step{Step 1. A lower bound for $\lambda_-$}
Fix a product $(Y,t)$ from $\Ts_1$. We use the following positive
physical durations in \eqref{eq:original}, with $s,u>0$.
\[
 \begin{array}{c|cccc}
 \text{factor}&U_i(s)&U_i(0)&L_i(u)&L_i(0)\\
 \hline
 \text{physical duration}&\e s&\e^2&u&\sqrt{\e}
 \end{array}
\]
The first two transfers converge by continuity on the fast clock,
and the third by \eqref{eq:slowlimit}. For $L_i(0)$, the physical
duration tends to zero while the fast duration tends to infinity.
By \eqref{eq:dwellest}, $z(\sqrt{\e})\to0$. The convolution
estimate in the proof of Lemma~\ref{lem:single} gives
$x(\sqrt{\e})=\E^{\sqrt{\e}M_i}x(0)+O(\e)\to x(0)$ for unit
initial data. Thus the completed product tends to $Y$ and its
physical duration to $t$. For $t>0$, periodic repetition and
continuity of $\rho$ give $\lambda_-\ge t^{-1}\log\rho(Y)$.
If $t=0$ and $\rho(Y)>1$, the spectral radius of the approximating
product exceeds one by a fixed margin while its physical period
tends to zero. Hence the rate diverges. Individual modes give $a$
by \eqref{eq:alpha}.

\step{Step 2. Norms for the reduced systems}
For $\Ts_0$ the zero-duration products consist of factors
$L_i(0)=R_i\Pi_i$. For $\Ts_1$ they belong to $\Ss$ because
$L_i(0)\in\Ss$. Under the respective boundedness assumptions
these products are uniformly bounded. Since
$\norm{L_i(t)-L_i(0)}\le Ct$ for $0\le t\le1$, all products of
duration at most $1$ are bounded.
Indeed, in the supremum norm over zero-duration products each short
factor has norm at most $1+C't$. For $t\ge1$ individual slow flows
satisfy a bound $C_r\E^{rt}$ for every $r>a$. We can absorb the
constant for each long factor into the rate, obtaining a finite
exponential bound for all products. Lemma~\ref{lem:norm} gives the
claimed infimum, since any admissible norm bounds the spectral radii.

\step{Step 3. Comparison in slow coordinates}
A reduced trajectory starts on the graph $J_i$, applies factors
$W L_i(t)$, and ends with a map $\E^{vM_l}q_l$ in the terminal
mode $l$. Here $W=I$ for the traditional reduction and $W\in\Ss$
for the augmented reduction. For $j=0,1$ the estimates at
$b>\beta_j$ thus bound the corresponding reduced exponent from
above. Conversely, by a cyclic permutation we can start any
positive-duration product with a slow factor. We group each string
of fast factors with the preceding slow factor. Closing the cycle with the initial $q_i$
gives a reduced periodic product with the same nonzero eigenvalues,
by the identity for $AB$ and $BA$. We obtain zero slow durations
by continuity. Since a constant mode already yields $a$, the
reverse bounds follow.

It remains to consider unbounded products of $R_i\Pi_i$.
For $k\ge2$ we have
\[
 (R_{i_k}\Pi_{i_k})\cdots(R_{i_1}\Pi_{i_1})
 = R_{i_k}J_{i_k}
    \left(\overleftarrow{\prod_{r=1}^{k-1}} q_{i_{r+1}}R_{i_r}J_{i_r}\right)q_{i_1},
\]
with the largest index on the left. The outer factors are uniformly
bounded, so unbounded products on the left imply unbounded middle
products. We realize each middle product as a limit by taking
arbitrarily short positive intervals before the last mode. We spend
the remaining time there without a reset. For fixed positive total
time the final slow flows have uniformly bounded inverses, so the
supremum of reduced transition norms is infinite.
\end{proof}

\subsection{The strict fast hypothesis}\label{sec:strict}
We now check why the bounds in \eqref{eq:priorbounds} coincide
when $\chi<0$. First we identify $\chi$ from Section~\ref{sec:slow}
with $\widetilde\lambda(\widehat\Sigma)$ of
\cite[Section 3.3, after (7)]{HCDMS}. The coordinate change at
zero parameter in \cite[Section 3.1]{HCDMS} is
\[
 T_i=\begin{pmatrix}I&0\\D_i^{-1}C_i&I\end{pmatrix}P_i,\qquad
 T_iF_iT_i^{-1}=\diag(0,D_i).
\]
For a word starting in $i_1$ and entering mode $j$ at the last mark,
the fast transfer in those coordinates is $T_jU_wT_{i_1}^{-1}$,
since the jump from $i$ to $l$ is $T_l R_i T_i^{-1}$.
These endpoint changes and their inverses are uniformly bounded.
The two exponents therefore agree. The first block row of $T_j$
is $q_j$, and the first block column of $T_i^{-1}$ is $J_i$,
which also recovers the two slow jumps of Section~\ref{sec:slow}.

If $\chi<0$, taking a single interval of increasing length gives
$R_i\Pi_i=\lim_{s\to\infty} U_i(s)=0$. Unbounded reset products would give
$\chi=+\infty$. Indeed, at any fixed fast duration $S>0$ we can let
all lengths except the first tend to zero. In the limit, the only flow
is the rightmost factor $\E^{S F_{i_1}}$, which has uniformly
bounded inverse. Thus $\chi<0$ implies bounded reset products and hence
bounded fast products on bounded time intervals. The assumptions of
\cite[Theorem 1(ii)]{HCDMS} and \cite[Theorem 2(ii)]{HCDMS}
are therefore both satisfied. Applying \eqref{eq:priorbounds} gives
\begin{equation}\label{eq:overlap}
 \chi<0\quad\Longrightarrow\quad
 \lb=\lt=\lambda_-=\lambda_+=a .
\end{equation}

There is also a short direct proof of the upper bound, with a
common prefactor. For sufficiently small $\delta>0$ the norm
\[
 N(x)=\sup_w \E^{\delta |w|}\abs{U_w x}
\]
is finite, since at large durations the fast products decay
exponentially and at bounded durations they are uniformly bounded.
We include the empty word. Then $\norm{U_i(s)}_N\le\E^{-\delta s}$. Fix $r>a$ and put
$k=\delta/\e+r$. By Lemma~\ref{lem:single} and variation of
constants from $F_i/\e$ we have
\[
 \E^{-rt}\norm{R_i Z_i^\e(t)}_N
 \le \E^{-kt}+ C\int_0^t\E^{-k(t-v)}\,dv
 =\E^{-kt}+\frac Ck(1-\E^{-kt})\le1
\]
for all sufficiently small $\e$. The integral uses the kernel
$U_i((t-v)/\e)G_i$ acting on $Z_i^\e(v)$. Multiplying and
including the last unfinished dwell gives $\lambda_+\le r$.
Now let $r\downarrow a$ and apply \eqref{eq:alpha}.

\subsection{Which fast products can the slow coordinates detect?}\label{sec:visible}
When $\chi=0$, fast products may be unbounded. The augmented
reduction observes only the slow coordinates after a fast word.
Which part of a fast product must we control to keep $\lt$ finite?

\begin{proposition}\label{prop:visible}
The exponent $\lt$ is finite if and only if
\begin{equation}\label{eq:visible}
 K_{\rm slow}=\sup_{i,j\in\K,\,W\in\Ss}\norm{q_j W R_i J_i}<\infty .
\end{equation}
In this case
\begin{equation}\label{eq:visiblebeta}
 \lt=\max\left\{a,\ \sup_{(Y,t),\,t>0}\frac{\log\rho(Y)}{t}\right\}
 \le\beta_1\le\lambda_- ,
\end{equation}
where the supremum uses products from $\Ts_1$. If in addition
$\chi\le0$, then $\lt=\beta_1$.
\end{proposition}
\begin{proof}
When \eqref{eq:visible} fails, a single augmented jump between two
fixed positive durations gives unbounded norms, since the slow flows
have uniformly bounded inverses at each of these durations. Thus
$\lt=+\infty$.

Assume \eqref{eq:visible}. We work on the span of states reachable
from a slow graph after a reset, modulo those invisible to all
subsequent slow observations. Set
\[
 E=\operatorname{span}_{W,i}\im(W R_i J_i),\qquad
 Z=E\cap\bigcap_{W,j}\ker(q_j W),\qquad V=E/Z ,
\]
with $W\in\Ss$ and $i,j\in\K$. Both spaces $E,Z$ are invariant
under $\Ss$ and the $L_i(t)$, and $L_i(t)Z=0$.

The classes of the columns of $W_2 R_iJ_i$ span $V$. By the
definition of $Z$, the rows of $q_jW_1$ induce functionals spanning
$V^*$. Choose a basis from each set. For $U\in\Ss$, a basis
class $[v]$ of a column and a basis functional $p$ induced by a
row, $p[Uv]$ is an entry of
\[
 q_j W_1 U W_2 R_iJ_i .
\]
Since $W_1 U W_2\in\Ss$, every such entry has modulus at most
$K_{\rm slow}$ by \eqref{eq:visible}. These fixed bases therefore
give a uniform bound on the induced fast products.

Every product of positive duration from $\Ts_1$ has image in $E$
and annihilates $Z$. Its nonzero spectrum therefore equals that
of its induced map on $V$. If $V=0$, all augmented jumps vanish
and \eqref{eq:visiblebeta} follows. Otherwise we apply the norm
argument of Proposition~\ref{prop:comparison} on $V$. This gives a
finite exponential bound and, for each $b$ above the maximum in
\eqref{eq:visiblebeta}, a norm bounding the induced products at
rate $b$.

At the first mark the slow state enters $V$ by
$x\mapsto[W R_iJ_i x]$. At entry into the terminal mode $j$ we
recover the slow state by $[v]\mapsto q_jv$. This map is well defined
since $I\in\Ss$ implies $Z\subseteq\ker q_j$. For $\abs{x}\le1$,
each functional in the chosen basis of $V^*$ has modulus at most
$K_{\rm slow}$ on $[W R_iJ_i x]$ by \eqref{eq:visible}. The same
bound holds for $\abs{q_j v}$ on the chosen basis of $V$.
Thus both maps are uniformly bounded, as are the initial and
final slow flows after discounting at $b$. Hence $\lt\le b$.
Conversely, grouping the fast factors after each slow factor around
a cycle gives the periodic lower bound as in
Proposition~\ref{prop:comparison}. This proves \eqref{eq:visiblebeta}.

If $\chi\le0$, no product of positive fast duration can have spectral
radius greater than one, by periodic repetition. By closure the same
holds throughout $\Ss$, which contains all zero-duration products
from $\Ts_1$.
\end{proof}

For comparison with \eqref{eq:visible}, consider Sections 3.3 and 4
of arXiv:2507.02446v3. There $\widehat{\mathcal F}$ consists of $I$
and all $U_w$ with strictly positive fast lengths. Its closure is
$\Ss$. The lifted family on the full space is
\[
 \widetilde{\mathcal R}
   =\{W R_i\Pi_i:i\in\K,\ W\in\widehat{\mathcal F}\}.
\]
Under the standing compactness and Hurwitz assumptions, with no
minimum dwell time, the first sentence of \cite[Lemma 5, p.~15]{HCDMS}
asserts
\[
 \sup_{k\ge1}\ \sup_{Y\in\widetilde{\mathcal R}^{\,k}}\norm Y=+\infty
 \quad\Longrightarrow\quad \lt=+\infty .
\]
For $\Sigma=\widetilde\Sigma$, (7) of that version measures growth
on the slow states, with jumps $q_j W R_iJ_i$. The following
example disproves the implication at $\chi=0$, outside the strict
hypothesis of \cite[Theorem 2(ii)]{HCDMS}.
\begin{example}\label{ex:visible}
In dimension three take one mode with $P=I$, slow variable $x$ and
fast variables $z_1,z_2$. Let
\[
 \begin{gathered}
 \dot x=-x,\qquad \e\dot z_j=-jz_j\quad(j=1,2),\\
 R(x,z_1,z_2)=(x,v,v),\quad v=x+4(z_1-z_2).
 \end{gathered}
\]
This singleton is compact, $D=\diag(-1,-2)$ is Hurwitz, $T=I$
and $\Pi(x,z_1,z_2)=(x,0,0)$. A second reset gives $(x,x,x)$,
which is fixed by $R$. Hence $R^n=R\Pi$ for every $n\ge2$ and
the reset semigroup is finite. For $q=(1\ 0\ 0)$
we have $qW=q$ for all $W\in\Ss$, so every augmented jump is the
identity and $\lb=\lt=-1$. On the reset image the fast transfer is
\[
 U(s)(x,v,v)=(x,x+f(s)v,x+f(s)v),\qquad
 f(s)=4(\E^{-s}-\E^{-2s})\in[0,1].
\] Since $f(\log2)=1$,
\[
 U(\log2)^n R\Pi(1,0,0)=(1,n+1,n+1).
\]
The words $W=U(\log 2)^n$ belong to $\widehat{\mathcal F}$ itself.
Thus even the one-factor products $WR\Pi$ in
$\widetilde{\mathcal R}$ are unbounded, although $qWRJ=1$.
In the coordinates $(x,v)$ on the reset image the fast transfers
are triangular with diagonal $1,f(s)$. Thus every nonempty
completed fast word has spectral radius one. Since $\alpha(F)=0$, \eqref{eq:bw} gives
$\theta(0)=0$ and hence $\chi\le\theta(0)=0$. Since $qU(s)=q$
for every $s>0$, a single dwell ending at a mark has norm at
least one for arbitrarily large $s$. Thus $\chi=0$.

For $\e>0$ the map on the reset image is
$(x,v)\mapsto(\E^{-\e s}x,\E^{-\e s}x+f(s)v)$. Both diagonal
entries are at most one, and the uninterrupted flow decays.
Since $f(\log2)=1$, \eqref{eq:bw} gives $\ls=0$ for every $\e>0$,
attained by repeating the fast duration $\log2$.
\end{example}
{}
\section{A sign change recurring on a logarithmic scale}\label{sec:osc}

The fast transfers in Example~\ref{ex:visible} are triangular
on the reset image. A large off-diagonal entry there can coexist
with spectral radius one. To obtain Theorem~\ref{thm:osc} we use
a shear of this kind and introduce a second off-diagonal entry,
$\e$ times the first. After a change of scale the entries are
equal, so both contribute to the spectral radius.

We first compute this effect in a two-dimensional compression of
an auxiliary flow between successive projections. We then realize
the flow with stable fast dynamics by subdividing each dwell.
The lower bound uses the limit of fine subdivisions. The upper
bound must hold for every subdivision and every choice of resets.

\subsection{An auxiliary flow and projection}\label{sec:virtual}
To compute the rate we project the auxiliary flow onto a plane.
Throughout this section $g=\omega=1/8$. Let $e_1,e_2$ be the coordinate vectors
of $\R^2$ and set
\[
 D_0=-I_2+\omega\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
On seven copies of $\R^2$ with coordinates $(x,a,b,c,v,e,f)$, we
define $B_\e=F+\e A$ in fast time. To separate the common scalar
decay, we give the equations for $B_\e+g\e I$.
\begin{equation}\label{eq:virtual}
 \begin{aligned}
 x'&=0, & a'&=-2a, & b'&=-2b+a,\\
 &&c'&=D_0 c, &v'&=D_0 v+c,\\
 &&e'&=D_0 e, & f'&=D_0 f+\e e .
 \end{aligned}
\end{equation}
Define $J:\R^2\to\R^{14}$ and $H:\R^{14}\to\R^2$
by
\begin{align*}
 J\xi&=(\xi,\xi,0,\xi_2e_1,0,\xi_1e_1,0),\\
 H(x,a,b,c,v,e,f)&=x-b+(e_1^\top v)e_1+(e_1^\top f)e_2 .
\end{align*}
Then $HJ=I_2$ and $Q=JH$ is a projection. Starting at $J\xi$, the
three driven coordinates $b,v,f$ in \eqref{eq:virtual} are
$s\E^{-2s}\xi$, $s\E^{sD_0}\xi_2 e_1$ and $\e s\E^{sD_0}\xi_1 e_1$.
Restoring the scalar decay gives
\begin{equation}\label{eq:compressed}
 H\E^{sB_\e}J=\E^{-g\e s}
 \left[(1-s\E^{-2s})I_2+
       s\E^{-s}\cos(\omega s)(E_{12}+\e E_{21})\right].
\end{equation}

The matrices in \eqref{eq:compressed} are symmetric after conjugation
by $\diag(\sqrt{\e},1)$, with positive diagonal. Thus for the norm
$\abs{v}_\e=\abs{\diag(\sqrt{\e},1)v}$ their operator norm equals
their spectral radius. Repeating one interval of fast duration $s$
costs $\e s$ in physical time per period. The supremum of the
resulting rates is
\begin{equation}\label{eq:exactq}
 q(\e)=-g+\sup_{s>0}\frac{1}{\e s}
 \log\left(1-s\E^{-2s}+
                \sqrt{\e}\,s\E^{-s}\abs{\cos(\omega s)}\right).
\end{equation}
This number is at least $-g$, by letting $s\to\infty$, and at most
$1/4-g$, since $\sqrt{\e}\,r-r^2\le\e/4$ for $r\ge0$.

We need a norm on the whole auxiliary space in which to control
errors between impulses.
\begin{lemma}\label{lem:virtualnorm}
For $0<\e\le1$ there is a norm $N_\e$ on $\R^{14}$ such that
\[
\abs{v}\le N_\e(v)\le 3\e^{-1/2}\abs{v},\qquad
 \norm{Q}_{N_\e}\le1,\qquad
 \norm{\E^{sB_\e}}_{N_\e}\le\E^{q(\e)\e s}\quad(s\ge0).
\]
\end{lemma}
\begin{proof}
On each pair $(a,b)$, $(c,v)$ and $(e,f)$ in \eqref{eq:virtual},
the flow $Z(s)$ is the product of a block diagonal matrix of norm at
most $\E^{-s}$ and a shear with off-diagonal block of norm at most
$s$. Since $x$ is constant,
\begin{equation*}\tag{\theequation a}\label{eq:driven}
 \norm{Z(s)}\le(1+s)\E^{-s}\le1,\qquad
 \norm{\E^{s(B_\e+g\e I)}}\le1\quad(s\ge0).
\end{equation*}
We discount the flow at rate $q(\e)\e$ in fast time. Any product of discounted flows
and $Q$ containing at least one $Q$ has the form $S_2 J M H S_1$.
Here $S_1,S_2$ are Euclidean contractions and $M$ is a possibly
empty product of the discounted maps in \eqref{eq:compressed}.
Thus $M$ is nonexpansive in $\abs{\cdot}_\e$ and has Euclidean norm
at most $\e^{-1/2}$. Products without $Q$ are contractions. Since
$\norm{J}=\norm{H}=\sqrt{3}$, we obtain the required norm by taking
the supremum of the Euclidean norms of the images of $v$ under all
these products, including the empty product.
\end{proof}

\subsection{A realization with stable fast dynamics}\label{sec:lift}
To realize the auxiliary rate with two modes, we introduce an extra
pair of fast coordinates. The resulting factor $(1+s)\E^{-s}$
between marks has derivative zero at the origin. We can therefore
recover the auxiliary flow by subdivision. For the upper bound we
use the quadratic loss near zero to control the error.

Put $k=14$, $m=1$ and define the $2k$-dimensional matrices
\begin{equation}\label{eq:DC}
 D=\begin{pmatrix}F-I&0\\I&F-I\end{pmatrix},\qquad
 C=\diag(A,A).
\end{equation}
The slow and fast coordinates in \eqref{eq:original} are
$y,w\in\R^{2k}$, respectively. Both modes have $P_i=I$ and equations
\begin{equation}\label{eq:physical}
 \dot y=-my+C(y+w),\qquad \e\dot w=D(y+w).
\end{equation}
Write $z=y+w=(z_1,z_2)$. In coordinates $(y,z_1,z_2)$ the resets are
\begin{equation}\label{eq:tworesets}
 (y,z_1,z_2)\longmapsto(0,Q_i z_2,Q_i z_2),\qquad Q_0=I_k,\quad Q_1=Q .
\end{equation}
Thus $R_i^2=R_i$ for $i=0,1$ and $R_0R_1=R_1R_0=R_1$.
The diagonal blocks of $F$ in \eqref{eq:virtual} have spectral
abscissa at most zero, so $D$ is Hurwitz. The slow graph is $z=0$,
the slow generator is $-mI$ and both resets vanish on the graph.
In particular $\lb=\lt=-1$.

After a reset the slow variable starts at zero. We need to control
its subsequent effect on $z$, both here and in \eqref{eq:weight}
and Lemma~\ref{lem:realize}. In fast time the equations are
\begin{equation}\label{eq:feed}
 y'=\e(-my+Cz),\qquad z'=Dz+y'.
\end{equation}
\begin{lemma}\label{lem:leak}
Let $D$ be any fixed Hurwitz matrix, $C$ any fixed matrix of the
same size and $m>0$. Fix $0<\nu<m$. For $y(0)=0$ the transfer from
$z(0)$ to $z(s)$ in \eqref{eq:feed} is
\[
 \E^{s(D+\e C)}+\mathcal E_\e(s),\qquad
 \norm{\mathcal E_\e(s)}
 \le C_1\e^2 \E^{-\nu\e s}\min(s^2,1)
\]
for all $s\ge0$ and sufficiently small $\e>0$, with $C_1$
independent of $\e,s$.
\end{lemma}
\begin{proof}
The semigroups of $D+\e C$ are bounded by $K\E^{-\gamma s}$ for
some $K,\gamma>0$. Substituting
$y(u)=\e\int_0^u\E^{-m\e(u-v)}Cz(v)\,dv$ into the equation for $z$,
we obtain the following error relative to the free motion.
\begin{equation}\label{eq:double}
 -m\e^2\int_0^s \E^{(s-u)(D+\e C)}
              \int_0^u \E^{-m\e(u-v)}Cz(v)\,dv\du .
\end{equation}
In the weighted integral norm
$Z_T=\int_0^T\E^{\nu\e v}\abs{z(v)}\,dv$ the two convolution
kernels have integral bounds $2K/\gamma$ and
$\norm{C}/((m-\nu)\e)$. Thus
$Z_T\le C_2\abs{z(0)}+C_3\e Z_T$, and
$Z_T\le 2C_2\abs{z(0)}$ for small $\e$, uniformly in $T$.
Using this bound for the inner integral after weighting
\eqref{eq:double} gives the error estimate for $s\ge1$. For $s\le1$
the coefficient matrices of \eqref{eq:feed} are uniformly bounded,
so the area $s^2/2$ gives the additional factor.
\end{proof}

Starting at $(0,v,v)$, let $T_\e(s)v$ be $z_2(s)$ before the next
reset. By \eqref{eq:DC},
\[
 \E^{s(D+\e C)}\binom vv
 =\E^{-s}\binom{\E^{sB_\e}v}{(1+s)\E^{sB_\e}v}.
\]
Hence by Lemma~\ref{lem:leak} with $\nu=1/2$,
\begin{equation}\label{eq:liftflow}
 T_\e(s)=(1+s)\E^{-s}\E^{sB_\e}+E_\e(s),\qquad
 \norm{E_\e(s)}\le C_T\e^2\E^{-\e s/2}\min(s^2,1).
\end{equation}
Thus a physical dwell of length $\e s$ followed by reset $i$
acts on the repeated coordinate $v\in\R^{14}$ by $Q_i T_\e(s)$.

\begin{proposition}\label{prop:exactq}
For the modes \eqref{eq:physical}--\eqref{eq:tworesets},
$\ls=q(\e)$ for $0<\e\le 1/256$.
\end{proposition}
\begin{proof}
We first estimate $C_T$ in \eqref{eq:liftflow} so that the loss
$1-(1+s)\E^{-s}$ covers the error over the stated parameter range.
We obtain the reverse inequality by subdividing a single period.

\step{Step 1. Estimates for the flow}
We weight both coordinates in \eqref{eq:feed} by $\E^{\e s/2}$. The
weighted kernel of $D+\e C$ has norm bounded by
\[
 (1+s)\E^{-(1+g\e-\e/2)s}\le (1+s)\E^{-s/2}
\]
by \eqref{eq:DC} and \eqref{eq:driven}. The right side has supremum at most
$2$ and integral $6$. With $Y_\infty,Z_\infty$ the suprema of the
weighted norms on an arbitrary finite interval starting at zero,
variation of constants and $\norm C\le9/8$ give
\[
 Y_\infty\le\abs{y(0)}+\tfrac94 Z_\infty,\qquad
 Z_\infty\le2\abs{z(0)}+6\e Y_\infty .
\]
Since $27\e/2<1/2$, the suprema are bounded independently of the
interval. In particular the individual spectral abscissae in
physical time are at most $-1/2$.

For $y(0)=0$ we have $Z_\infty\le4\abs{z(0)}$. The weighted
integral $Z_T$ of Lemma~\ref{lem:leak} satisfies
$Z_T\le6\abs{z(0)}+(27\e/2)Z_T$, so $Z_T\le12\abs{z(0)}$.
In \eqref{eq:double} we may now use $6\cdot(9/8)\cdot12=81$ for
the coefficient of $\e^2\abs{z(0)}$ after weighting. For $s\le1$
we can use $2\cdot(9/8)\cdot4\cdot s^2/2$ instead. Since
$\abs{z(0)}=\sqrt2\abs{v}$ for $z(0)=(v,v)$, we can take
$C_T=81\sqrt2$ in \eqref{eq:liftflow}.

\step{Step 2. Upper bound for every signal}
By Lemma~\ref{lem:virtualnorm}, the error in \eqref{eq:liftflow} has
operator norm in $N_\e$ at most
$243\sqrt2\,\e^{3/2}\E^{-\e s/2}\min(s^2,1)$. Since $q(\e)\ge-1/8$ and
\[
 1-(1+s)\E^{-s}=\int_0^s u\E^{-u}\du
 \ge\frac{\min(s^2,1)}{2\E},\qquad
 243\sqrt2\,\e^{3/2}<\frac1{2\E},
\]
we have
$\norm{Q_i T_\e(s)}_{N_\e}\le\E^{q(\e)\e s}$ for both labels and
all $s>0$. The image of each nonempty completed word lies in the subspace
$\{(0,v,v)\}$. Its nonzero eigenvalues therefore occur on that
subspace, where the estimate applies to every factor. The bound
on the individual spectral abscissae and \eqref{eq:bw} prove
$\ls\le q(\e)$.

\step{Step 3. Periodic lower bound}
For fixed $\e$ we have $T_\e(0)=I$ and $T_\e'(0)=B_\e$ by
\eqref{eq:liftflow}. We take $n$ intervals of fast length $s/n$,
the first $n-1$ with label $0$ and the last with label $1$.
On the repeated coordinate we obtain
\begin{equation*}\tag{\theequation a}\label{eq:subdivision}
 Q T_\e(s/n)^n\ \longrightarrow\ Q\E^{sB_\e}
 \qquad(n\to\infty).
\end{equation*}
The nonzero eigenvalues of the limit are those of $H\E^{sB_\e}J$.
For each finite $n$ we can repeat the word with physical period
$\e s$, so all signals used here are locally finite. By continuity
of the spectral radius, taking the supremum over $s>0$ gives
$\ls\ge q(\e)$.
\end{proof}

If adjacent labels must differ, four labels suffice. We duplicate
each mode, multiplying both $P_i$ and $\Lambda_i$ by $2$ in the
copy. Alternating the copies within each run preserves all flows
and resets, as does erasing the copy indices in the reverse
direction. Both slow jumps still vanish.

\subsection{The phase and the fast products}\label{sec:phase}
In \eqref{eq:exactq} the loss $s\E^{-2s}$ equals the envelope
$\sqrt{\e}\,s\E^{-s}$ of the oscillatory term at
$s=\ell=\log(1/\sqrt{\e})$. Put $\phi=\omega\ell$, $u=s-\ell$ and
\[
 f_\phi(u)=\E^{-u}\abs{\cos(\phi+\omega u)}-\E^{-2u}.
\]
\begin{proof}[Proof of Theorem~\ref{thm:osc}]
The logarithm in \eqref{eq:exactq} has argument
$1+\e s f_\phi(u)$. For $u<0$ we have $f_\phi(u)<0$, while for
some $u>0$ the absolute cosine equals $1$. Thus the rate plus $g$ is
positive, and it suffices to consider $u\ge0$ with $f_\phi(u)>0$.
For such $u$,
\begin{equation*}\tag{\theequation b}\label{eq:logcomparison}
 0\le f_\phi(u)-
 \frac{\log(1+\e s f_\phi(u))}{\e s}
 \le \tfrac12\e(\ell+u)\E^{-2u}
 \le C\e(1+\ell).
\end{equation*}
This proves \eqref{eq:profile} by Proposition~\ref{prop:exactq}.
The function $P$ is continuous and $\pi$-periodic. Indeed the
positive tail is bounded by $\E^{-u}$ and the dependence on $\phi$
is uniformly Lipschitz. Completing the square gives $P\le1/4$,
with equality at $\phi=\pi-\omega\log2$, $u=\log2$. On the other
hand,
\begin{equation}\label{eq:twophases}
 P(\pi/2)\le\sup_{u\ge0}\omega u\E^{-u}=\frac{1}{8\E}<\frac18.
\end{equation}
For each phase the sequence $\e_j=\exp(-16(j\pi+\phi))$ tends
to zero and realizes the corresponding limiting rate. Continuity
and periodicity now give the stated cluster interval.
\end{proof}

For Figure~\ref{fig:phase} we sampled $8193$ equally spaced phases
in $[0,\pi]$. At each phase we maximized $f_\phi(u)$ over
$0\le u\le16$ in steps of $0.002$.
\begin{figure}
\centering
\includegraphics[width=.9\linewidth]{figures/phase.pdf}
\caption{Sampled rates $P(\phi)-1/8$ with the test phase $\pi/2$
(square) and the exact maximum (circle).}
\label{fig:phase}
\end{figure}

The test at $\pi/2$ in \eqref{eq:twophases} gives a negative
limiting rate. The minimum occurs at a different phase, where
two distinct dwell lengths attain the same maximum.
\begin{corollary}\label{cor:minimum}
Let $v_*$ be the unique root in $(0,\pi/(4\omega))$ of
$\tanh v\,\tan(\omega v)=\omega$, and put
\begin{equation}\label{eq:minphase}
 r_*=\frac{\sin(\omega v_*)}{2\cosh v_*},\qquad u_*=-\log r_* .
\end{equation}
Then $\min P=r_*^2$, attained at $\phi_*=\pi/2-\omega u_*$
modulo $\pi$. Moreover,
\begin{equation}\label{eq:rational}
 \lambda_{2^{-36}}<-1/16,\qquad \lambda_{2^{-70}}>1/16 .
\end{equation}
\end{corollary}
\begin{proof}
On $[0,\pi/(2\omega))$ the product $\tanh v\,\tan(\omega v)$
increases strictly from zero to infinity. It already exceeds
$\omega$ at $\pi/(4\omega)$. Hence $\sin(\omega v)/(2\cosh v)$
attains its maximum on $[0,\pi/(2\omega)]$ at $v_*$. Beyond that
interval $1/(2\cosh v)$ decreases from the value of this ratio
at $\pi/(2\omega)$.
Thus $\abs{\sin(\omega v)}\le2r_*\cosh v$ for all real $v$.
For $u=u_*+v$ the right side is $\E^{-u}+r_*^2\E^u$. At $\phi_*$
this proves $f_{\phi_*}(u)\le r_*^2$, with equality at both
$u_*\pm v_*$, which are positive since $r_*<\E^{-v_*}$.

To prove the reverse bound for an arbitrary phase, put
$\theta=\phi+\omega u_*$ and $\alpha=\omega v_*$. Since $\alpha<\pi/4$,
\[
 \tfrac12\bigl(\cos^2(\theta+\alpha)+\cos^2(\theta-\alpha)\bigr)
 =\sin^2\alpha+\cos^2\theta\cos(2\alpha)\ge\sin^2\alpha .
\]
Hence at one of $u_*\pm v_*$ we have $f_\phi(u)\ge r_*^2$, with
strict inequality unless $\phi=\phi_*$ modulo $\pi$.

\step{Bounds at the two parameters}
For \eqref{eq:rational} we use $0.693<\log2<0.694$ and
$3.14<\pi<22/7$. At $\e=2^{-36}$ we have
$\abs{\phi-\pi/2}<1/64$. Since $P$ is $1$-Lipschitz, we obtain
$\ls+g\le P(\phi)<1/64+1/(8\E)<1/16$ by \eqref{eq:twophases}.
At $\e=2^{-70}$ take $u=\log2$, so $s=36\log2<25$ and
$\abs{\omega s-\pi}<1/32$. Then $f_\phi(u)\ge1/4-1/4096$ by
the quadratic lower bound on cosine. The logarithm in
\eqref{eq:exactq} gives
$\ls+g\ge f_\phi(u)-\e s f_\phi(u)^2/2>3/16$.
\end{proof}

\step{Growth at the marks}
At $\e=0$ the fast transfer on the repeated coordinate is
$Q_i(1+s)\E^{-s}\E^{sF}$. Every completed product has spectral
radius at most one. For products without $Q$ this follows from
$\alpha(F)=0$. For those containing $Q$ we group the flows between
successive projections around the cycle. In \eqref{eq:compressed}
at $\e=0$ the matrices are upper triangular with diagonal $1-s\E^{-2s}$.
The scalar factors $(1+s)\E^{-s}$ are at most one. The full fast
exponent $\theta(0)$ is therefore zero by \eqref{eq:bw}.
To obtain the marked rate, fix $s>0$ and use only label $0$ on $n$
intervals of length $s/n$. The product on the repeated coordinate
tends to $\E^{sF}$, whose spectral radius is one. Thus at every
fast duration $s$ the supremum of the norms at marks is at least
one, and $0\le\chi\le\theta(0)=0$.

Nevertheless $\Ss$ is unbounded. As in \eqref{eq:subdivision},
arbitrarily short intervals give
$Q\E^{sF}$ on the repeated coordinate in the closure. Its restriction
to $\im J$, in the coordinates of $J$, is $a_s I+b_s E_{12}$ with
$a_s=1-s\E^{-2s}$ and $b_s=s\E^{-s}\cos(\omega s)$.
For $s=2j\pi/\omega$ and $n=\lfloor\E^{2s}/s\rfloor$, the
off-diagonal entry of its $n$th power is
$n a_s^{n-1} b_s\sim \E^{s-1}$.

\step{A finite periodic witness}
The lower bound in Proposition~\ref{prop:exactq} allows arbitrarily
fine subdivisions. At $\e=2^{-8}$ we now give a specific period
with positive growth. We take $s=5\log2$ and $n=2^{22}$ in
\eqref{eq:subdivision}, with $n-1$ labels $0$ followed by one
label $1$. Put $\tau=\e s$. The larger eigenvalue of \eqref{eq:compressed} is at least
$(1-\tau/8)(1+3\tau/16)>1+\tau/17$, since $3<s<4$ and
$\cos(s/8)\ge7/8$. The smaller is at most $1-\tau/4$.
By the flow estimates in the proof of Proposition~\ref{prop:exactq}
we may take $C_T=81\sqrt2$ in \eqref{eq:liftflow}. Also
$\norm{\E^{vB_\e}}\le1$ by \eqref{eq:driven}. Since
\[
 81\sqrt2\,\e^2\min(v^2,1)\le\frac{\min(v^2,1)}{2\E}
 \le 1-(1+v)\E^{-v}\le v^2/2 ,
\]
we have $\norm{T_\e(v)}\le1$ and
$\norm{T_\e(v)-\E^{vB_\e}}\le v^2$ in Euclidean norm.
Telescoping gives
\[
 \norm{H\bigl(T_\e(s/n)^n-\E^{s B_\e}\bigr)J}_{\abs{\cdot}_\e}
 \le 3\e^{-1/2}s^2/n < \tau/17 .
\]
In the coordinates of $\abs{\cdot}_\e$ the unperturbed compression is
symmetric. Its distance from a matrix having eigenvalue $1$ is at
least $\tau/17$. The determinant of $I$ minus the compression thus
remains negative along this perturbation. Hence $H T_\e(s/n)^n J$
has a real eigenvalue greater than $1$.
{}
\section{The drift along fast motions}\label{sec:contact}

In Section~\ref{sec:osc} the fast products were unbounded, even
though $\chi=0$. To see why this matters for perturbation estimates,
return to the simpler shear in Example~\ref{ex:visible}. Repeat the
fast duration $s_0=\log2$ a total of $n$ times and set
$\e=1/(s_0 n^2)$. In the coordinates $(x,v)$ on the reset image,
the change in the lower left entry from its value at zero parameter is
\[
 \sum_{j=1}^n\E^{-j/n^2}-n=-\frac{n+1}{2n}+O(1/n).
\]
It tends to $-1/2$ even though the physical duration is only $1/n$.

We now assume that the fast products are bounded, either on the
full space or on the quotient under consideration
(Definition~\ref{def:blocks}). We can then expand the transfer
uniformly for small physical time $t=\e S$, even for words of
arbitrarily large fast length $S$. The linear term is $t$ times
an average over the fast time $u\in[0,S]$.
If the mode at $u$ is $i(u)$, we insert the $d\times d$ matrix
$G_{i(u)}$ of \eqref{eq:split} between the fast transfers before
and after $u$. On a quotient we use the map induced by the whole
product. As $S\to\infty$, we need to control the average in
directions where the limiting fast transfer preserves the norm.

\subsection{First variations and contact with a norm}\label{sec:criterion}
For a fast word $w$ of length $S>0$, let $Y_w(z)$ be its completed
transfer with generators $F_i+zG_i$. Thus $Y_w(\e)$ is the physical
transfer of duration $t=\e S$. Put
\begin{equation}\label{eq:derivative}
 U_w=Y_w(0),\qquad W_w=Y_w'(0),\qquad
 W_i(s)=R_i\int_0^s\E^{(s-u)F_i}G_i\E^{u F_i}\du .
\end{equation}
The last matrix is $W_w$ for one interval. On a concatenation $vw$
acting first by $w$ then by $v$, we have
$W_{vw}=U_v W_w+W_v U_w$.

The uniform remainder estimate in Lemma~\ref{lem:expand} involves
higher derivatives. Each completed dwell must therefore induce a
map on the quotient after any number of insertions of $G_i$.
\begin{definition}\label{def:blocks}
Let $\B$ be the unital real matrix algebra generated by
\begin{equation}\label{eq:algebra}
 R_i Z_1\cdots Z_k,\qquad
 i\in\K,\quad k\ge0,\quad Z_j\in\{F_i,G_i\}.
\end{equation}
Let $V=Y/Z$ for $\B$-invariant subspaces $Z\subsetneq Y$ of $\R^d$.
We include $V=\R^d$ and write $X^V$ for the induced operator of
$X\in\B$. Write $\Ss_V$ for the closure of the products $U_w^V$,
including the identity. When $\Ss_V$ is bounded, let $\Ds_V$ be the
set of all limits of
\begin{equation}\label{eq:pairs}
 \left(U_w^V,\frac{W_w^V}{S}\right),\qquad S=|w|\longrightarrow\infty .
\end{equation}
\end{definition}
All completed transfers in \eqref{eq:derivative} belong to $\B$ by
power series and finite dimensionality. The slow transfers $L_i(t)$
belong to $\B$ by \eqref{eq:slowlimit} and continuity at zero. A
single flow before the reset need not preserve $Y$ or $Z$.

For a norm $N$ on $V$ let $N^*$ be its dual and $\norm{\cdot}_N$ its
operator norm. At a point $x$ of its unit sphere a covector $p$ is
a supporting functional if $N^*(p)=p x=1$.
\begin{definition}\label{def:rate}
For bounded $\Ss_V$, let $b(V)$ be the infimum of the real numbers
$b\ge a$ for which there is a norm $N$ on $V$ satisfying
\begin{align}
 \norm{U_i(s)^V}_N&\le1,\qquad
 \norm{L_i(t)^V}_N\le\E^{bt}
      &&(i\in\K,\ s,t\ge0), \label{eq:base}\\
 p D x&\le b
      &&\begin{aligned}
         &((U,D)\in\Ds_V,\\
         &\qquad N(x)=N^*(p)=pUx=1).
        \end{aligned}\label{eq:support}
\end{align}
\end{definition}
By \eqref{eq:base}, $N(Ux)\le N(x)$. Thus \eqref{eq:support}
tests only those unit vectors for which $N(Ux)=1$. Maximizing
$pDx$ over the supporting functionals at $Ux$ gives the right
directional derivative of $N$ there in direction $Dx$.

We will use a norm satisfying both conditions to bound all completed
products on $V$. In the other direction, we construct such norms
from the growth rate on the full space.

\begin{theorem}\label{thm:contact}
Assume $\Rs$ is bounded. For every quotient in
Definition~\ref{def:blocks} with bounded $\Ss_V$,
\[
 a\le b(V)<\infty,\qquad b(V)\le\lambda_- .
\]
For each $r>b(V)$ there are constants $K,\e_0>0$ such that
\begin{equation}\label{eq:upperV}
 \norm{Y_w(\e)^V}\le K\E^{r\e |w|}\qquad
 (0<\e<\e_0,\ w\text{ any completed fast word}).
\end{equation}
In particular, if $\Ss$ is bounded then
$\lambda_-=\lambda_+=b(\R^d)$.
\end{theorem}

\subsection{A uniform expansion}\label{sec:uniform}
We first justify the normalization by $1/S$ in \eqref{eq:pairs}.
Each insertion contributes an integral over fast time. The bound
below depends on the length of the integration interval, even if
the word contains arbitrarily many resets.
\begin{lemma}\label{lem:expand}
Suppose $\Ss_V$ is bounded. There is $K\ge1$ such that, for every
word of fast length $S$, we have, with $t=\e S$,
\begin{equation}\label{eq:expansion}
 \norm{Y_w(\e)^V}\le K\E^{Kt},\quad
 \norm{W_w^V}\le K^2 S,\quad
 \norm{Y_w(\e)^V-U_w^V-\e W_w^V}\le K^3 t^2\E^{Kt}.
\end{equation}
The estimates also hold if the perturbation $\e G_i$ is applied
only on a subinterval of the word. In that case $S$ in the estimates
is the length of this subinterval and the derivative integrates only
over it.
\end{lemma}
\begin{proof}
For a fast time $u$ inside a dwell, denote by $P_w(u)$ the
fast transfer before $u$ and by $Q_w(u)$ the remaining fast transfer,
including the reset at the end of that dwell. Differentiating the
product gives
\begin{equation}\label{eq:integrand}
 W_w^V=\int_0^S K_w(u)\du,\qquad
 K_w(u)=\bigl(Q_w(u)G_{i(u)}P_w(u)\bigr)^V .
\end{equation}
The superscript applies to the whole integrand. For instance a
single affected dwell contributes
$R_i\E^{s_2 F_i}G_i\E^{s_1 F_i}$ before we pass to $V$.

Iterated variation of constants gives the term of degree $j$ as an
integral over $j$ ordered insertion times. In a dwell with $l\ge1$
insertions the product has the form
\[
 R_i\E^{s_l F_i} G_i\E^{s_{l-1}F_i}\cdots G_i\E^{s_0 F_i}.
\]
It belongs to $\B$ and has norm at most $C^{l+1}$ on the full space
by Lemma~\ref{lem:single}. With the Euclidean quotient norm this
bound carries over to $V$. At most $j$ dwells contain insertions,
leaving at most $j+1$ strings of unaffected dwells, uniformly
bounded on $V$ by the hypothesis on $\Ss_V$. Thus the integrand
on $V$ has norm at most $K^{j+1}$ for some fixed $K$. The volume
of integration is $S^j/j!$, counting only the active length for
restricted insertions. Summing the series gives \eqref{eq:expansion}.
\end{proof}

In particular $\Ds_V$ is compact and nonempty. The norm formed by
taking the supremum over $\Ss_V$ satisfies the first bound of
\eqref{eq:base}. Since $L_i(0)^V\in\Ss_V$ and the slow transfers
have bounded derivatives near zero and at most exponential growth
elsewhere, the same norm satisfies the second bound for some finite
$b\ge a$. By compactness we can increase $b$ to satisfy
\eqref{eq:support} as well. This proves $b(V)<\infty$.

\subsection{Using a norm to bound every signal}\label{sec:upper}
Fix $r>b(V)$. To prove \eqref{eq:upperV} we choose $b<r$ and
a norm $N$ satisfying \eqref{eq:base}--\eqref{eq:support}.
We first bound words that are long in fast time but short in
physical time.
There exist $S_0>0$ and $h>0$ such that
\begin{equation}\label{eq:short}
 \norm{Y_w(\e)^V}_N\le\E^{r t}
 \quad\text{if}\quad S=|w|\ge S_0,\quad t=\e S\le h .
\end{equation}
Otherwise we could find counterexamples with $S\to\infty$ and
$t\to0$. For each we choose $x,p$ with $N(x)=N^*(p)=1$ attaining
the operator norm by duality. Along a subsequence $x,p$ converge
to $x_0,p_0$ and the pairs in \eqref{eq:pairs} to $(U,D)$. We have
$p U_w^V x\le1$. Combining \eqref{eq:expansion} with the failure
of the proposed bound, we obtain $p_0 U x_0=1$ and
\[
 r\le\limsup\frac{pY_w(\e)^V x-1}{t}
 \le p_0 D x_0\le b,
\]
a contradiction.

For a single long dwell we use the slow bound instead. Fix
$b<r'<r$. For small $\e$ and all $t\ge h/2$ we have
$\norm{(R_i Z_i^\e(t))^V}_N\le\E^{r't}$. On compact subintervals
of $[h/2,\infty)$ this follows from \eqref{eq:base} and
\eqref{eq:slowlimit}, with slack $r'-b$. For the tail we apply
Lemma~\ref{lem:single} at a rate strictly between $a$ and $r'$.

We group whole dwells until their fast duration first reaches
$S_0$, then start a new group. If the physical duration is at most
$h$, \eqref{eq:short} applies. Otherwise the prefix before the last
dwell has physical duration $v<\e S_0$ and norm at most $1+C v$
by \eqref{eq:expansion} and \eqref{eq:base}. The last dwell has
length $u\ge h/2$ for small $\e$. Uniformly over these groups,
\[
 (1+C v)\E^{r'u}\le\E^{r(u+v)}
\]
for all sufficiently small $\e$, since
$(C+\abs{r})\e S_0\le(r-r')h/2$. The remaining word has length less
than $S_0$ in fast time. Its discounted norm is bounded by
\eqref{eq:expansion}. This proves \eqref{eq:upperV}.

\subsection{Recovering the first variation by translation}\label{sec:sliding}
It remains to prove $b(V)\le\lambda_-$. The estimate
\eqref{eq:upperV} concerns products on $V$, whereas $\lambda_-$
is a lower limit of exponents on the full space. We first fix
$\e_n\downarrow0$ with $\lambda_{\e_n}\to\gamma=\lambda_-$.
We may assume $\gamma<\infty$ since $b(V)$ is finite.

For each $n$ take the closure of
\[
 \left\{\bigl(Y_w(\e_n)^V,\e_n |w|\bigr):
                    0\le\e_n|w|\le1\right\}.
\]
By \eqref{eq:expansion} these sets lie in a common compact set.
Passing to a subsequence, we obtain a Hausdorff limit $\mathcal H$.
For $0\le t\le1$ let $\mathcal H_t=\{X:(X,t)\in\mathcal H\}$.
In particular $\Ss_V\subseteq\mathcal H_0$, since each fixed fast
word takes vanishing physical time.

Fix a physical time $0<h<1$ and a pair $(U,D)\in\Ds_V$. In
\eqref{eq:pairs} the fast duration of an approximating word may
greatly exceed $h/\e_n$. Rescaling the dwells would change $U_w$.
Instead we apply the perturbation in a window of physical length
$h$ and average over its position.
\begin{lemma}\label{lem:slide}
For $0<h<1$ and $(U,D)\in\Ds_V$,
\begin{equation}\label{eq:slide}
 \operatorname{dist}\bigl(U+hD,\operatorname{conv}\mathcal H_h\bigr)
 \le C h^2 ,
\end{equation}
where $C$ is independent of the pair and of $h$.
\end{lemma}
\begin{proof}
We first compute the average. We then approximate each transfer
in it by a completed word for which the perturbation is active
throughout.

\step{Step 1. Averaging the insertions}
Let $\Delta_n=h/\e_n$. By \eqref{eq:pairs} we can choose words
$w_n$ with $S_n=|w_n|\ge(n+1)\Delta_n$ such that
\[
 \left(U_{w_n}^V,W_{w_n}^V/S_n\right)\longrightarrow(U,D).
\]
For $0\le z\le S_n-\Delta_n$ let $X_n(z)$ be the induced transfer on $V$
with $\e_n G_i$ active only on $[z,z+\Delta_n]$. Lemma~\ref{lem:expand}
gives, uniformly in $z$,
\begin{equation}\label{eq:window}
 X_n(z)=U_{w_n}^V+
    \e_n\int_z^{z+\Delta_n}K_{w_n}(u)\du+O(h^2).
\end{equation}
For $z$ uniform on $[0,S_n-\Delta_n]$ we have
\[
 \mathbb E_z\left[\frac{1}{\Delta_n}
 \int_z^{z+\Delta_n}K_{w_n}(u)\du\right]
 =\frac{W_{w_n}^V}{S_n}+O(\Delta_n/S_n).
\]
Indeed, the weight of $K_{w_n}(u)$ on the left is
$1/(S_n-\Delta_n)$ for $\Delta_n\le u\le S_n-\Delta_n$ and at most
this elsewhere. The integrands are uniformly bounded by the proof of
Lemma~\ref{lem:expand}. Since $\e_n\Delta_n=h$, the mean of
$X_n(z)$ differs from $U+hD$ by at most $C h^2+o(1)$.

\step{Step 2. Realizing the exterior motion}
We claim that
\begin{equation}\label{eq:exterior}
 \sup_z\operatorname{dist}(X_n(z),\mathcal H_h)\longrightarrow0 .
\end{equation}
The supremum runs over $0\le z\le S_n-\Delta_n$.
For fixed $n$ the marks and resets are independent of $z$.
The window indicator varies continuously in $L^1$, so variation
of constants on each of the finitely many dwells gives continuity
in $z$ of the product $X_n(z)$. In \eqref{eq:exterior} we may
therefore exclude the finitely many positions where a cut meets
a mark.

Figure~\ref{fig:window} shows the replacement when the cuts lie
in different dwells. In the upper row only the window carries the
perturbation. In the lower row the fast-time generator is
$F_i+\e_nG_i$ throughout. The arrows below give physical durations.
\begin{figure}
\centering
% Schematic, not drawn to scale. The two dashed cuts are not reset times.
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  bar/.style={line width=1pt}, flow/.style={line width=.7pt},
  perturbed/.style={line width=1.7pt,blue!65!teal},
  cut/.style={dashed,line width=.6pt}, note/.style={font=\footnotesize}]
  % Windowed transfer. The outside complete products include the resets
  % at x=2.55 on the left and strictly after x=11.45 on the right.
  \draw[flow] (0,2)--(14,2);
  \draw[perturbed] (4.25,2)--(9.75,2);
  \foreach \x in {0.55,1.5,2.55,5.3,6.75,8.3,11.45,12.55,13.05,14}
    \draw[bar] (\x,1.8)--(\x,2.2);
  \node[above] at (0,2.25) {$0$};
  \node[above] at (2,2.25) {$F_i$};
  \node[above] at (4.25,2.25) {$z$};
  \node[above] at (7,2.25) {$F_i+\e_nG_i$};
  \node[above] at (9.75,2.25) {$z+\Delta_n$};
  \node[above] at (12,2.25) {$F_i$};
  \node[above] at (14,2.25) {$S_n$};
  % Each net representative is itself a completed word. On the
  % right the first remaining reset belongs to the cut dwell.
  \draw[perturbed] (1.9,0)--(12.1,0);
  \foreach \x in {2.5,3.32,5.3,6.75,8.3,10.68,11.2,12.1}
    \draw[bar] (\x,-.2)--(\x,.2);
  \foreach \x in {4.25,9.75}
    \draw[cut] (\x,-.32)--(\x,2.23);
  \foreach \x/\lab in {1.37/{finite net},3.37/{shorten},7/{keep all marks},
                         10.63/{shorten},12.63/{finite net}}
    \node[note] at (\x,1.2) {\lab};
  \foreach \x/\y in {1.37/2.40,3.37/3.77,7/7,10.63/10.23,12.63/11.60}
    \draw[->] (\x,.93)--(\y,.32);
  \draw[<->] (1.9,-.48)--node[below] {$o(1)$} (4.25,-.48);
  \draw[<->] (4.25,-.48)--node[below] {$h$} (9.75,-.48);
  \draw[<->] (9.75,-.48)--node[below] {$o(1)$} (12.1,-.48);
\end{tikzpicture}
{}
\caption{In this schematic of Lemma~\ref{lem:slide}, solid vertical
bars denote resets and dashed lines denote cuts.}
\label{fig:window}
\end{figure}

On either side of the window the product of complete exterior
dwells belongs to $\Ss_V$. For fixed $\delta>0$ we choose a finite
$\delta$-net in this compact set consisting of transfers of actual
fast words. With $\e_n G_i$ active over their original fast lengths,
these words take vanishing physical time and their transfers converge
uniformly to the net by \eqref{eq:expansion}. For mesh $1/j$ choose
increasing thresholds $n_j$ so that for all $n\ge n_j$ the errors
and durations of all words in that net are at most $1/j$. Using
this net for $n_j\le n<n_{j+1}$ gives error at most $2/j$ on
either side, uniformly in the cuts.

For a dwell containing a cut we keep the mode, shorten the exterior
portion from fast length $v$ to $\min(v,\e_n^{-1/2})$ and use the
actual generator $F_i+\e_n G_i$. The error relative to $\E^{vF_i}$
is $o(1)$ uniformly in $v,i$, by exponential convergence to $\Pi_i$
in Lemma~\ref{lem:single} and variation of constants over physical
time at most $\sqrt{\e_n}$. We rejoin the two portions without a
reset at the cut. Even if both cuts lie in one dwell, we keep only
its prescribed terminal reset.

To pass to the quotient, we first assemble each dwell containing
a cut on the full space. Its interior flow is uniformly bounded for
$h\le1$ by variation of constants from the bounded fast flow. Hence
the error for the whole dwell is $o(1)$ in the full-space norm.
Both the original and modified completed dwells belong to $\B$.
All intervening complete words are bounded on $V$ by
\eqref{eq:expansion}. Multiplying the at most two modified dwells,
the interior word and the two exterior approximations gives total
error $o(1)$ on $V$, uniformly in the cuts.

Each modified word has physical duration $h+o(1)<1$.
If \eqref{eq:exterior} failed, we could choose a subsequence and
cuts $z_n$ for which $X_n(z_n)$ stay a positive distance from
$\mathcal H_h$. By Hausdorff convergence a further subsequence of
the modified transfers converges to a member of $\mathcal H_h$.
The uniform error estimate gives the same limit for $X_n(z_n)$,
a contradiction. The convex hull of $\mathcal H_h$ is compact,
so the distance of the mean in Step 1 from this hull tends to zero.
Combining the two estimates proves \eqref{eq:slide}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:contact}]
We need spectral bounds before taking convex combinations.
Consider the family consisting of $\mathcal H$ and the pairs
$(L_i(t)^V,t)$ for all $t>0$. Every finite product $(X,t)$ from this
family has
\begin{equation}\label{eq:simultaneous}
 \rho(X)\le\E^{\gamma t},\qquad \norm{X}\le K\E^{Kt}.
\end{equation}
We can approximate all factors along the \emph{same} sequence
$\e_n$, by Hausdorff convergence for $\mathcal H$ and by
\eqref{eq:slowlimit} for the slow factors. Concatenation gives the
second bound by \eqref{eq:expansion}. For the first, let $Y_n$
denote the full product approximating $X$ on $V$ and $t_n\to t$
its physical duration. By periodic repetition on the full space
and the trivial bound for the empty word,
\[
 \rho(Y_n^V)\le\rho(Y_n)\le\E^{\lambda_{\e_n}t_n}.
\]
Passing to the limit gives the first bound in \eqref{eq:simultaneous}.

For any $b>\gamma$, Lemma~\ref{lem:norm} and \eqref{eq:simultaneous}
give a norm $N$ bounding all these factors at rate $b$. Only slow
factors can have duration greater than one, and their growth satisfies
the hypothesis of the lemma since $\gamma\ge a$. We obtain
\eqref{eq:base} from $\Ss_V\subseteq\mathcal H_0$ and the slow
factors. By convexity of the operator norm,
$\norm{X}_N\le\E^{bh}$ for every $X\in\operatorname{conv}\mathcal H_h$.
At a contact as in \eqref{eq:support}, Lemma~\ref{lem:slide} now gives
\[
 1+h p D x\le\norm{U+hD}_N\le\E^{bh}+C_N h^2 .
\]
Letting $h\downarrow0$ proves \eqref{eq:support}. Thus $b(V)\le\gamma$.

If $\Ss$ is bounded, we can take $V=\R^d$ and append the final
unfinished dwell to \eqref{eq:upperV}. Lemma~\ref{lem:single}
bounds this flow at every rate $r>b(\R^d)\ge a$. Hence
$\lambda_+\le b(\R^d)\le\lambda_-$.
\end{proof}

Together with Proposition~\ref{prop:comparison} this proves
\eqref{eq:order} and the upper estimate in Theorem~\ref{thm:summary}.
Conversely, apply a common bound at any finite rate to each fixed
fast word realized at physical time $\e |w|$. Letting $\e\downarrow0$
bounds every $U_w$ by the same prefactor.

\subsection{Inequalities for individual dwells}\label{sec:potential}
An inequality for $W_i(s)$ lets us test individual dwells without
describing every limit in $\Ds_V$. A Lipschitz function on the
product of the primal and dual unit balls accounts for changes in
the state and covector across each dwell.
\begin{theorem}\label{thm:potential}
Assume $\Ss_V$ is bounded. Consider the infimum in
Definition~\ref{def:rate} with \eqref{eq:base} unchanged and with
the following condition in place of \eqref{eq:support}.
There exist a constant $c\ge0$ and a Lipschitz function $h$ on
$\{(x,p):N(x)\le1,\ N^*(p)\le1\}$ such that for all $i\in\K$, $s>0$
and all $x,p$ in these balls,
\begin{equation}\label{eq:potential}
 pW_i(s)^V x\le bs+c s(1-pUx)+h(x,pU)-h(Ux,p),
 \qquad U=U_i(s)^V .
\end{equation}
The two infima agree. In particular, exponential stability uniform in
small $\e$ is equivalent to the existence on $\R^d$ of a norm $N$,
$c,h$ and $a\le b<0$ satisfying
\eqref{eq:base} and \eqref{eq:potential}.
\end{theorem}
\begin{proof}
We suppress the superscript $V$. The two arguments of $h$ are in its
domain by nonexpansion of $U$ and its dual action. Summing along
a word gives one inequality between the infima. For the other we
construct $h$ from costs along paths.
\step{From \eqref{eq:potential} to \eqref{eq:support}}
Along a word we propagate $x$ forward and $p$ backward using the
unperturbed transfers. The pairing is $pU_w x$ at every cut.
When we sum \eqref{eq:potential}, the potential differences telescope
and the product rule gives
\[
 pW_w x\le b S+c S(1-pU_w x)+h(x,pU_w)-h(U_w x,p).
\]
The potential is bounded. Dividing by $S$ and passing to a limit
in \eqref{eq:pairs} thus gives \eqref{eq:support} at every contact.

\step{From \eqref{eq:support} to \eqref{eq:potential} with arbitrarily small slack}
Suppose \eqref{eq:base}--\eqref{eq:support} hold at rate $b_1$.
Fix $b_1<b_0<b$. There exist $c,C\ge0$ such that for every word
and every pair in the unit balls,
\begin{equation}\label{eq:cost}
 pW_w x-b_0 S-c S(1-pU_w x)\le C .
\end{equation}
Indeed, for all sufficiently long words and sufficiently small defects
$1-pU_w x$, we have $p W_w x/S\le b_0$. Otherwise a convergent
subsequence with $S\to\infty$ and defect tending to zero would
violate \eqref{eq:support}. For defects bounded below by a positive
constant we may take $c$ large by \eqref{eq:expansion}. Bounded
lengths can then be covered by $C$.

Regard each dwell as a directed edge from $(x,pU)$ to $(Ux,p)$
with cost
\[
 pW_i(s)x-b s-c s(1-pUx).
\]
Along a path of such edges the state advances, the covector
propagates backwards and the pairing is constant. By
\eqref{eq:cost} the total cost is at most $C-(b-b_0)S$.
To construct a Lipschitz potential, we also allow moves between
any two points at cost $-L$ times their distance in the sum of
the two norms. We use these moves only to define $h$.

On a path whose added moves have total distance $D'$, omit the
moves and propagate the initial state forward and the final covector
backward. Each state and covector on the original dwell edges differs
from its propagated value by at most $D'$, by nonexpansion.
Since $\norm{W_i(s)}_N\le C_1s$, the sum of the dwell costs is at
most $C-(b-b_0)S+C_2 D'S$. In particular it is at most $C$ if
$D'\le\delta$ for some fixed $\delta>0$.

For general $D'$ we cut the path whenever the next move would
bring the accumulated distance above $\delta$, omit that move and
start counting again. Each cut accounts for more than $\delta$ of
the distance, including the omitted move. There are at most
$1+D'/\delta$ pieces, so the dwell costs sum to at most
$C(1+D'/\delta)$. With $L\ge C/\delta$ the total cost is at most
$C$. We define $h$ at each point as the supremum of the costs of
finite paths starting there, including the empty path. Moves in both
directions imply that $h$ is $L$-Lipschitz. Prepending a dwell gives
\eqref{eq:potential}.

This proves equality of the infima. A full-space norm satisfying
\eqref{eq:base} implies boundedness of $\Ss$. The statement about
stability follows from Theorem~\ref{thm:contact} and the converse
in Theorem~\ref{thm:summary}, which requires bounded $\Ss$ for
any uniform estimate.
\end{proof}

\subsection{Fast products on the quotients of invariant flags}\label{sec:flags}
Even when $\Ss$ is unbounded, the estimates may hold on diagonal
blocks. To test whether $\beta_1$ is finite we need only the algebra
of fast and slow transfers. To apply \eqref{eq:expansion} we need
blocks for the larger algebra in \eqref{eq:algebra}. Write
\begin{equation}\label{eq:smallalgebra}
 \A=\alg_{\R}\{I,U_i(s),L_i(t):i\in\K,\ s,t\ge0\}\subseteq\B .
\end{equation}
An invariant flag of a unital algebra is a chain
$0=V_0\subsetneq V_1\subsetneq\cdots\subsetneq V_k=\R^d$ of its
invariant subspaces. Its blocks are the quotient spaces $V_j/V_{j-1}$.
We call a flag maximal if no further invariant subspace can be
inserted, so each block is irreducible over $\R$. For an $\A$-block
we use $\Ss_V$ for the same closure of fast products as before.

\begin{theorem}\label{thm:flags}
Suppose $\Rs$ is bounded.
\begin{enumerate}
\item The number $\beta_1$ is finite if and only if $\Ss_V$ is
bounded on every block of a maximal $\A$-invariant flag.
If $\Ss_V$ is unbounded on some such block, then $\ls\to+\infty$.
\item If $\Ss_V$ is bounded on every block of a $\B$-invariant
flag, then
\[
 \lim_{\e\downarrow0}\ls=\max_V b(V).
\]
\end{enumerate}
In particular, if $\lambda_-<\lambda_+$, then fast products are
bounded on all irreducible $\A$-blocks and unbounded on some
irreducible $\B$-block.
\end{theorem}

We use the trace estimate in Lu~\cite[Lemma 2.2, (2.7)]{Aligned}.
For a unital real matrix algebra with basis $T_1,\ldots,T_m$ and
a maximal invariant flag, it reads
\begin{equation}\label{eq:trace}
 \max_V\norm{X^V}\le C\max_j\abs{\tr(T_jX)}
 \qquad(X\text{ in the algebra}).
\end{equation}
In \cite[pp.~9--10]{Aligned} the basis consists of transition
matrices of the switched differential-algebraic equation (DAE).
Changing the basis affects only $C$. The argument applies to both $\A$ and
$\B$ because it uses only closure under multiplication and
irreducibility on each block. Indeed, if all traces in \eqref{eq:trace}
vanish, then $\tr((YX)^l)=0$ for every $Y$ in the algebra and $l\ge1$,
so $YX$ is nilpotent. If $X^V u\ne0$, irreducibility would give
a $Y$ with $Y^V X^V u=u$, a contradiction. Thus the block map
factors through the trace map, proving \eqref{eq:trace}.

Conversely, bounds on the diagonal blocks bound the traces.
Hence for either algebra the traces in \eqref{eq:trace} are bounded
on all fast products exactly when those products are bounded on the
blocks of a maximal flag. For $\B$ this tests for the existence of
a flag as in Theorem~\ref{thm:flags}(2), since boundedness passes
to every refinement.

A prescribed coarser flag can give a different boundedness test.
In Example~\ref{ex:visible} the flag
\[
 0\subsetneq\operatorname{span}\{(0,1,1)\}
   \subsetneq\ker q\subsetneq\R^3
\]
is $\B$-invariant. Indeed, $F$ and $G$ preserve $\ker q$, and $R$
maps $\ker q$ into $\operatorname{span}\{(0,1,1)\}$. The actions
of $U(s)$ on the successive quotients are multiplication by
$f(s)=4(\E^{-s}-\E^{-2s})$, $0$ and $1$, respectively. The fast
products are bounded on each quotient, but on the single block of
$0\subsetneq\R^3$ the powers of $U(\log2)$ are unbounded.

\begin{proof}[Proof of Theorem~\ref{thm:flags}]
\step{(1)}
Fix a maximal $\A$-invariant flag. We choose a basis of $\A$
from matrices $T_j$ occurring in products $(T_j,t_j)$ from
$\Ts_1$, including the empty product, with durations $t_j$ as in
Definition~\ref{def:beta}. If $\beta_1$ is finite, then
$\abs{\tr(T_j U_w)}\le d\E^{\beta_1 t_j}$ since $U_w$ contributes
zero duration. This bounds the blocks by \eqref{eq:trace}.
Conversely, if the fast products are bounded on each block, use on
that block the norm formed by taking the supremum over $\Ss_V$.
As in Proposition~\ref{prop:comparison}, the slow factors are bounded
in this norm by $\E^{bt}$ for some finite $b\ge a$.
Spectral radii are maxima of the radii on the diagonal blocks, so
$\beta_1<\infty$. Divergence follows from
Proposition~\ref{prop:comparison}.

\step{(2)}
By \eqref{eq:algebra} and the exponential series,
$R_i\E^{s(F_i+\e G_i)}\in\B$. Thus every $Y_w(\e)$ preserves the
$\B$-invariant flag of part (2). For $r>\max_V b(V)$ we apply
\eqref{eq:upperV} on each block to arbitrary powers of a word of
physical duration $t$. Taking roots gives
$\rho(Y_w(\e))\le\E^{rt}$ for small $\e$, uniformly in $w$.
The bounds \eqref{eq:bw} and \eqref{eq:alpha} give
$\lambda_+\le\max_V b(V)$. The reverse inequality for $\lambda_-$
follows from Theorem~\ref{thm:contact}.
\end{proof}
{}
\section{When the traditional reduction is exact}\label{sec:reduction}

For bounded fast products, the two inequalities
$\lb\le\lt\le\lambda_*$ in \eqref{eq:order} reflect different
effects. A fast transfer between slow dwells can change the next
slow initial state. The slow dynamics can also contribute to growth
during the fast motion itself. We give a norm test for each effect
and examples in which each inequality is strict.

\subsection{Three tests on the same space}\label{sec:three}
Suppose $\Ss$ is bounded. By Proposition~\ref{prop:comparison} and
Theorems~\ref{thm:contact} and~\ref{thm:potential}, each exponent
below is the infimum of the rates $b\ge a$ satisfying the conditions
in its row. The norm may depend on $b$.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Exponent & Conditions on a norm on $\R^d$ \\
\midrule
$\lb$ & $\norm{L_i(t)}_N\le\E^{bt}$ for $i\in\K$, $t\ge0$ \\
$\lt$ & \eqref{eq:base} \\
$\lambda_*$ & \eqref{eq:base} and \eqref{eq:potential} for some $c,h$ \\
\bottomrule
\end{tabular}
\end{center}
Thus $\lambda_*=\lb$ if and only if for every $b>\lb$ there exist
$N,c,h$ satisfying \eqref{eq:base} and \eqref{eq:potential}.
If $\lb<0$, Theorem~\ref{thm:potential} tests whether the full
system is exponentially stable uniformly in $\e$.
If $\lb>0$, the full exponent is positive for every sufficiently
small $\e$ by \eqref{eq:order}. Section~\ref{sec:sign} addresses
strict signs without a uniform margin.

\subsection{Periodic averaging for a common splitting}\label{sec:common}
We first isolate the effect of motion during a fast word. In the
setting of \cite[Assumption 7]{CHMS}, $P_i=R_i=I$ and the
dimensions are fixed. The slow coordinates are unchanged by every
fast transfer, so $\lt=\lb$. Assume that the fundamental matrices
of the homogeneous switched fast system satisfy
\begin{equation}\label{eq:stablefast}
 \norm{E(s,u)}\le K\E^{-\delta(s-u)}
 \quad (s\ge u),\qquad \partial_s E(s,u)=D_{i(s)}E(s,u)
\end{equation}
with $K,\delta>0$ independent of the signal. The full fast subsystem
with frozen slow coordinate has transition
\[
 \begin{pmatrix}I&0\\ H(s,u)&E(s,u)\end{pmatrix},
 \qquad H(s,u)=\int_u^s E(s,r)C_{i(r)}\dr.
\]
In particular, $\Ss$ is bounded. In the remainder of this subsection
we suppress the label on the blocks along a signal.

For a word $w$ of fast length $S>0$, extend it periodically in both
directions. Let $Y$ be the unique periodic matrix solution of
$Y'=D Y+C$ and put
\begin{equation}\label{eq:averages}
 D_w^{\rm av}=\frac1S\int_0^S(A(s)+B(s)Y(s))\ds,\qquad
 \mathcal M_{\rm av}=\{D_w^{\rm av}:|w|>0\}.
\end{equation}
The convolution $\int_{-\infty}^s E(s,u)C(u)\du$ defines $Y$
and bounds it uniformly. Uniqueness follows from \eqref{eq:stablefast}.
By periodic repetition, $\rho(E(S,0))\le\E^{-\delta S}<1$, so
$Y(0)=(I-E(S,0))^{-1}H(S,0)$. Substitution in \eqref{eq:averages}
recovers the modes of \cite[(7)]{CHMS} for piecewise constant
signals with finitely many intervals per period.

Chitour et al.\ allow measurable switching within a period.
For fixed $S>0$ we approximate the mode signal on $[0,S]$ in
$L^1$ by simple functions with values in the same compact mode
set. We approximate their level sets in measure by finite unions
of intervals, resolving overlaps in a fixed order. For the resulting
piecewise constant signals, variation of constants gives uniform
convergence of $E,H$. By continuity of the inverse in $Y(0)$,
the periodic responses $Y$ and the averages of $A+BY$ converge
as well. Thus replacing finite words in \eqref{eq:averages} by
measurable periodic signals leaves $\overline{\mathcal M_{\rm av}}$
unchanged.

Let $\lambda_{\rm av}$ be the maximal exponent of $\dot x=D(t)x$
under arbitrary switching among $D(t)\in\mathcal M_{\rm av}$.
For both the full and the averaged system, the same $L^1$ approximation
on each fixed time interval preserves the supremum of transition norms.
The lower bound in \cite[Theorem 9]{CHMS} is
$\lambda_{\rm av}\le\lambda_-$. The upper bound there uses a
differential inclusion. We show that the periodic averages alone
determine the limit.
\begin{theorem}\label{thm:periodic}
Under \eqref{eq:stablefast} with the common splitting and no resets,
\[
 \lim_{\e\downarrow0}\ls=\lambda_{\rm av}.
\]
In particular, the traditional exponent is exact if and only if for
every $b>\lb$ there is a slow norm $v$ with
$\norm{\E^{tD}}_v\le\E^{bt}$ for every $D\in\mathcal M_{\rm av}$
and $t\ge0$.
\end{theorem}
\begin{proof}
Let $q=(I\ \ 0)$ and $J(Y)=\binom{I}{Y}$. We identify the limits
in \eqref{eq:pairs}, pass to a norm on the slow space and then
extend a slow norm back to the full space.

\step{Step 1. The limiting pairs}
Uniformly over all words of length $S\ge1$,
\begin{align}
 U_w &= J(H(S,0))q+O(\E^{-\delta S}),\label{eq:commonU}\\
 W_w/S &= J(H(S,0))D_w^{\rm av} q+O(1/S).\label{eq:commonW}
\end{align}
For \eqref{eq:commonW} the integrand in \eqref{eq:integrand} is
\[
 J(H(S,s))\bigl(A(s)+B(s)H(s,0)\ \ \ B(s)E(s,0)\bigr).
\]
Since $H(S,0)-H(S,s)=E(S,s)H(s,0)$ and
$Y(s)-H(s,0)=E(s,0)Y(0)$, the difference from
$J(H(S,0))(A(s)+B(s)Y(s))q$ is bounded by
$C(\E^{-\delta(S-s)}+\E^{-\delta s})$. The integral of this error
is uniformly bounded, so dividing by the duration gives the claimed
estimate. Thus every pair in $\Ds_{\R^d}$ has the form
\begin{equation}\label{eq:commonpair}
 (J(Y_0)q,\, J(Y_0)D q),\qquad D\in\overline{\mathcal M_{\rm av}},
\end{equation}
where $Y_0$ and $D$ are the limits of $H(S,0)$ and $D_w^{\rm av}$
along a common subsequence. The matrices $Y_0$ are uniformly
bounded. Every $D_w^{\rm av}$ occurs in some such pair. Indeed,
repetition of $w$ preserves the average, and along a subsequence
$H(S,0)$ converges.

\step{Step 2. From the ambient space to the slow space}
Suppose $N$ satisfies \eqref{eq:base}--\eqref{eq:support} on the
full space. Consider the quotient norm $v(x)=\min_y N(x,y)$.
Fix a pair in $\Ds_{\R^d}$ and write it as in \eqref{eq:commonpair}.
Since $J(Y_0)q$ is nonexpansive, for every $y$ we have
\[
 v(x)\le N(J(Y_0)x)=N(J(Y_0)q(x,y))\le N(x,y).
\]
Taking the minimum over $y$ gives $N(J(Y_0)x)=v(x)$. If $p$
supports the unit ball of $v$ at $x$, then $p q$ supports that
of $N$ at $J(Y_0)x$. Applying \eqref{eq:support} to
\eqref{eq:commonpair} with this vector and covector gives $pD x\le b$.
Taking the maximum over supporting functionals gives the right
directional derivative of $v$ at $x$ in direction $Dx$. This follows
by writing $v$ as the maximum over the dual unit ball and taking
limits of maximizers. By Step 1 this derivative bound holds
for every $D\in\mathcal M_{\rm av}$. Integration along each flow
gives $\norm{\E^{tD}}_v\le\E^{bt}$. Thus $\lambda_{\rm av}\le b$.

\step{Step 3. Extending a slow norm}
For $b>\lambda_{\rm av}$ the supremum of the norms of all averaged
trajectories from $x$, discounted by $\E^{-bt}$, defines a finite
norm $v$. It bounds each averaged flow, including those in the
closure, at rate $b$. Constant words give $M_i\in\mathcal M_{\rm av}$,
so $b>a$. Define
\[
 N(X)=\max\left\{v(qX),\ \eta\sup_{W\in\Ss}\abs{WX}\right\}.
\]
By uniform boundedness we can choose $\eta>0$ so small that
$N(J(Y_0)x)=v(x)$ for every $Y_0$ arising from a pair in
$\Ds_{\R^d}$ and for $Y_0=-D_i^{-1}C_i$. The fast maps are
nonexpansive since $qW=q$ for $W\in\Ss$ and $\Ss$ is a semigroup.
For the slow maps, $J_i=J(-D_i^{-1}C_i)$ and $M_i\in\mathcal M_{\rm av}$,
so
\[
 N(L_i(t)X)=v(\E^{tM_i}qX)\le\E^{bt}v(qX)\le\E^{bt}N(X).
\]

For a pair in $\Ds_{\R^d}$ written as in \eqref{eq:commonpair},
suppose $N(X)=N^*(p)=pJ(Y_0)qX=1$. Then $v(qX)=1$ and $pJ(Y_0)$
supports the unit ball of $v$ at $qX$. Differentiating the slow
norm bound gives $pJ(Y_0)DqX\le b$, as required in
\eqref{eq:support}. Thus Theorem~\ref{thm:contact} proves the
limit formula. The same discounted norm construction and multiplication
of the individual bounds give the test for equality with $\lb$.
\end{proof}

In \cite[Example 15]{CHMS} the traditional generators are $-1,-3$,
whereas a signal of period two gives a positive averaged generator.
Thus $\lb<0<\lambda_{\rm av}$ there. In the following planar
example we compute the full exponent for every $\e>0$.
\begin{example}\label{ex:drift}
For $h=\pm1$ let
\[
 \dot x=\tfrac12 x-hy,\qquad \e\dot y=h x-y,\qquad R=I .
\]
The two reductions have identity jumps and rate $-1/2$.
The derivative of $x^2+\e y^2$ is $x^2-2y^2$, so $\ls\le1/2$.
For fixed $\e$, the arithmetic mean of the two full generators in
physical time is $\diag(1/2,-1/\e)$. Alternating the signs for
time $\tau/2$ each gives the period map
$I+\tau\diag(1/2,-1/\e)+O_\e(\tau^2)$ as $\tau\downarrow0$.
Its periodic rate tends to $1/2$. Hence
$\lt=-1/2<\ls=1/2$ for every $\e>0$.
\end{example}

\subsection{Alignment in the presence of impulses}\label{sec:aligned}
We next isolate the effect of fast transfers between slow dwells.
For a regular index-one DAE, write $\Pi_i$ for the consistency
projector and $A_i^{\rm diff}$ for the flow matrix of mode $i$.
A structurally aligned perturbation has generator
$A_i^{\rm diff}+\kappa_i(\e)(\Pi_i-I)$, where $\kappa_i(\e)>0$
tends to infinity \cite[Definition 7]{THMS}. The DAE transitions
are $\E^{tA_i^{\rm diff}}\Pi_i$. For a finite family with
$\kappa_i(\e)=1/\e$, Trenn, Haidar, Mason and
Sigalotti~\cite[Definition 9 and Theorem 12]{THMS} prove convergence
to the DAE exponent when these transitions commute pairwise.

For finite families without external resets,
Lu~\cite[Theorem 1.2 and Corollary 2.3]{Aligned} identifies the
limit with the supremum of periodic DAE rates. The transitions may
fail to commute and the relaxation rates may tend to infinity
independently. To compare with our system, take a finite family
satisfying \eqref{eq:aligned} below, with $R_i=I$ and
$\kappa_i(\e)=c_i/\e$. Then $A_i^{\rm diff}=J_i M_i q_i=G_i$,
$L_i(t)=\E^{tG_i}\Pi_i$, and the periodic value is
\[
 \sup_{k\ge1,\ i_1,\ldots,i_k,\ t_1,\ldots,t_k>0}
 \frac{\log\rho\bigl(L_{i_k}(t_k)\cdots L_{i_1}(t_1)\bigr)}
      {t_1+\cdots+t_k}
 =\beta_0 .
\]
Indeed, single factors include the individual rates. Continuity
covers zero durations, including divergence if a zero-duration
product has spectral radius greater than one.

The full-space DAE exponent equals this periodic value when
projection products are bounded on the full space and is infinite
otherwise \cite[Theorem 1.2, (1.6)--(1.7) and p.~4]{Aligned}.
The periodic value itself is infinite if and only if projection
products are unbounded on some irreducible diagonal block for the
projectors and flow matrices \cite[Theorem 1.2, (1.8)]{Aligned}.

We retain the rates $c_i/\e$ and allow compact families with
outgoing resets. Each reset enters both the slow factors and
the free fast transfers in $\Ts_1$. In the coordinates of
\eqref{eq:split}, with $H_i=-D_i^{-1}C_i$, the matrix identities
in \eqref{eq:aligned} mean $D_i=-c_i I$, $C_i=c_i H_i$, $B_i=0$
and $H_i A_i=0$.

\begin{theorem}\label{thm:aligned}
Suppose $\Rs$ is bounded and in every mode
\begin{equation}\label{eq:aligned}
 F_i=c_i(\Pi_i-I),\qquad \Pi_iG_i=G_i\Pi_i=G_i,\qquad
 \inf_i c_i>0 .
\end{equation}
Then $\ls\to\beta_1$, including the value $+\infty$. In particular,
if $\Ss$ is bounded the limit is $\lt$.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:comparison}, $\beta_1\le\lambda_-$,
so it suffices to bound $\lambda_+$ when $\beta_1<\infty$.
We first choose the blocks on which to work, then approximate
each short dwell by a convex combination.

\step{Step 1. A norm on each block}
Fix a maximal invariant flag for $\A$ in \eqref{eq:smallalgebra}.
Under \eqref{eq:aligned} we have $\B=\A$. Indeed, $R_i=U_i(0)$
and $R_i\Pi_i=L_i(0)$. We obtain $R_i G_i^k$ for $k\ge1$ by
differentiating $L_i(t)$ at zero, since
$J_i M_i q_i=\Pi_iG_i\Pi_i=G_i$. Every generator in \eqref{eq:algebra}
is a linear combination of these matrices.

Since $\beta_1<\infty$, $\Ss_V$ is bounded on each block $V$ of
this maximal $\A$-invariant flag by Theorem~\ref{thm:flags}(1).
For $b>\beta_1$, Lemma~\ref{lem:norm} gives a norm on $V$
satisfying \eqref{eq:base}. The required bound for short products
follows as in Proposition~\ref{prop:comparison}, and the spectral
bound holds on every diagonal block.

\step{Step 2. A bound for arbitrary subdivisions}
Write $p=1-\E^{-c_i t/\e}$ for $t>0$. For $0<t\le1$ we have
\begin{equation}\label{eq:mixture}
 R_i Z_i^\e(t)=(1-p)R_i+p L_i(t/p)+O(\e t).
\end{equation}
In fact the exact left side is $(1-p)(R_i-L_i(0))+L_i(t)$.
The difference from the first two terms on the right is
\[
 t\int_0^1\bigl(L_i'(v t)-L_i'(v t/p)\bigr)\,dv .
\]
Since $0\le t/p-t\le\e/c_i$ and the second derivatives are
uniformly bounded on compact intervals, this gives \eqref{eq:mixture}.
The identical scalar estimate for $\E^{bt}$ gives
\[
 \norm{(R_i Z_i^\e(t))^V}_N\le(1-p)+p\E^{b t/p}+C\e t
                 \le\E^{bt}+C'\e t .
\]
For any $r>b$ we can therefore bound all dwells of length at most
$1$ by $\E^{rt}$ for small $\e$. For longer dwells we apply
Lemma~\ref{lem:single} as in Section~\ref{sec:upper}. Multiplication
on each block, \eqref{eq:alpha} and \eqref{eq:bw} give
$\lambda_+\le r$. Letting $r\downarrow b$ and then
$b\downarrow\beta_1$ proves the claim.
\end{proof}

For $R_i=I$, $U_i(s)$ is a convex combination of $I$ and $\Pi_i$.
If $\lb$ is finite, any norm that bounds all slow transfers at rate
$b>\lb$ also bounds the fast ones at rate zero. Thus $\Ss$ is
bounded and $\lambda_*=\lb$. With external impulses a very short
dwell allows $R_i$ to act before relaxation. Even with bounded
$\Ss$ we can then have $\lb<\lambda_*$.

\begin{example}\label{ex:jump}
Take $\ell=2$, $d=3$, $P=I$, $F=\diag(0,0,-1)$ and
$G=\diag(M,0)$ with $M=-I_2+4E_{12}$. Use the reset
$R e_1=e_3$, $R e_3=e_2$, $R e_2=e_1$. All fast products are
Euclidean contractions. The traditional slow jump is $E_{12}$.
It commutes with the slow flow and has square zero, so $\lb=-1$.
An extra free $R$ before the next slow motion gives the slow jump
$E_{21}$, from $R^2$. With this jump the period-$t$ rate is
$-1+t^{-1}\log(4t)$, whose maximum is $4/\E-1>0$.

This is also an upper bound on $\lt$. Every augmented slow jump is
entrywise dominated by $I_2$, $E_{12}$ or $E_{21}$, since the
fast factors are the cyclic permutation times diagonal contractions
with nonnegative entries. The slow flows have nonnegative entries,
so it suffices to consider the three dominating jumps. We merge
intervals separated by $I_2$. A cycle with only identity jumps has
rate $-1$. On a cycle with at least one rank-one jump, the nonzero
eigenvalue, if any, is a product of entries of
the slow flows. Each entry of $\E^{tM}$ is at most
$\E^{(4/\E-1)t}$, using $4t\le\E^{4t/\E}$. Hence
$\lb=-1<\lt=\lambda_*=4/\E-1$ by
Proposition~\ref{prop:comparison} and Theorem~\ref{thm:aligned}.
\end{example}
Together with Example~\ref{ex:drift} this proves the strictness
assertions of Theorem~\ref{thm:summary}.
{}
\section{The cluster interval for arbitrary compact data}\label{sec:grids}

When fast products are unbounded on an irreducible $\B$-block,
Theorem~\ref{thm:flags} need not give a limit. In
Theorem~\ref{thm:osc}, for instance, a small perturbation of a
shear produces spectral growth. We determine both endpoints by
estimating $\ls$ uniformly in $\e$, first from traces over fixed
physical horizons and then from products on grids in fast time.

Let $(F_i,G_i,R_i)$ range over a nonempty compact family with
bounded reset products. For a bounded family we take its closure
without changing any supremum. These hypotheses suffice for the
trace and grid estimates and the strict sign tests. We reinstate
the Hurwitz hypothesis for the slow--fast applications. Unbounded
reset products give $\ls=+\infty$ for every $\e>0$ by
Section~\ref{sec:rates}.

\subsection{Traces over a fixed physical horizon}\label{sec:horizon}
A shear may have large norm and spectral radius one. For a
periodic lower bound we use $\abs{\tr Y}/d\le\rho(Y)$.
An upper bound must also account for the individual spectral
abscissae. If all $R_i=0$, every nonempty completed word has
trace zero, yet the exponent is the largest of these abscissae.

For a completed word $w$ of physical duration $t_w$ let $Y_w$ be
its matrix at parameter $\e$, as in \eqref{eq:completed} with
$H_i=F_i/\e+G_i$. For $T>0$ and $b\in\R$ put
\begin{equation}\label{eq:tracecost}
 \begin{aligned}
 a_\e&=\max_i\alpha(H_i),&
 D_\e(T,b)&=\sup_{0\le t_w\le T}
               \E^{-b t_w}\frac{\abs{\tr Y_w}}d,\\
 b_\e(T)&=\max\left\{a_\e,\ \sup_{0<t_w\le T}
            \frac1{t_w}\log\frac{\abs{\tr Y_w}}d\right\}.
 \end{aligned}
\end{equation}
The empty word gives $D_\e(T,b)\ge1$. Both suprema allow
arbitrarily many marks. We use $b_\e(T)$ to approximate $\ls$
and $D_\e(T,b)$ to test an upper bound $b$. Write $x_+=\max(x,0)$.

\begin{theorem}\label{thm:horizon}
Let $C_d=2d^4(2\log(2^{10}d^6)+d\log(2d))$.
For every $\e,T>0$ and $b\in\R$ we have
\begin{align}
 0\le\ls-b_\e(T)&\le C_d/T,\label{eq:horizon}\\
 \frac{\log D_\e(T,b)}T\le(\ls-b)_+
 &\le (a_\e-b)_++\frac{C_d+4d^4\log D_\e(T,b)}T.
 \label{eq:tracegrowth}
\end{align}
\end{theorem}

\begin{proof}
The lower bounds follow from $\abs{\tr Y_w}/d\le\rho(Y_w)$,
periodic repetition and constant signals. In particular $b_\e(T)$
is finite and $D_\e(T,b_\e(T))=1$. Thus it suffices to prove the
upper bound in \eqref{eq:tracegrowth}, since taking $b=b_\e(T)$
then gives \eqref{eq:horizon}. We estimate short products and long
dwells separately and then group the dwells of an arbitrary word.

\step{Step 1. A norm for short completed products}
Put $D=D_\e(T,b)$, $u=\max(b,a_\e)$, $\tau=T/(2d^4)$, and let
$\mathcal P$ consist of all completed matrices of duration at most
$\tau$ discounted at $u$. This set is bounded at each fixed $\e,T,b$
by the reset norm \eqref{eq:resetnorm}. For a product $Z$ of
at most $2d^3$ matrices from $\mathcal P$,
\[
 \abs{\tr Z^j}\le dD\qquad(1\le j\le d),
\]
since $j(2d^3)\tau\le T$ and $u\ge b$. Write the
characteristic polynomial of $Z$ as $\sum_{j=0}^d c_j x^{d-j}$ with
$c_0=1$. Newton's identities give by induction
\[
 \abs{c_j}\le\frac1j\sum_{k=1}^j \abs{c_{j-k}}\abs{\tr Z^k}
       \le(dD)^j .
\]
For $\abs{\xi}>2dD$ we have
$\sum_{j=1}^d\abs{c_j/\xi^j}<1$. Hence $\rho(Z)\le2dD$.

Breuillard's quantitative form of Bochi's inequality
\cite[Theorem 5, p.~4]{Breuillard} bounds the joint spectral radius of
any bounded family $\mathcal P$ of complex $d$-by-$d$ matrices by
\[
 2^8 d^5\max_{1\le k\le 2d^3}\sup_{Z\in\mathcal P^k}
             \rho(Z)^{1/k}.
\]
Real matrices have the same Euclidean operator norm on complexification.
It follows that the joint spectral radius here is at most $K/2$,
where $K=2^{10}d^6D$. Thus in the norm
\[
 N(x)=\sup_{k\ge0,\,Z\in\mathcal P^k}K^{-k}\abs{Zx}
\]
each member of $\mathcal P$ has operator norm at most $K$.
The comparison constant between this norm and the Euclidean norm
need not be uniform.

\step{Step 2. Long uninterrupted dwells}
We cannot split a long dwell into several completed ones without
introducing extra resets. Fix $i$, put $h=\tau/d$ and
$E=\E^{h(H_i-uI)}$. For $0\le v<h$ let
\[
 X_n=R_i\E^{v(H_i-uI)}E^n\qquad(n\ge0).
\]
The first $d$ terms have norm at most $K$ in $N$, including
$v=n=0$ by closure. Since $\rho(E)\le1$, the coefficient of
degree $d-j$ in its characteristic polynomial has modulus at most
$\binom dj$. The Cayley--Hamilton recurrence gives
$\norm{X_n}_N\le K(2d)^n$ by induction, since
\[
 \sum_{j=1}^d\binom dj(2d)^{-j}
 =(1+1/(2d))^d-1<1.
\]
Consequently a discounted dwell of any duration $s$ has norm at
most $K(2d)^{ds/\tau}$ after its reset.

\step{Step 3. Arbitrary durations}
We group consecutive completed dwells until their duration first
reaches $\tau$, then start a new group. The prefix before the last
dwell has discounted norm at most $K$, and Step 2 bounds the last
dwell. A completed word of duration $t$ contains at most $t/\tau$ such groups
and a possible short remainder, so its discounted norm is at most
\[
 K^{1+2t/\tau}(2d)^{dt/\tau}.
\]
Applying this estimate to the powers of each completed word and
using \eqref{eq:bw} gives
$\ls\le u+(2\log K+d\log(2d))/\tau$.
This is \eqref{eq:tracegrowth}.
\end{proof}

To compare $\ls$ with $\lb$ for the slow--fast system
\eqref{eq:original}, we take lower and upper limits in
\eqref{eq:tracegrowth} as $\e\downarrow0$ at each fixed $T$.
We can then let $T\to\infty$, even when $\Ss$ is unbounded.
The subsequence for a lower limit may depend on $T$.

\begin{corollary}\label{cor:horizon}
Assume the Hurwitz hypothesis. For every $b\ge a$ we have
\begin{align}
 \lambda_-\le b
 &\ \Longleftrightarrow\
 \liminf_{\e\downarrow0}D_\e(T,b)=1
          \quad\text{for every positive integer }T,\label{eq:traceinf}\\
 \lambda_+\le b
 &\ \Longleftrightarrow\
 \limsup_{\e\downarrow0}D_\e(T,b)=1
          \quad\text{for every positive integer }T.\label{eq:tracesup}
\end{align}
The two sets of such $b$ coincide if and only if the extended limit
exists. It then equals their common infimum, with $\inf\varnothing
=+\infty$. If $\lb$ is finite, the limit equals $\lb$ exactly when
\begin{equation}\label{eq:tracebar}
 \lim_{\e\downarrow0}D_\e(T,\lb)=1
                  \qquad\text{for each fixed }T>0 .
\end{equation}
The limit is $+\infty$ exactly when $D_\e(1,0)\to+\infty$.
\end{corollary}
\begin{proof}
By \eqref{eq:alpha}, $a_\e\to a$. Taking lower or upper limits in
\eqref{eq:tracegrowth} gives the forward implications for every
fixed $T>0$. For the reverse implications, the same estimate bounds
the corresponding endpoint by $b+C_d/T$. Letting $T\to\infty$
through integers proves both claims. Since $\lambda_-\ge a$, the
two sets determine the endpoints. For finite $\lb$,
Proposition~\ref{prop:comparison} gives $\lambda_-\ge\lb$, proving
\eqref{eq:tracebar}. The last assertion follows from
\eqref{eq:tracegrowth} at $T=1$ and $b=0$.
\end{proof}

A fixed cap on the number of marks can change the trace test even
when dwell lengths depend on $\e$. In Example~\ref{ex:drift}, fix an
integer $k\ge0$ and restrict the supremum defining $D_\e(1,-1/2)$
in \eqref{eq:tracecost} to words with at most $k$ marks.
We show that this restricted supremum tends to one.

We choose a sequence $\e\downarrow0$ and words with at most $k$
marks such that $\E^{t_w/2}\abs{\tr Y_w}/2$ tends to the upper
limit of the restricted supremum. On a subsequence the
number of marks and the labels are fixed and all durations
converge. For a positive limiting duration $t$, the limiting
matrix is lower triangular with diagonal
$\E^{-t/2},0$ by \eqref{eq:slowlimit}. For a vanishing duration,
\eqref{eq:expansion} and a further subsequence of fast lengths give
diagonal $1,r$ with $0\le r\le1$. These triangular limits bound the
discounted absolute trace by two. After division by $d=2$, the
upper limit is at most one. The empty word gives the matching
lower bound.

With unrestricted marks we can alternate at equal intervals over
$[0,1]$. For fixed $\e$, taking the period to zero as in
Example~\ref{ex:drift} gives
\[
 D_\e(1,-1/2)\ge\frac{\E^{1/2}}2(\E^{1/2}+\E^{-1/\e})
                  \ge \E/2>1.
\]
{}

\subsection{A sequence of algebraic problems}\label{sec:gridtest}
To retain the cycles from Section~\ref{sec:horizon}, we discretize
the flows and keep every reset, even for dwells shorter than a
grid cell. For $0\le z\le1$, recall that
$\theta(z)$ is the fast-time exponent for the generators
$H_i(z)=F_i+zG_i$ and resets $R_i$. For $z>0$ the physical exponent
is $\theta(z)/z$.
\begin{construction}\label{con:grid}
For $0\le z\le1$ and an integer $m\ge2$ put
\begin{equation}\label{eq:gridscale}
 T=m^2,\qquad N=m^{4d^2+2},\qquad h=T/N,\qquad
 E_i=I+h H_i(z).
\end{equation}
Take all compositions $n_1+\cdots+n_l=N$ into positive integers and
all labels $i_1,\ldots,i_l$. A grid product has the form
\begin{equation}\label{eq:gridword}
 D_l E_{i_l}^{n_l}D_{l-1} E_{i_{l-1}}^{n_{l-1}}
                 \cdots D_1 E_{i_1}^{n_1} D_0 ,
\end{equation}
where $D_0\in\Rs$, $D_j\in\Rs R_{i_j}$ for $1\le j<l$, and
$D_l\in\{I\}\cup\Rs R_{i_l}$. Write $\mathcal G_m(z)$ for the maximum
Euclidean operator norm of these products. Let $\mathcal G_{m,k}(z)$
denote the same maximum with each occurrence of $\Rs$ replaced by
all reset strings of length at most $k$, including $I$.
\end{construction}
Here $\Rs R_i=\{W R_i:W\in\Rs\}$. Thus if the label changes, the
outgoing reset is compulsory. A cell boundary with no mark simply
continues the same dwell.

For $n\ge2$ set $I_n=[1/(n+1),1/n]$. At $m=n$ and $z\in I_n$
the fast duration is $T=n^2$ and the physical duration is
$zn^2\in[n^2/(n+1),n]$. With $N,h$ from \eqref{eq:gridscale},
we estimate the physical rate and its extrema on $I_n$ by
\begin{equation}\label{eq:array}
 v_n(z)=\frac{\mathcal G_n(z)^{1/N}-1}{h z},\qquad
 l_n=\min_{z\in I_n}v_n(z),\qquad u_n=\max_{z\in I_n}v_n(z).
\end{equation}
All maxima and minima are over compact sets. For fixed $m$ the
functions $\mathcal G_{m,k}$ increase uniformly to $\mathcal G_m$
on $[0,1]$. Maximization over a fixed compact set gives continuity,
and density of finite strings gives pointwise convergence. The
convergence is uniform by monotonicity and compactness.

For finitely many rational modes and fixed $m,k$, we can express
the truncated problems by real polynomial equalities and inequalities.
We use a unit vector for the norm and a nonnegative $N$th root in
\eqref{eq:array}. For fixed $m$ the same holds without truncation
given a semialgebraic description of $\Rs$. To run these tests we
need the coefficients in an effective form, for instance as rationals
or as real algebraic numbers specified by defining polynomials and
isolating intervals.

The next estimate controls the loss of accuracy from dividing a
fast rate by $z$. We will also use the estimate for $\mathcal G_m$
at fixed $z$ while increasing $m$.

\begin{theorem}\label{thm:grid}
Under the assumptions of this section we have the uniform estimates
\begin{align}
 \tfrac12\E^{\theta(z)m^2}
 \ \le\ \mathcal G_m(z)&\ \le\ m^{2d^2}\E^{\theta(z)m^2}
   &&(0\le z\le1,\ m\text{ sufficiently large}),\label{eq:gridbound}\\
 \sup_{z\in I_n}\abs{v_n(z)-\theta(z)/z}
       &= O\bigl((\log n)/n\bigr).\label{eq:griderror}
\end{align}
The cluster set of $\ls$ as $\e\downarrow0$ is the entire extended
interval
\begin{equation}\label{eq:endpoints}
 [\lambda_-,\lambda_+]=[\liminf_n l_n,\ \limsup_n u_n].
\end{equation}
\end{theorem}

\subsection{A polynomial bound after discounting}\label{sec:poly}
In the proof of Theorem~\ref{thm:grid} we compare exact transfers
with grid products after discounting at rate $\theta(z)$. Each
insertion of a local error splits one exact product in two. If $U$
bounds all discounted exact products up to time $T$, the resulting
error is of order $U^2 T^2/N$ for the grids in \eqref{eq:gridscale}
(see \eqref{eq:gridloss}). We therefore need a polynomial bound
on $U$ uniform in $z$.

Let $M_z(S)$ be the supremum of the norms of fast transitions of
duration $S$. For $S>0$ we include the zero-duration limits described
after \eqref{eq:completed}. We can split any signal into two
admissible pieces by assigning a mark at the cut to the first piece.
This gives submultiplicativity even though arbitrary pieces need
not concatenate. Hence $M_z(S)\ge\E^{\theta(z)S}$ by considering
multiples of $S$ and a bounded remainder.

We use the following discrete estimate of Colbrook and
Stepaniants~\cite[Theorem 2.1, (2.2)]{CS}. If a bounded nonempty family of
$d\times d$ matrices has joint spectral radius one and all its
Euclidean norms are at most $L$, then all products of length $k\ge1$
have norm at most $\Theta_d(Lk)^{d-1}$, where
\[
 \Theta_d=d\left(\frac{2\E d^2}{d-1}\right)^{d-1}\quad(d\ge2).
\]
This holds also for infinite and reducible families. We use it
for a different family of completed words for each horizon and
parameter.

\begin{lemma}\label{lem:poly}
There is a constant $C_0$ independent of $z$ such that
\begin{equation}\label{eq:poly}
 \E^{\theta(z)S}\le M_z(S)\le
 C_0(1+S)^{d^2-1}\E^{\theta(z)S}\qquad(S>0).
\end{equation}
\end{lemma}
\begin{proof}
Take $K,M\ge1$ with $\norm{H_i(z)}\le K$ and $\norm W\le M$
for all $i,z$ and $W\in\Rs$. By \eqref{eq:resetnorm} with $K_R=M$
and the constant signals, $-K\le\theta(z)\le MK$. Subtract
$\theta(z)I$ from the generators. They now have norms at most
$K'=(1+M)K$ and spectral abscissae at most zero.
Every discounted word of duration below $1$ has norm at most
$C_1=M\E^{M K'}$. Every uninterrupted discounted flow of length
$s\le S$ has norm at most $C_2(1+S)^{d-1}$, with
$C_2=\E^{2K'}$. Indeed, in a complex Schur basis the diagonal
evolution is contractive. The strictly upper triangular part has
norm at most $2K'$. Only terms with $0\le j\le d-1$ insertions of
this part can be nonzero, so the bound follows from
$\sum_{j=0}^{d-1}(2K'S)^j/j!\le C_2(1+S)^{d-1}$.

We group successive completed dwells until their duration first
reaches $1$, then start a new group. Each group has a prefix of
length less than $1$ and a last dwell with its reset, so its norm
is at most
\[
 L=C_1 M C_2(1+S)^{d-1}.
\]
Consider all such groups of duration at most $S$, together with
$I$. Periodic repetition before discounting shows that every
product has spectral radius at most one. Since $I$ belongs to the
family, \eqref{eq:discretebw} gives joint spectral radius one.
For $1\le k\le S$ complete groups, the product norm is at most
$\Theta_d(Lk)^{d-1}$ by \cite[Theorem 2.1, (2.2)]{CS}.
The remaining short word and unfinished flow together have norm
at most $L$. Thus the discounted norm is at most
$\Theta_d L^d(1+S)^{d-1}$, even with no complete groups.
This proves \eqref{eq:poly} with $C_0=\Theta_d(C_1 M C_2)^d$.
\end{proof}

\subsection{Sampling one time in every cell}\label{sec:sample}
We compare $M_z(T)$ with $\mathcal G_m(z)$ in two ways. Starting
from a signal we sample one time in each cell. Starting from a
grid product we realize its resets at cell boundaries.
\begin{proof}[Proof of Theorem~\ref{thm:grid}]
We compare exact and sampled transfers for fixed $z$, first on
each cell and then over the entire horizon. As in Lemma~\ref{lem:poly},
let $K,M\ge1$ bound the generator and reset product norms,
respectively. All constants are independent of $z$.

\step{Step 1. Local error}
We divide the fast time interval of an arbitrary signal into $N$
cells of length $h$. Within one cell let $P(v,u)$ denote the pure reset
transfer from $u$ to $v$ with the original marks. We use local
coordinates $0\le u\le v\le h$ and include the marks in $(u,v]$. The exact transfer $X$ has expansion
\begin{equation}\label{eq:cell}
 X=P(h,0)+\int_0^h P(h,u)H_{i(u)}(z)P(u,0)\du+\Delta .
\end{equation}
At order $j$ there are $j+1$ pure reset products, so
$\norm{\Delta}\le M(MK h)^2\E^{MK h}$ by the ordered integral
expansion. This bound is independent of the number of marks.

For $u$ uniform in the cell, \eqref{eq:cell} gives
\[
 \mathbb E\bigl[P(h,u)E_{i(u)}P(u,0)\bigr]-X=-\Delta .
\]
The $O(h^2)$ estimate thus applies to the mean, whereas an
individual sample may have error of order $h$. We sample the cells
independently, so the expected product is the product of the
expectations. Each sampled product has the form
\eqref{eq:gridword}. Samples from the same marked interval occur in
consecutive cells. Every completed interval contributes its
outgoing reset, even if it contains no sample. An unfinished
interval contributes no reset.

Conversely, fix a grid product with finite reset strings. Replace
each $E_i$ by $\E^{hH_i(z)}$, retaining the prescribed resets at
the cell boundaries. The resulting transfer belongs to the closure
of exact transfers of duration $T$. Within each run the flow
continues across unmarked boundaries. We assign each reset string
to the cell on its left, except for an initial string, which goes
into the first cell. With $P_0,P_1$ the reset products assigned to the two ends of
the cell, the exponential series gives
\[
 \norm{P_1 E_i P_0-P_1\E^{h H_i(z)}P_0}
 \le M(MK h)^2\E^{MK h}.
\]
Closure extends this deterministic comparison to $\Rs$.

\step{Step 2. Global error}
After multiplication by $\E^{-\theta(z)h}$, both differences
have norm at most $C_3h^2$, where $C_3=M(MK)^2\E^{2MK}$.
In the first comparison we expand the product of cell expectations
about the exact product. In the second we expand the prescribed
grid product about its exact counterpart.
Any consecutive string of discounted exact cells has norm at most
$U=C_0(1+T)^{d^2-1}$ by Lemma~\ref{lem:poly}, including the empty
string. The term with $j$ error insertions has $j+1$ exact strings.
Summing over the positions gives
\begin{equation}\label{eq:gridloss}
 \abs{\E^{-\theta(z)T}\bigl(\mathcal G_m(z)-M_z(T)\bigr)}
 \le U\bigl((1+C_3 U h^2)^N-1\bigr).
\end{equation}
For the upper bound on $M_z(T)$ we used that the norm of the
expectation is at most the largest sampled norm. For the upper
bound on $\mathcal G_m(z)$ each comparison is deterministic.

The right-hand side is $O(U^2 T^2/N)=O(m^{-2})$ by
\eqref{eq:gridscale}. Inserting \eqref{eq:poly} proves
\eqref{eq:gridbound}. The constants in \eqref{eq:poly} and
\eqref{eq:gridloss} also give direct bounds before the asymptotic
estimate applies.

\step{Step 3. Endpoints}
The functions $T^{-1}\log\mathcal G_m(z)$ converge uniformly on
$[0,1]$ to $\theta(z)$ by \eqref{eq:gridbound}. In particular
$\theta$ is continuous. The logarithms divided by $T$ are uniformly
bounded for large $m$, so
\[
 \frac{\mathcal G_m(z)^{1/N}-1}{h}
 =\frac{\log\mathcal G_m(z)}{T}+O(h)
 =\theta(z)+O\bigl((\log m)/m^2\bigr).
\]
Dividing by $z\in I_m$ proves \eqref{eq:griderror}. The intervals
$I_n$ cover a punctured neighborhood of zero, giving the endpoints
in \eqref{eq:endpoints}. Continuity of $\theta(z)/z$ for $z>0$
gives every intermediate value as a subsequential limit.
\end{proof}

\subsection{Rational samples of the parameter}\label{sec:rationalgrid}
For zero minimum dwell time, continuity of the finite exponent
on bounded mode sets with a fixed set of resets is given in
\cite[Remark 7]{CDHMS}. To replace the continuous optimization in
\eqref{eq:array} by finitely many rational samples, we need a
modulus of continuity. Here we can compare two evolutions with
the same signal and resets, varying only the generators.

\begin{corollary}\label{cor:modulus}
There is a constant $C$ such that
\begin{equation}\label{eq:holder}
 \abs{\theta(z')-\theta(z)}\le C\abs{z'-z}^{1/d^2}
 \qquad(0\le z,z'\le1).
\end{equation}
Formula~\eqref{eq:endpoints} still holds if in \eqref{eq:array}
we use just the endpoints of $I_n$ and the multiples of $n^{-2d^2}$
in $I_n$.
\end{corollary}
\begin{proof}
Put $p=d^2-1$ and $B=\max_i\norm{G_i}$. Along a fixed signal,
let $\Phi_z(t,u)$ be the fast transfer from $u$ to $t$, taking the
initial value after any mark at $u$. Variation of constants gives
\[
 \Phi_{z'}(t,0)=\Phi_z(t,0)
  +(z'-z)\int_0^t\Phi_z(t,u)G_{i(u)}\Phi_{z'}(u,0)\du .
\]
The resets are identical in the two evolutions. For $0<\eta\le1$ let
$A_\eta(t)=C_0(1+t)^p\E^{-\eta t}$. The supremum $X_T$ of
$\E^{-(\theta(z)+\eta)t}\norm{\Phi_{z'}(t,0)}$ over $0\le t\le T$
satisfies, by \eqref{eq:poly},
\[
 X_T\le\norm{A_\eta}_\infty+
    \abs{z'-z}B\norm{A_\eta}_1X_T,\qquad
 \norm{A_\eta}_1\le C_4\eta^{-(p+1)},
\]
with $C_4=C_0\int_0^\infty(1+u)^p\E^{-u}\du$. For sufficiently
close distinct parameters take
$\eta=(2C_4(1+B)\abs{z'-z})^{1/(p+1)}$. The uniform bound on $X_T$
implies $\theta(z')\le\theta(z)+\eta$. Interchanging $z,z'$ proves
\eqref{eq:holder} locally, and boundedness gives the global estimate.

If $z,z'\in I_n$ are at distance at most $n^{-2d^2}$, then
\[
 \left|\frac{\theta(z')}{z'}-\frac{\theta(z)}z\right|
 \le C(n+1)n^{-2}+\norm{\theta}_\infty(n+1)^2 n^{-2d^2}=O(1/n).
\]
By \eqref{eq:griderror} the two sampled extrema therefore give the
same endpoints.
\end{proof}

We return to \eqref{eq:original} with every $D_i$ Hurwitz.
To express the scaled limit in \cite[Proposition 1]{HCDMS} in
terms of the marked exponent $\chi$, observe that completed
words and constant signals give
$\theta(0)\ge\max(0,\chi)$. For any
$r>\max(0,\chi)$, completed products of duration $S$ have norm
at most $C_r\E^{rS}$ by the definition of $\chi$ and boundedness on
bounded intervals. The unfinished fast flow is uniformly bounded by
Lemma~\ref{lem:single}. Hence $\theta(0)\le r$. By continuity
of $\theta$ in \eqref{eq:holder},
\begin{equation*}\tag{\theequation a}\label{eq:scaledlimit}
 \e\ls=\theta(\e)\longrightarrow\theta(0)=\max\{0,\chi\}.
\end{equation*}
For $\chi\le0$ we have $\theta(0)=0$, so $\ls$ is the difference
quotient of $\theta$ at zero. The endpoints in \eqref{eq:endpoints}
are precisely its lower and upper right Dini derivatives.

\subsection{Strict signs at a zero endpoint}\label{sec:sign}
When an endpoint is zero, the stability margin may shrink to zero.
We can still test for a strict sign by refining the grid on each
fixed parameter interval before moving to the next. For this test
we return to general triples and drop the Hurwitz assumption.
\begin{corollary}\label{cor:sign}
Let $(F_i,G_i,R_i)$ range over a nonempty compact family with
bounded reset products. The tests on the right are to hold for
every sufficiently large integer $n$.
\begin{align}
 \ls<0\ \text{for all small }\e>0
 &\ \Longleftrightarrow\
 \exists m\ge n\quad\max_{z\in I_n}\mathcal G_m(z)\le1/4 ,
 \label{eq:neg}\\
 \ls>0\ \text{for all small }\e>0
 &\ \Longleftrightarrow\
 \exists m\ge n\quad\min_{z\in I_n}\mathcal G_m(z)>m^{2d^2}.
 \label{eq:pos}
\end{align}
Equivalently, with $\mathcal G_{m,k}$ in place of $\mathcal G_m$,
the quantifiers after fixing $n$ are
$\exists m\ge n\ \forall k\ge0$ in \eqref{eq:neg} and
$\exists m\ge n\ \exists k\ge0$ in \eqref{eq:pos}. In each case
the chosen integers must work throughout $I_n$.
\end{corollary}
\begin{proof}
A strict sign on a fixed $I_n$ gives a uniform margin for $\theta(z)$
by continuity. As $m\to\infty$, the exponential in \eqref{eq:gridbound}
dominates the polynomial factor, proving the respective tests.
Conversely, wherever $\theta(z)\ge0$ we have $\mathcal G_m(z)\ge1/2$
for all sufficiently large $m$, uniformly in the point. Wherever
$\theta(z)\le0$ the upper bound is $m^{2d^2}$. Since $m\ge n$,
each test excludes both zero and the opposite sign for every
sufficiently large index. The assertions for finite strings follow
from the uniform monotone convergence after \eqref{eq:array}.
\end{proof}

We apply these tests to \eqref{eq:original} with every $D_i$
Hurwitz and $\Rs$ bounded. If $\lb<0$, the traditional reduction
is exponentially stable. The full system is eventually exponentially
stable if and only if \eqref{eq:neg} holds. The prefactor and decay
rate may depend on $\e$. Theorem~\ref{thm:potential} gives the test
for a common estimate.

If $\lb\ge0$, the traditional reduction is not exponentially stable.
For the full system, absence of exponential stability for all
sufficiently small $\e>0$ means that $\ls\ge0$ for all such $\e$.
This is equivalent to
\[
 \min_{z\in I_n}\mathcal G_m(z)\ge1/2
 \qquad\text{for all sufficiently large }n\text{ and all }m\ge n .
\]
Indeed, \eqref{eq:gridbound} gives this bound when $\theta(z)\ge0$.
At any fixed $z$ with $\theta(z)<0$ it gives
$\mathcal G_m(z)\to0$ as $m\to\infty$.

Two one-mode systems illustrate the distinction at zero. We fix
$c=1$ in one system and $c=-1$ in the other. Let $x,y\in\R^2$,
let $J$ be rotation through $\pi/2$, and take
\[
 \dot x=(1-c)Jx+cJy,\qquad \e\dot y=x-y,\qquad R=I.
\]
Both slow exponents are zero. Identifying the plane with $\mathbb C$,
the equation for the eigenvalue near $\mathrm i$ is
\[
 (\xi-\mathrm i(1-c))(1+\e\xi)-\mathrm i c=0 .
\]
The derivative in $\xi$ at $(\xi,\e)=(\mathrm i,0)$ equals one.
Implicit differentiation gives $\xi=\mathrm i+c\e+O(\e^2)$.
The other root has real part $-1/\e+O(\e)$ by the sum of the two
roots. Consequently $\ls=c\e+O(\e^2)$.
{}
\section{Decision problems for rational data}\label{sec:decision}

For finitely many rational modes the tests in Section~\ref{sec:grids}
are algebraic at fixed grid and truncation levels. Can we eliminate
the unbounded integer quantifiers and decide convergence by a
terminating algorithm? We first show why this fails by separating
divergence to $+\infty$ from oscillation. We then prove undecidability
even when the rates remain bounded as $\e\downarrow0$.

\subsection{Spectral growth under repetition of a fast word}\label{sec:expanding}
We encode a discrete matrix product by choosing the unique fast
duration that maximizes a scalar response.

\begin{theorem}\label{thm:decision}
For two rational modes of variable dimension in \eqref{eq:original}
each of the following properties is undecidable.
\begin{enumerate}
\item $\lim_{\e\downarrow0}\ls$ exists in the extended real line.
\item $\lim_{\e\downarrow0}\ls=\lb$.
\item $\ls<0$ for every sufficiently small $\e>0$.
\end{enumerate}
This holds with a common flow, $P_i=I$, a Hurwitz fast block, a finite
reset semigroup and $R_i\Pi_i=0$ for both labels. For the last two
properties it holds even with the promise that the extended limit
exists and $\lb=\lt=-1/2$.
\end{theorem}

We reduce the problem \emph{Unit spectral radius} of Blondel and
Tsitsiklis~\cite[pp.~136, 138, Theorem 2]{BT} to these questions.
Given two rational square matrices $B_0,B_1$ of variable dimension,
it is undecidable whether their joint spectral radius
$\widehat\rho(B_0,B_1)$ in \eqref{eq:discretebw} is at most one.
We may assume $B_0\ne B_1$, since the characteristic polynomial
suffices for a single rational matrix. We use this weak inequality to distinguish a fixed negative
exponent from divergence.

\begin{lemma}\label{lem:gate}
From any such pair one can construct a system with the restrictions
in Theorem~\ref{thm:decision}, with $\lb=\lt=-1/2$ and
\[
 \begin{cases}
 \ls=-1/2\text{ for all sufficiently small }\e>0,
       &\widehat\rho(B_0,B_1)\le1,\\
 \ls\longrightarrow+\infty,&\widehat\rho(B_0,B_1)>1.
 \end{cases}
\]
\end{lemma}
\begin{proof}
For $j=1,2$ let $y_j,w_j$ be slow and fast vectors of the size of
the matrices. With $z_j=y_j+w_j$ we use the common physical flow
\[
 \dot y_j=-2y_j-z_j,\qquad \e\dot w_j=-j z_j .
\]
We add a scalar slow coordinate $\dot x=-x/2$. In mode $i$ the
reset sets $x,y_1,y_2$ to zero and both $z_1,z_2$ to $4B_i(z_1-z_2)$.
The product of any two pure resets is zero. The slow graph has
$z_1=z_2=0$ and the slow exponent in either reduction is $-1/2$.

Starting with both $z_j=v$ and the slow coordinates zero, the next
reset gives the repeated coordinate $f_\e(s)B_i v$. Here $s$ is
the fast length. Lemma~\ref{lem:leak} with $m=2$, $C=-I$,
$D=-jI$ and $\nu=3/2$ gives
\begin{equation}\label{eq:weight}
 f_\e(s)=\E^{-\e s} f(s)
   +O\bigl(\e^2\E^{-3\e s/2}\min(s^2,1)\bigr),\qquad
 f(s)=4(\E^{-s}-\E^{-2s}).
\end{equation}
Since $0\le f\le1$, for all small $\e$ we have
$\abs{f_\e(s)}\le\E^{-\e s/2}$ for all $s>0$.
Indeed $1-\E^{-\e s/2}$ is bounded below by a positive constant
times $\min(\e s,1)$, while
$\e^2\min(s^2,1)\le\e\min(\e s,1)$ for $\e\le1$.

If $\widehat\rho\le1$, repetition gives $\rho(B)\le1$ for every
product $B$ of the $B_i$. At equality their norms may be unbounded.
Each nonempty completed product has image in the repeated-coordinate
space, so \eqref{eq:weight} bounds its
spectral radius by $\E^{-t/2}$ for physical duration $t$.
The individual generators on the $y_j,w_j$ coordinates have
spectral abscissae tending to $-2$ by Lemma~\ref{lem:single}.
The scalar coordinate and \eqref{eq:bw} now give $\ls=-1/2$.

If $\widehat\rho>1$, \eqref{eq:discretebw} gives a
product of length $l$ with spectral radius greater than one. We
choose all $l$ fast durations equal to $\log2$, where $f=1$.
For small $\e$ the spectral radius still exceeds one by a fixed
margin. Since the physical period $\e l\log2$ tends to zero,
repetition gives divergence to $+\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:decision}]
\step{(1)}
We take the direct sum of the system in Lemma~\ref{lem:gate} and
the fixed system in Theorem~\ref{thm:osc}, matching the labels and
placing all slow coordinates first. This preserves all the stated
restrictions. The exponent is the larger of the two exponents,
since either block can use any signal and the transition norm is
the maximum of the two block norms. When $\widehat\rho\le1$ the
oscillating exponent dominates for small $\e$ by \eqref{eq:exactq}
and Proposition~\ref{prop:exactq}. When $\widehat\rho>1$ the limit
is $+\infty$. Thus the extended limit exists exactly when
$\widehat\rho>1$.

\step{(2)}
For the system in Lemma~\ref{lem:gate},
$\lim_{\e\downarrow0}\ls=\lb=-1/2$ exactly when $\widehat\rho\le1$.

\step{(3)}
In Lemma~\ref{lem:gate}, $\ls<0$ for all sufficiently small $\e$
exactly when $\widehat\rho\le1$. Both branches of that lemma have
an extended limit.
\end{proof}

Even with continuous trajectories the integer quantifiers in
\eqref{eq:endpoints} and Corollary~\ref{cor:sign} cannot in general
be replaced by a finite decision procedure. The proof in
Appendix~\ref{sec:continuousdecision} uses the averaging argument
of Section~\ref{sec:lower4}. On each fixed dwell we alternate
between two generators for equal times to approximate the flow
of their mean.

\begin{theorem}\label{thm:decision4}
Each property in Theorem~\ref{thm:decision} is undecidable for six
rational modes of variable dimension with $P_i=R_i=I$, a common
splitting, a common equilibrium graph, Hurwitz fast blocks and
$\lb=\lt=-1/2$. For properties (2) and (3) one may again promise
existence of the extended limit.
\end{theorem}

\subsection{Two projections and finite rates}\label{sec:finite}
In the proofs of Theorems~\ref{thm:decision} and~\ref{thm:decision4}
one alternative is $\ls\to+\infty$. For the convergence problem we
can keep all cluster values in a fixed negative interval. For the
stability problem we can prescribe a limit of zero.

\begin{theorem}\label{thm:boundeddecision}
Consider two rational modes of variable dimension with a common
flow, $P_i=I$, a Hurwitz fast block, and two idempotent resets
generating a finite semigroup. Require $R_i\Pi_i=0$ for both labels.
\begin{enumerate}
\item Existence of the limit is undecidable with
$\lb=\lt=-1/2$ and $-1/2\le\lambda_-\le\lambda_+\le-1/4$.
\item Equality of the limit with $\lb$ is undecidable with bounded
$\Ss$, $\lb=\lt=-1$ and $-1\le\lambda_*\le-3/4$.
\item Eventual exponential stability is undecidable with bounded
$\Ss$, $\lb=\lt=-1$ and $\lambda_*=0$. This holds even if the
alternative is $\ls>0$ for every sufficiently small $\e>0$.
\end{enumerate}
\end{theorem}

To obtain finite rates we encode the input matrices in the time
between projections. We first give the version of the construction
in Section~\ref{sec:lift} that we need for all three parts.
Let $B'_\e=F'+\e A'$ be an auxiliary generator of size $k$ in fast
time with $\alpha(F')<1$. For fixed rectangular matrices $J',H'$
with $H'J'=I$, write
\[
 Q'=J'H',\qquad C'_\e(s)=H'\E^{s B'_\e}J'.
\]
Use \eqref{eq:DC}--\eqref{eq:tworesets} with $m=1$ and
$F',A',Q'$ in place of $F,A,Q$. We refer to this system as the
realization of $B'_\e,Q'$. Its two reductions have rate $-1$.

\begin{lemma}\label{lem:realize}
The exponent of the realization is at least the auxiliary exponent
per unit of physical time with generator $B'_\e$ on the fast clock
and optional projections $Q'$. In particular, it is at least
$\alpha(B'_\e)/\e$ and every periodic rate formed with $C'_\e(s)$
and durations $\e s$.

Suppose all products of $\E^{sB'_\e}$ and $Q'$ of total fast
duration $S$ have norm at most
\begin{equation}\label{eq:auxbound}
 L_\e\E^{b_\e\e S},\qquad L_\e=o(\e^{-2}),\qquad
 b_\e\ge-\nu\quad\text{for some fixed }0<\nu<1.
\end{equation}
Then $\ls\le b_\e$ for all sufficiently small $\e$.
If at $\e=0$ the auxiliary products are bounded, then the
realization has bounded $\Ss$.
\end{lemma}
\begin{proof}
As in \eqref{eq:subdivision}, we subdivide each dwell into
equal parts. On the last part we use label $1$ if the auxiliary
flow ends in $Q'$ and label $0$ otherwise. All earlier parts have
label $0$. The reset for label $0$ in \eqref{eq:tworesets} sets
$y=0$ and copies $z_2$ to $z_1$, leaving the repeated coordinate
unchanged. In the limit we recover every
auxiliary product, including a pure flow if the final label is
also $0$. For each $\e>0$ the lower bound follows by periodic
repetition, continuity of the spectral radius and \eqref{eq:bw}.

For the upper bound we take the supremum of the norms of auxiliary
images discounted at $b_\e$ in physical time, including the empty
product. This defines a norm between the Euclidean norm and $L_\e$
times that norm, in which projections are nonexpansive. In this norm
Lemma~\ref{lem:leak} bounds the realized transfer of fast length $s$
on the repeated coordinate by
\[
 (1+s)\E^{-s}\E^{b_\e\e s}
 + C L_\e\e^2 \E^{-\nu\e s}\min(s^2,1)
 \le\E^{b_\e\e s}.
\]
Here $1-(1+s)\E^{-s}\ge\min(s^2,1)/(2\E)$.
The individual physical generators have spectral abscissae tending
to $-1$ by Lemma~\ref{lem:single}, so \eqref{eq:bw} proves the
upper bound. At $\e=0$ the transfer on the repeated coordinate
is exactly the corresponding auxiliary transfer times
$(1+s)\E^{-s}$. The first fast dwell is uniformly bounded by the
Hurwitz property, and the image of the first reset lies in the subspace of
repeated coordinates. This proves the final assertion.
\end{proof}

To verify \eqref{eq:auxbound} we can bound uninterrupted flows
and products of $C'_\e(s)$ separately. Whenever a projection occurs,
the compressed product lies between $J'$ and $H'$, with one flow
at either end. In our applications the exterior flows are uniformly
bounded after discounting.

We shall specify the compression directly as a finite sum
\begin{equation}\label{eq:directsum}
 C'_\e(s)=\sum_j H_j \E^{s(F_j+\e A_j)} J_j,\qquad C'_\e(0)=I .
\end{equation}
Each term has a constant input map $J_j$ on the right and a constant
output map $H_j$ on the left. We include scalar coefficients in
$H_j$. We form $B'_\e$ by direct sum, stack the $J_j$ to form $J'$
and place the $H_j$ side by side to form $H'$. Thus $H'J'=I$.
Multiplying a term by $\E^{-js}$ amounts to subtracting $jI$ from
its fast generator.

We use two polynomials on $[0,1]$ to select either input matrix
by varying the dwell time. Let $\kappa=16/3$, $v=2x-1/2$ and set
\begin{equation}\label{eq:selector}
 \begin{gathered}
 w(x)=1-(1-\kappa x(1-x))^2,\qquad d(x)=3v^2-2v^3,\\
 p_0(x)=w(x)(1-d(x)),\qquad p_1(x)=w(x)d(x).
 \end{gathered}
\end{equation}
We have $0\le\kappa x(1-x)\le4/3$ and $0\le d(x)\le1$, the
latter by checking the endpoints and stationary points for
$-1/2\le v\le3/2$. Thus $p_i\ge0$, $p_0+p_1=w\le1$,
$p_i(0)=p_i(1)=0$, and
\begin{equation}\label{eq:pick}
 p_i(x_j)=\begin{cases}1&i=j,\\0&i\ne j,\end{cases}
 \qquad x_0=1/4,\quad x_1=3/4 .
\end{equation}

For a distinct rational input pair $B_0,B_1$ of size $n$ put
\[
 r=\widehat\rho(B_0,B_1),\qquad
 L=1+\sum_{i=0}^1\sum_{j,k=1}^n\abs{(B_i)_{jk}},\qquad
 c=1/(64L).
\]
Thus $r\le L$, and both matrices have Euclidean norm at most $L$.
If $r\le1$, all products of the $B_i$ have spectral radius at most
one by repetition. On each block of a maximal invariant flag for
the unital algebra of $B_0,B_1$, these products are bounded by
\eqref{eq:trace}, with products as basis matrices. Each block
therefore admits a norm in which both maps are nonexpansive.

In parts (2) and (3) the compressed maps $C'_\e(s)$ act on
$\R^n$. When $r\le1$, we lift the input flag to the auxiliary
and physical spaces by repeating each subspace $V$ of the flag
in every copy of $\R^n$.
Each block of $F',A',J',H'$ between these copies is a linear
combination of $I_n,B_0,B_1$ and hence preserves $V$. Thus the
flows and resets preserve the resulting flag. By \eqref{eq:bw} it
suffices to bound the exponent on each diagonal block.

\begin{proof}[Proof of Theorem~\ref{thm:boundeddecision}]
\step{(1)}
We first encode the input pair in a slow system, then combine
its dynamics with the oscillation in Theorem~\ref{thm:osc}.
Let $M$ and $P_i^0$ denote the generator and outgoing resets in
\begin{equation}\label{eq:gatematrix}
 \dot x=-c x,\qquad \dot y=4c x-2c y,\qquad
 P_i^0(x,y)=(B_i y,0),\qquad x,y\in\R^n .
\end{equation}
The exponent of this system is
\begin{equation}\label{eq:gammagate}
 \gamma=\max\left\{-c,\ \sup_{t>0}\frac{\log(r f(ct))}{t}\right\},
 \qquad f(u)=4(\E^{-u}-\E^{-2u}).
\end{equation}
Indeed, starting from $y=0$, a dwell of length $t$ followed by a
reset gives $x^+=f(ct)B_i x$. Any two pure resets multiply to zero.
Each product of $k$ input matrices has spectral radius at most $r^k$.
Conversely, taking equal lengths and applying \eqref{eq:discretebw}
recovers the supremum in \eqref{eq:gammagate}.
The formula follows from \eqref{eq:bw}. We have $\gamma\le 4cr\le1/16$
since $f(ct)\le4ct$ and $\log u\le u$ for $u>0$. Also $\gamma\le0$
exactly when $r\le1$, since the scalar response attains its maximum
at $ct=\log 2$.

Write $C_\e(s)=H\E^{sB_\e}J$ for \eqref{eq:compressed} and
$M'=M-\tfrac58 I$ for the shifted generator of \eqref{eq:gatematrix}.
We use the first tensor factor for the oscillation in
\eqref{eq:compressed} and the second for the dynamics in
\eqref{eq:gatematrix}. With the weights in \eqref{eq:selector}
the compression is
\begin{equation}\label{eq:combination}
 \begin{aligned}
 C'_\e(s)={}&(1-w(z)) C_\e(s)\otimes\E^{t M'}\\
       &+\E^{-gt}I_2\otimes
            \bigl(p_0(z)P_0^0+p_1(z)P_1^0\bigr)\E^{t M'},
       \qquad z=\E^{-2s},\quad t=\e s .
 \end{aligned}
\end{equation}
Here $g=1/8$. Write $1-w(z)=\sum_{j=0}^4 a_jz^j$ and
$p_i(z)=\sum_{j=1}^7 d_{ij}z^j$. For the two lines of
\eqref{eq:combination} the generators in \eqref{eq:directsum} are
$B_\e\otimes I_{2n}+\e I_{14}\otimes M'$ and
$\e I_2\otimes(M'-gI_{2n})$, respectively, each shifted by $-2jI$
for the power $z^j$. The corresponding input and output maps are
\[
 \begin{aligned}
 J_{1j}&=J\otimes I_{2n}, & H_{1j}&=a_j H\otimes I_{2n},\\
 J_{2j}&=I_{4n},          & H_{2j}&=I_2\otimes\sum_{i=0}^1 d_{ij}P_i^0 .
 \end{aligned}
\]
Thus $\alpha(F')=0$, and $C'_\e(0)=I$ by \eqref{eq:selector}.
We add a scalar slow coordinate with generator $-1/2$ and reset
it to zero. Then $\lb=\lt=-1/2$.

Fix $\eta>0$. Products of the flow of $M$ and the $P_i^0$ have
a common bound $K_\eta$ after discounting at $\gamma+\eta$ by
the definition of the exponent and boundedness on short times.
The same bound holds with instantaneous resets by closure. Each
product from \eqref{eq:combination} is a convex combination of
tensor products. The first factors are products of $C_\e(s)$
and $\E^{-gt}I_2$, bounded by $\e^{-1/2}$ after discounting at
$q(\e)$ by \eqref{eq:compressed}--\eqref{eq:exactq}. The second
factors have bound $K_\eta$ after discounting at
$\gamma-5/8+\eta$. At the sum of these rates the exterior flows
are uniformly bounded by \eqref{eq:driven} and the same bound
on the uninterrupted flow of $M$. Hence Lemma~\ref{lem:realize}
applies with $b_\e=q(\e)+\gamma-5/8+\eta\ge-3/4-c$ and
$L_\e=O_\eta(\e^{-1/2})$. Including the scalar gives
\begin{equation}\label{eq:combinationupper}
 \ls\le\max(-1/2,q(\e)+\gamma-5/8+\eta)
\end{equation}
for all sufficiently small $\e$.

For the reverse bound consider any sequence along which the phase
$\ell/8$ tends to $\phi$ modulo $\pi$, where $\ell=\log(1/\sqrt\e)$.
Choose $u$ attaining $P(\phi)$ and set $s=\ell+u$. Then
$t=\e s\to0$ and $w(\E^{-2s})=O(\e)=o(t)$. On an eigenline of
$C_\e(s)$ for its largest eigenvalue, the multiplier is
$1+t(P(\phi)-g)+o(t)$ by \eqref{eq:compressed}. We restrict
\eqref{eq:combination} to the tensor product of this line with
$\R^{2n}$. Identifying the resulting subspace with $\R^{2n}$, we obtain
\[
 I+t\bigl((P(\phi)-g)I+M'\bigr)+o(t).
\]
Its $\lfloor T/t\rfloor$th power tends to the corresponding flow
of duration $T$ for each $T>0$. To realize the resets, we use the
fixed fast lengths $s_i=-\tfrac12\log x_i$. By \eqref{eq:pick} the
compression is then exactly $\E^{-g\e s_i} I_2\otimes P_i^0\E^{\e s_i M'}$.
It preserves the same tensor subspace and tends there to $P_i^0$
in vanishing physical time. We thus recover every fixed periodic
word of \eqref{eq:gatematrix}, including uninterrupted flow, with
a limiting shift in rate of $P(\phi)-g-5/8$. By Lemma~\ref{lem:realize},
continuity of the spectral radius and \eqref{eq:bw}, the lower
limit along the sequence is at least $P(\phi)-g-5/8+\gamma$.

The scalar gives $-1/2$. Letting $\eta\downarrow0$ in
\eqref{eq:combinationupper} and using compactness of the phase
circle, we get
\begin{equation*}\tag{\theequation a}\label{eq:truncatedphase}
 \ls=-\tfrac12+\max\left(0,\
      \gamma+P\left(\tfrac1{16}\log(1/\e)\right)-\tfrac14\right)+o(1).
\end{equation*}
Since $\gamma\le1/16$, $P(\pi/2)\le1/(8\E)$ and $\max P=1/4$,
\[
 \lambda_-=-1/2,\qquad
 \lambda_+=-1/2+\max(0,\gamma)\le-1/4 .
\]
By \eqref{eq:gammagate} the limit exists exactly when $r\le1$.

\step{(2)}
To test equality with the traditional exponent we use the compression
\begin{equation}\label{eq:equalityprojection}
 C'_\e(s)=\E^{-t}\left(\E^{-s} I+
        (1-\E^{-s})\sum_{i=0}^1 p_i(\E^{-ct}) B_i\right),
 \qquad t=\e s .
\end{equation}
This is \eqref{eq:directsum} with scalar generators
$-a-\e(1+cj)$, $a=0,1$ and $0\le j\le7$, tensored with $I_n$.
Their exterior flows are bounded by $\E^{-t}$. We have
$\alpha(F')=0$, $C'_\e(0)=I$ and $C'_0(s)=\E^{-s}I$.
Consequently the unperturbed auxiliary products are bounded,
and Lemma~\ref{lem:realize} gives bounded $\Ss$.

In Euclidean norm the sum in \eqref{eq:equalityprojection} is
bounded by
\[
 Lw(\E^{-ct})\le 2\kappa L ct\le t/4\le\E^{t/4}.
\]
Thus $\norm{C'_\e(s)}\le\E^{-3t/4}$, and
Lemma~\ref{lem:realize} gives $\ls\le-3/4$ for small $\e$.
Theorem~\ref{thm:summary} yields $-1\le\lambda_*\le-3/4$.
When $r\le1$, the norm of the sum on each input block is at most
$w(\E^{-ct})\le1$. Thus the compression has norm at most $\E^{-t}$
there. Applying Lemma~\ref{lem:realize} on each block at every
fixed rate above $-1$ gives $\lambda_*=-1$.

If $r>1$, choose a word of the $B_i$ with spectral radius
greater than one. For each occurrence of $i$ take physical
duration $t_i=-c^{-1}\log x_i$. By \eqref{eq:pick},
$\E^{t_i} C'_\e(t_i/\e)\to B_i$. The lower bound in
Lemma~\ref{lem:realize} applied to this fixed word gives
$\lambda_*>-1$. Hence equality is equivalent to $r\le1$.

\step{(3)}
To obtain a zero limit we let the input matrices act on a longer
time scale. With $d_{ij}$ the coefficient of $x^j$ in $p_i(x)$,
let $a_{j,\e}(s)$ be the first component of
\begin{equation}\label{eq:filter}
 x'=\e v,\qquad v'=-v-j\e x,\qquad (x(0),v(0))=(1,-1)
\end{equation}
in fast time. Define
\begin{equation}\label{eq:zeroprojection}
 \begin{gathered}
 h_{i,\e}(s)=\sum_{j=1}^7 d_{ij}a_{j,\e}(s),\qquad
 G_\e(s)=\abs{h_{0,\e}(s)}+\abs{h_{1,\e}(s)},\\
 C'_\e(s)=\E^{-s}I+(1-\E^{-s})\sum_{i=0}^1 h_{i,\e}(s) B_i .
 \end{gathered}
\end{equation}
Equation~\eqref{eq:directsum} uses a block $-I_n$ and copies of
\eqref{eq:filter} tensored with $I_n$, with and without the
shift $-I$. Again $\alpha(F')=0$, $C'_\e(0)=I$ and
$C'_0(s)=\E^{-s}I$ because $p_i(1)=0$. The unperturbed flows are
bounded, so $\Ss$ is bounded.

Write $\tau=\e^2s=\e t$ with $t$ in physical time. For small
$\e$ the two roots in \eqref{eq:filter} are $-\alpha_j,-\beta_j$,
where
\begin{equation*}\tag{\theequation a}\label{eq:filterroots}
 \alpha_j=(1-\sqrt{1-4j\e^2})/2=j\e^2+O(\e^4),
 \qquad \beta_j=1-\alpha_j .
\end{equation*}
The generators are uniformly diagonalizable since the roots stay
separated, and their flows are bounded by $C\E^{-\tau}$.
The initial derivative is $-\e$, so
\begin{align}
 a_{j,\e}(s)
 &=\frac{\beta_j-\e}{\beta_j-\alpha_j}\E^{-\alpha_j s}
   +\frac{\e-\alpha_j}{\beta_j-\alpha_j}\E^{-\beta_j s}
       \notag\\
 &=(1-\e)\E^{-j\tau}+\e\E^{-s}+O(\e^2) .\label{eq:filterexpand}
\end{align}
The error is uniform in $s\ge0$. Indeed
$\alpha_j\ge j\e^2$ and the two exponential errors are bounded by
$C\e^2\tau\E^{-j\tau}$ and $C\e^2 s\E^{-s/2}$, respectively.
The fast term $\e\E^{-s}$ cancels in each $h_{i,\e}$ since
$p_i(1)=0$. Consequently
\begin{align}
 h_{i,\e}(s)&=(1-\e)p_i(\E^{-\tau})+O(\e^2),\label{eq:filterselect}\\
 G_\e(s)&\le\min\{1-\e/2,\,C\E^{-\tau},\,C(\tau+\e^2)\}
                  \label{eq:filterbounds}
\end{align}
for all small $\e$. The second bound in the minimum follows
directly from the flows, the third from $w(\E^{-\tau})\le2\kappa\tau$.

For any input pair, \eqref{eq:filterbounds}
gives $L G_\e(s)\le1$ in a fixed neighborhood of $\tau=0$ for
all small $\e$. Elsewhere $L G_\e(s)\le L$, so
$L G_\e(s)\le\E^{K\tau}$ for some fixed $K>0$. In \eqref{eq:zeroprojection}
the convex combination is between $I$ and $\sum_i h_{i,\e}(s)B_i$.
Taking absolute values of the coefficients inside the sum, we
obtain in the Euclidean norm
\[
 \norm{C'_\e(s)}\le\E^{-s}+(1-\E^{-s})L G_\e(s)\le\E^{K\tau}.
\]
The exterior flows are uniformly bounded. From Lemma~\ref{lem:realize},
\[
 -\alpha_1/\e\le\ls\le K\e ,
\]
so the limit is always zero. We must still determine the sign.

Suppose $r\le1$. On each input block we use the norm in which
both input matrices are nonexpansive. We claim that for some
$\delta>0$ and all sufficiently small $\e$,
\begin{equation}\label{eq:zeromargin}
 \norm{C'_\e(s)}
 \le \E^{-s}+(1-\E^{-s})G_\e(s)
 \le \E^{-\delta\e\tau}\qquad (s\ge0).
\end{equation}
For $\tau\ge T$ with $T\ge1$ large, the middle expression is at
most $(1+C)\E^{-\tau}\le\E^{-\tau/2}$ by \eqref{eq:filterbounds}.
For $0\le\tau\le T$ it is at most
\[
 1-\tfrac12\e(1-\E^{-s})
 \le 1-\frac{1-\E^{-1}}{2T}\e\tau ,
\]
since $\min(s,1)\ge\tau/T$. This proves \eqref{eq:zeromargin}.
Since $\tau=\e t$, the exponent $-\delta\e\tau$ in
\eqref{eq:zeromargin} corresponds to the physical rate
$-\delta\e^2$. With the exterior flow bound $C\E^{-\tau}$,
Lemma~\ref{lem:realize} gives this upper rate on every block,
so $\ls\le-\delta\e^2<0$ for small $\e$.

For $r>1$ we choose a product of the $B_i$ with spectral radius
greater than one as in part (2), now with fast durations
$s_i=-\e^{-2}\log x_i$. By \eqref{eq:filterselect} the compressed
factors tend to $B_i$. The spectral radius of their product
exceeds one by a fixed margin, and the physical period is a fixed
positive constant divided by $\e$. Hence $\ls\ge\delta'\e>0$
for some $\delta'>0$ and all small $\e$. Thus eventual exponential
stability holds exactly when $r\le1$.
\end{proof}
{}
\appendix
\section{Oscillation with a common splitting and no impulses}\label{sec:nojumps}

To prove Theorem~\ref{thm:nojumps} we approximate the projection
$Q$ of Section~\ref{sec:virtual} by the continuous flow of $Q-I$.
The two coordinates observed by $H$ must still couple at different
orders. We obtain the weaker coupling from the slow equation through
a rotation in fast time. With a second pair of coordinates each fast
block is Hurwitz, yet arbitrarily rapid switching preserves the
rotation in the limit. To bound every signal we estimate the
transfer between consecutive projections and then sum over the
possible projection times. A two-dwell period of the averaged
system gives the matching lower bound.

\subsection{Four rational modes}\label{sec:four}
We use complex coordinates, with imaginary unit $\mathrm i$. Replacing
each complex entry by its real $2$-by-$2$ matrix preserves Euclidean
operator norms and spectral radii. We keep the notation of
\eqref{eq:virtual} for the seven pairs of coordinates. Write
\[
 J_0=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 D_0=-I_2+\omega J_0,\qquad \omega=g=1/8.
\]
Choose $\eta_1,\eta_2\in\mathbb Q(\mathrm i)$ by
\begin{equation}\label{eq:Vchoice}
 \tfrac12(\eta_2 I_2-\eta_1 J_0)=(D_0+\mathrm i I_2)^{-1},
 \qquad V=\begin{pmatrix}0&\eta_1\\0&\eta_2\end{pmatrix}.
\end{equation}
Let $\mathcal V$ on $\mathbb C^{14}$ map $e$ to $f$ by $V$ with
all other blocks zero. We use two properties of this choice.
First, $\mathcal VQ=0$, since $J$ initializes $e$ along the first
axis. Second,
\begin{equation}\label{eq:anti}
 V(D_0+\mathrm i I_2)=I_2+E,\qquad EJ_0=-J_0E .
\end{equation}
Indeed $V-(\eta_2 I_2-\eta_1 J_0)/2$ anticommutes with $J_0$ and
$D_0+\mathrm i I_2$ commutes with it.

\begin{construction}\label{con:four}
For $\sigma\in\{+,-\}$ and $j\in\{0,1\}$ set
\begin{equation}\label{eq:fourmatrices}
 \begin{gathered}
 C_\pm=\begin{pmatrix}0&\pm1\\ \mp1&-1\end{pmatrix},\qquad
 A_0=F,\qquad A_1=Q-I_{14},\\
 D_{\sigma j}=\mathrm i I_{28}+C_\sigma\otimes I_{14}+I_2\otimes A_j,
 \qquad K=\mathrm i g I_{28}+I_2\otimes\mathcal V .
 \end{gathered}
\end{equation}
With slow and fast variables $y,w\in\mathbb C^{28}$ take
\begin{equation}\label{eq:continuousmodes}
 \dot y=-y+K D_{\sigma j}z,\qquad
 \e\dot w=D_{\sigma j}z,\qquad z=w+y .
\end{equation}
There are no resets, and the coordinates of \eqref{eq:original} are
the real and imaginary parts of $y$, then those of $w$.
\end{construction}

The eigenvalues of $C_\pm$ have real part $-1/2$ and
$\alpha(A_j)=0$, so each $D_{\sigma j}$ is Hurwitz. The equilibrium
graph is $z=0$ and the slow generator is $-I$. Every fast transfer
preserves $y$. Hence every jump in both reductions is the identity
and $\lb=\lt=-1$.

In fast time, switching among the homogeneous equations
$v'=D_{\sigma j}v$ gives maximal Lyapunov exponent zero.
Up to a scalar of modulus one, each transition is the tensor product of the
transitions for $C_\sigma$ and $A_j$. The first is contractive
since $C_\pm+C_\pm^\top\le0$. For the second, the identity
$\E^{t(Q-I)}=\E^{-t}I+(1-\E^{-t})Q$ reduces the estimate to
products of $\E^{sF}$ and $Q$. In \eqref{eq:compressed} at $\e=0$
the matrices are triangular with diagonal in $[0,1]$ and off-diagonal
entry bounded in modulus by $s$. Since the exterior flows are
bounded, the norms grow at most linearly in total time. Conversely,
with $j=0$ fixed, equal alternation of the signs approximates the
flow with $C_\sigma$ replaced by $\bar C=(C_++C_-)/2=\diag(0,-1)$,
by the product formula for matrix exponentials. This flow has
spectral radius one at all times.

In the full fast system at $\e=0$ we have $y'=0$ and
$z'=D_{\sigma j}z$. Thus $\theta(0)=0$. Since every $R_i=I$,
we can place a mark at any observation time without changing the
transfer. Hence $\chi=\theta(0)=0$.

\subsection{The scaled equations}\label{sec:rescale}
We separate the effect of the slow decay from the perturbation
of the fast block. In fast time, write $D=D_{\sigma j}$ and put
$d_0=y-\e K w$. Then
\[
 z'=(I+\e K)D z-\e y,\qquad d_0'=-\e y,\qquad
 y=(I+\e K)^{-1}(d_0+\e K z).
\]
For the rest of the proof of Theorem~\ref{thm:nojumps} set
\[
 \delta=\sqrt{\e},\quad \ell=\log(1/\delta),\quad
 p=P(\omega\ell),\quad h=1+\mathrm i g\e .
\]
On $\mathbb C^{14}$ let $S_\delta$ multiply the first components
of $x,a,b$ and both components of $e$ by $\delta$, leaving all
other coordinates unchanged. Write $W_\delta=\diag(\delta,1)$.
Then $S_\delta J=J W_\delta$ and
\[
 H_\delta=W_\delta H S_\delta^{-1},\qquad
 Q_\delta=S_\delta Q S_\delta^{-1}=J H_\delta .
\]
In $H_\delta$ only the coefficient of the first component of $v$
changes, from $1$ to $\delta$. In particular $H_\delta J=I_2$,
and all these projections are uniformly bounded. Put
$A_{0,\delta}=F$ and $A_{1,\delta}=Q_\delta-I$.

Use coordinates $Z=(I_2\otimes S_\delta)z$ and
$Y=\delta^{-1/2}(I_2\otimes S_\delta)d_0$. We compare the exact
scaled system with the block diagonal system
\begin{equation}\label{eq:base4}
 \begin{aligned}
 Z'&=\bigl((\mathrm i-g\e)I
       +h(C_\sigma\otimes I+I\otimes A_{j,\delta})
       +\delta T_{\sigma j}\bigr) Z,\\
 Y'&=-\e Y,\qquad
 T_{\sigma j}=(I_2\otimes\mathcal V)D_{\sigma j}.
 \end{aligned}
\end{equation}
The exact scaled generator and the generator of \eqref{eq:base4}
differ by $O(\e\sqrt{\delta})$ in norm.
Indeed the conjugate of $\e K$ is
$\mathrm i g\e I+\delta I_2\otimes\mathcal V$, of norm $O(\delta)$.
Also $\mathcal VQ_\delta=\mathcal VQ=0$, so $T_{\sigma j}$ is
independent of $\delta$. In the expression for $y$, the inverse
in the scaled coordinates is $I+O(\delta)$. Thus the two errors
on the diagonal are $O(\e\delta)$ and both off-diagonal blocks
are $O(\e\sqrt{\delta})$. These changes of norm depend on $\e$
but leave the exponent at each $\e$ unchanged.

\subsection{An upper bound between projections}\label{sec:gaps}
Consider the $Z$ equation of \eqref{eq:base4} with the scalar
$\mathrm i-g\e$ removed. During intervals with $j=1$ we expand the
evolution due to $h(Q_\delta-I)$ in a series of insertions of
$Q_\delta$. We first bound the transfer between consecutive insertions.

Let $C_\sigma^\sharp=h C_\sigma-\e^2 I_2$ and let $U(t,u)$ be the
transition for $C_\sigma^\sharp$. With $P_2=\diag(0,1)$,
\begin{equation}\label{eq:signenergy}
 C_\sigma^\sharp+(C_\sigma^\sharp)^*\le -P_2,\qquad
 \int_0^t\bigl(\norm{P_2U(v,0)}^2+\norm{U(t,v)P_2}^2\bigr)\,dv\le4 .
\end{equation}
The star denotes the conjugate transpose. The first inequality
follows by bounding $4g\e\abs{x_1 x_2}$ by
$4g^2\e^2\abs{x_1}^2+\abs{x_2}^2$. For the integral, apply the
energy inequality to each coordinate vector forward and to each
coordinate covector backward. In particular $U$ is contractive.

We measure all three durations in fast time. On an interval of
length $t=S+R$, the signal spends time $S$ in $j=0$ and time $R$
in $j=1$. Denote by $B$ the transfer on this interval with generator
\begin{equation}\label{eq:gapgen}
 C_\sigma^\sharp\otimes I+{\bf1}_{\{j=0\}} h I\otimes F
       +\delta T_{\sigma j}.
\end{equation}
We use $\mathcal H=I_2\otimes H_\delta$ and
$\mathcal J=I_2\otimes J$ for observation and insertion.
Since $I_2\otimes Q_\delta=\mathcal J\mathcal H$, we need
$\mathcal H B\mathcal J$ between two projections and $B$ itself
at the ends of the time interval.
\begin{lemma}\label{lem:gaps}
There is a constant $C$ independent of the interval, signal and
sufficiently small $\e>0$ such that $\norm B\le C(1+\delta R)$ and
\begin{align}
 \norm{\mathcal H B\mathcal J}
 &\le \exp\left(\e p S+\frac{C\e}{\sqrt\ell}(S+R)\right) b_\e(R),
 \label{eq:gapgrowth}\\
 b_\e(R)&=1+C\e R^2/\sqrt\ell+
                C\delta R\,{\bf1}_{\{R>\delta^{-1/4}\}} .\label{eq:gapcost}
\end{align}
\end{lemma}
\begin{proof}
We expand $B$, estimate the entries of its compression and then
compare the errors with the decay in each range of $S$.

\step{Step 1. A single insertion}
Each $T_{\sigma j}$ acts only from the two copies of $e$ to the
two copies of $f$. The other terms in \eqref{eq:gapgen} preserve
the $f$ subspace, so no component can return from $f$ to $e$.
Thus the expansion in $\delta T_{\sigma j}$ stops after one insertion.
Without an insertion the transfer is $U(t,0)\otimes\E^{h S F}$.
On $e$ and $f$, a total active time $u$ contributes
$\E^{h u D_0}$ of norm at most $\E^{-(1-g\omega\e)u}$. Since $U$
is contractive, integrating the insertion over the interval gives
\begin{equation*}\tag{\theequation a}\label{eq:oneinsertion}
 \norm{B-U(t,0)\otimes\E^{h S F}}
 \le \delta (S+R)\max_{\sigma,j}\norm{T_{\sigma j}}\,
                         \E^{-(1-g\omega\e)S}.
\end{equation*}
This proves the bound for $B$.

\step{Step 2. The compression}
Without an insertion, $\mathcal H B\mathcal J$ is
\[
 U(t,0)\otimes\bigl[(1-h S\E^{-2hS})I_2+
       \delta h S\E^{-hS}\cos(\omega h S)E_{12}\bigr].
\]
An insertion contributes only to the block with matrix unit $E_{21}$
in the second tensor factor. For $j=0$ the map from $e$ to $f$ is
$I_2\otimes(I_2+E)+C_\sigma\otimes V$ by \eqref{eq:anti}. The
first summand contributes a tensor factor $U(t,0)$. In terms of
elapsed time in $j=0$, its other factor before observation is
\begin{equation}\label{eq:integralanti}
 \int_0^S\E^{h(S-u)D_0}(I_2+E)\E^{h uD_0}\du
 =S\E^{h S D_0}+
 \E^{-h S}\frac{\sin(\omega h S)}{\omega h}\,E .
\end{equation}
Indeed, the integrand for the term involving $E$ contains
$\E^{\omega h(S-2u)J_0} E$. The first term of \eqref{eq:integralanti}
gives the cosine in the lower off-diagonal entry.

For an insertion of $C_\sigma\otimes V$ at time $v$, let $u$ be
the time already spent in $j=0$. Before multiplying by $\delta$,
we estimate the two tensor factors separately.
\begin{equation*}\tag{\theequation a}\label{eq:signinsertion}
 \begin{aligned}
 \int_{\{0<v<t:\,j(v)=0\}}\norm{U(t,v)C_{\sigma(v)}U(v,0)}\,dv
     &\le C\min(S,\sqrt S),\\
 \norm{\E^{h(S-u)D_0}V\E^{huD_0}}
     &\le \norm V\E^{-(1-g\omega\e)S}.
 \end{aligned}
\end{equation*}
For the first estimate, contractivity gives the bound $CS$.
Every nonzero entry of $C_\sigma$ is in its second row or second
column, so \eqref{eq:signenergy} and Cauchy--Schwarz also give
$C\sqrt S$. The second estimate uses the decay on $e$ and $f$.
On $j=1$ the insertion is
$(C_\sigma+(\mathrm i-1)I)\otimes V$ on these coordinates.
Since $V e_1=0$ and $J$ initializes $e$ along $e_1$, its contribution
has the additional factor $\min(S,1)$ from the rotation before
the insertion.

Keeping the first term of \eqref{eq:integralanti} and setting
$h=1$ in the leading entries gives the real second tensor factor
\[
 (1-S\E^{-2S})I_2+\delta S\E^{-S}\cos(\omega S)(E_{12}+E_{21}).
\]
Its diagonal is positive and $\norm{U(t,0)}\le1$. Including the
errors and the other insertions gives, for constants $C,c$,
\begin{align}
 \norm{\mathcal H B\mathcal J}
 &\le 1-S\E^{-2S}+\delta S\E^{-S}\abs{\cos(\omega S)}
       + C\e S(1+S)\E^{-2S} \notag\\
 &\quad+C\delta\E^{-(1-c\e)S}
   \bigl(\e S(1+S)+\min(S,\sqrt S)+ R\min(S,1)\bigr).
 \label{eq:beforebalance}
\end{align}
The terms containing $\e(1+S)$ account for
replacing $h$ by $1$ in the leading entries, by differentiation
on the segment from $1$ to $h$.

\step{Step 3. Comparison with the diagonal loss}
For $S\le\ell/2$ we have $\delta\E^S\le\sqrt\delta$. If also
$R\le\delta^{-1/4}$, the positive terms after $1-S\E^{-2S}$ in
\eqref{eq:beforebalance} sum to at most $S\E^{-2S}$ for small $\e$.
For larger $R$ it suffices to add $C\delta R$. For $S\ge2\ell$,
the positive terms after $1-S\E^{-2S}$ sum to at most
$C\e(S+R)/\sqrt\ell$.

It remains to consider $\ell/2\le S\le2\ell$. Using
\[
 C\delta R\E^{-S}
 \le S\E^{-2S}/\sqrt\ell+C'\e R^2/\sqrt\ell
\]
and $x=\E^{-S}/\delta$, we get the upper bound
\[
 1+\e S\bigl(-(1-C/\sqrt\ell)x^2+
       x(\abs{\cos(\omega S)}+C/\sqrt\ell)\bigr)
       +C\e R^2/\sqrt\ell .
\]
For $x\ge3$ the expression in parentheses is nonpositive for large
$\ell$. For $0\le x\le3$ it is at most $p+C'/\sqrt\ell$ by
\eqref{eq:profile} with $u=S-\ell$, since $-x^2+x|\cos(\omega S)|$
is nonpositive when $u<0$. This proves \eqref{eq:gapgrowth}.
\end{proof}

\subsection{Summing over the projection times}\label{sec:sumgaps}
The factor $b_\e(R)$ in \eqref{eq:gapgrowth} may be large when a
gap contains a long interval with $j=1$. We use the exponential
decay of the weights in the expansion to sum over such gaps.

\begin{lemma}\label{lem:upper4}
In the $(Z,Y)$ coordinates both \eqref{eq:base4} and the exact
scaled system have transitions bounded in fast time by
\begin{equation}\label{eq:fullbound4}
 C\exp\left(\e\left(-g+p+C/\sqrt\ell\right)t\right)
\end{equation}
with $C$ independent of the signal, $t\ge0$ and all sufficiently
small $\e>0$.
\end{lemma}
\begin{proof}
We bound the weights of the ordered projection times and integrate
over the gaps. The resulting bound must have a uniform prefactor
so that we can restore the error in the scaled equations.

\step{Step 1. Weights of the projection times}
In the $Z$ equation of \eqref{eq:base4} we factor out
$\exp((\mathrm i-g\e+\e^2)t-hR)$. The remaining generator differs
from \eqref{eq:gapgen} by the term $h\mathcal J\mathcal H$ during
$j=1$. Let $\nu=\abs h$. The term with $n$ insertions has coefficient
$h^n$ and involves integration over their ordered times in the $j=1$
intervals. On the clock that counts only $j=1$ time, the domain
is the simplex $0<v_1<\cdots<v_n<R$. To bound the norm we take
absolute values of the complex weights and use
\[
 \abs{\E^{-hR}h^n}=\E^{-R}\nu^n
                  =\E^{(\nu-1)R}\E^{-\nu R}\nu^n .
\]
Here $\E^{-\nu R}\nu^n$ is the density of exactly $n$ ordered
points of a Poisson process of rate $\nu$ on $[0,R]$. We retain
$\E^{(\nu-1)R}$ outside the integral. Throughout this estimate
the switching signal is fixed.

\step{Step 2. Integration over gaps}
For $n\ge1$ the first and last gaps have only one endpoint at an
insertion. Their norms, including the outer $\mathcal H$ and
$\mathcal J$, are bounded by $C(1+\delta v)$ for a gap of length $v$
on this clock. For interior gaps we apply \eqref{eq:gapgrowth}.
The product of the exponential factors is at most
$\exp(\e p S+C\e t/\sqrt\ell)$ since $p>0$. We sum the remaining
factors with an additional discount $\exp(-aR)$, where
$a=C_1\e/\sqrt\ell$. Define the kernels on $[0,\infty)$ by
\begin{equation*}\tag{\theequation a}\label{eq:gapkernels}
 k(v)=\nu\E^{-(\nu+a)v} b_\e(v),\qquad
 l(v)=C\E^{-(\nu+a)v}(1+\delta v).
\end{equation*}
For sufficiently large fixed $C_1$ and small $\e$,
$\int_0^\infty k(v)\,dv\le1$. Indeed $\nu\E^{-(\nu+a)v}$ has
integral $\nu/(\nu+a)$ and the other terms contribute at most
$C_2\e/\sqrt\ell+O(\exp(-\delta^{-1/4}/2))$.

For $n\ge1$ there are $n-1$ interior gaps and two exterior ones.
For $n=0$ there is only the uncompressed transfer $B$.
Thus the sum of the discounted integrals is bounded by
\begin{equation}\label{eq:renew}
 l(R)+\nu\left(l*\sum_{n\ge0}k^{*n}*l\right)(R),
\end{equation}
where $*$ denotes convolution and $k^{*0}$ is unit mass at zero.
To bound this expression uniformly, interpret $k$ as the density
of independent successive waiting times, assigning any missing
mass to infinity. The renewal measure $\sum_{n\ge0} k^{*n}$ gives the
expected number of visits of the partial sums to each set. At
each visit to a unit interval, the probability of leaving on the
next step is at least $\int_1^2 k(v)\,dv$, bounded below uniformly
in $\e$. A geometric sum therefore bounds the expected number of
visits. Since $l*l$ decays uniformly exponentially, summation over
unit intervals bounds \eqref{eq:renew}.

\step{Step 3. The exact scaled system}
Restoring the discounts and scalar factors gives
\eqref{eq:fullbound4} for $Z$ since $\nu-1=O(\e^2)$. The $Y$ block
has rate $-\e$. The generator of the exact scaled system differs
from the block diagonal generator in \eqref{eq:base4} by
$O(\e\sqrt\delta)$ in operator norm (Section~\ref{sec:rescale}).
With the uniform prefactor in \eqref{eq:fullbound4}, variation of
constants and Gronwall's inequality increase the upper rate by at
most $C\e\sqrt\delta$.
\end{proof}

\subsection{A lower bound by periodic alternation}\label{sec:lower4}
We use a two-dwell period with $C_\sigma$ replaced by $\bar C$.
For fixed $\e>0$ we alternate the signs on an even number of equal
subintervals of each dwell. As this number increases, the period
map converges to that of the averaged system by the product formula,
since the generators are affine in $C_\sigma$. Thus by periodic
repetition and continuity of the spectral radius the averaged
periodic rate is a lower bound for $\ls$.

Take $u$ attaining $p=P(\omega\ell)$ and put
\[
 s=\ell+u,\qquad \tau=\log\ell,\qquad t=s+\tau,\qquad
 r=\E^{-\tau}=1/\ell .
\]
By Corollary~\ref{cor:minimum}, $0<r_*^2\le p\le\E^{-u}$, so
$u$ is uniformly bounded. We take $j=0$ for fast duration $s$,
then $j=1$ for fast duration $\tau$. Let $N$ on $\mathbb C^{14}$
map $e$ to $f$ by
$I_2$ with other blocks zero. Define
\[
 M=\E^{s(F+\delta N)},\qquad \zeta_0=\E^{(\mathrm i-g\e)t}.
\]
Here $F+\delta N$ is the generator in \eqref{eq:virtual} with
$\e$ replaced by $\delta$. Thus $\norm M\le1$ by \eqref{eq:driven}.

\begin{lemma}\label{lem:period4}
In the scaled coordinates the averaged period map is
\begin{equation}\label{eq:period4}
 \diag\bigl(\zeta_0(rI+(1-r)Q_\delta)M,\ B_2,\ \E^{-\e t}I\bigr)
     +O(\e),\qquad \norm{B_2}\le C\E^{-t}.
\end{equation}
\end{lemma}
\begin{proof}
Over the period of fast length $t$, both evolutions in
Lemma~\ref{lem:upper4} are uniformly bounded since $\e t\to0$.
This bound also holds after averaging the signs, by the product
approximation. The two averaged transfers differ by
$O(t\e\sqrt\delta)=o(\e)$ by variation of constants. We can
therefore work with \eqref{eq:base4}.

Since $\bar C=\diag(0,-1)$, the $Z$ equation splits into two
copies. In the first we remove the scalar factor $\zeta_0$ over
the period and denote the two dwell maps by $M_s$ and $L_\tau$,
in chronological order. The block of $M_s$ from $e$ to $f$ is $\delta$ times
\eqref{eq:integralanti} at $S=s$. Since $FN=NF$, omitting the
term containing $E$ leaves $\E^{s(hF+\delta N)}$. The omitted term
has norm at most $C\delta\E^{-(1-c_0\e)s}$ for a constant $c_0$.
For $\xi$ on the segment from $1$ to $h$, the derivative
$\partial_\xi\E^{s(\xi F+\delta N)}=sF\E^{s(\xi F+\delta N)}$
vanishes on the $x$ coordinates. On each of the coordinate pairs
$(a,b),(c,v),(e,f)$ of \eqref{eq:virtual}, the shear gives the
derivative bound
$Cs(1+s)\E^{-(1-c_0\e)s}$.
Since $\abs{h-1}=g\e$ and $\E^{-s}\le\delta$, we obtain
\[
 \norm{M_s-M}\le C\bigl(\e s(1+s)+\delta\bigr)
             \E^{-(1-c_0\e)s}=O(\e).
\]

The second dwell has generator $h(Q_\delta-I)+\delta T$ with
$T=(\mathrm i-1)\mathcal V$. Since $TQ_\delta=T^2=0$,
\begin{equation*}\tag{\theequation a}\label{eq:seconddwell}
 L_\tau=\E^{-h\tau}(I+\delta\tau T)+(1-\E^{-h\tau})Q_\delta
      +\delta\left(\int_0^\tau h w\E^{-h w}\,dw\right) Q_\delta T .
\end{equation*}
The integral is bounded and $\norm{T M_s}=O(\delta)$ since $T$
acts only on the decaying $e$ coordinates. Also
$\abs{\E^{-h\tau}-r}\le g\e\tau\E^{-\tau}$. Consequently
$L_\tau M_s=(rI+(1-r)Q_\delta)M+O(\e)$.
In the second copy we have an extra factor $\E^{-ht}$. After
removing it the first insertion matrix from $e$ to $f$ is
$V(D_0+(\mathrm i-1)I_2)$ and the second is $(\mathrm i-2)V$.
On the first dwell the insertion contributes at most
$C\delta s\E^{-(1-g\omega\e)s}$ by the estimate leading to
\eqref{eq:oneinsertion}. On the second, \eqref{eq:seconddwell}
still holds with $T=(\mathrm i-2)\mathcal V$. Both maps are
uniformly bounded, giving the asserted bound for $B_2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nojumps}]
Lemma~\ref{lem:upper4} gives the upper bound. For the lower bound
we locate an eigenvalue of \eqref{eq:period4} at scale $\e s$.
We must therefore control the error in the two-dimensional
compression on a smaller scale.

Write \eqref{eq:period4} as
\[
 B+\zeta_0(1-r)\widehat J\,\widehat H,\qquad
 B=B^0+O(\e),\qquad
 B^0=\diag(\zeta_0 rM,B_2,\E^{-\e t}I),
\]
where $\widehat J$ acts by $J$ into the first block and
$\widehat H$ acts on that block by $H_\delta M$. Put
$\mu=1+\e s\xi$ and $\zeta=\zeta_0\mu$. On the complex disk
$\abs{\xi-p}\le r_*^2/2$ the first two blocks of
$(\zeta I-B^0)^{-1}$ are bounded. The third is $O(1/(\e s))$
since $\abs{\zeta}\ge\E^{-g\e t}$ and $g<1$. Thus $\zeta I-B$ is
invertible by a Neumann series with ratio $O(1/s)$. On the first
diagonal block its inverse differs from the resolvent of $B^0$ by
only $O(\e)$, since both outer resolvents in the series are
bounded on that block.

Factoring out $\zeta I-B$ in the characteristic determinant leaves
the determinant of
\begin{align}
 I_2-\zeta_0(1-r)\widehat H(\zeta I-B)^{-1}\widehat J
 &= I_2-(1-r)\sum_{k\ge1}r^{k-1}\mu^{-k} H_\delta M^k J
      +O(\e). \label{eq:resolvent4}
\end{align}
From \eqref{eq:virtual} and the scaling,
\begin{align*}
 H_\delta M^k J
 &=(1-ks\E^{-2ks})I_2
       +\delta ks\E^{-ks}\cos(k\omega s)(E_{12}+E_{21}),\\
 H_\delta M J&=I_2+\e s D_*,\\
 D_*&=-\E^{-2u}I_2+\E^{-u}\cos(\omega s)(E_{12}+E_{21}).
\end{align*}
Since $\norm{H_\delta M^kJ-I_2}\le2k\e s$, the terms with $k\ge2$
after subtraction of $I_2$ inside the sum contribute $O(r\e s)$.
The scalar coefficient of $I_2$ in the part subtracted is
$(1-r)/(\mu-r)$. Thus \eqref{eq:resolvent4} divided by $\e s$ equals
\[
 \xi I_2-D_*+O(1/\ell)
\]
uniformly on the disk. The larger eigenvalue of $D_*$ is $p$ and
the smaller is negative. On the circle
$\abs{\xi-p}=\ell^{-1/2}$ the modulus of
$\det(\xi I_2-D_*)$ is at least $r_*^2/(2\sqrt\ell)$ for large
$\ell$, whereas the error in the determinant is $O(1/\ell)$.
By Rouch\'e's theorem the perturbed determinant has a zero inside.
The corresponding eigenvalue $\zeta$ gives
\[
 \ls\ge\frac{\log\abs{\zeta}}{\e t}
    =-g+\frac{s}{t}\left(p+O(\ell^{-1/2})\right)
    =-g+p+O(\ell^{-1/2}).\qedhere
\]
\end{proof}

\subsection{An explicit stability interval in phase}\label{sec:negative}
One period suffices for a lower bound. To prove a negative upper
bound we must control every signal. We give explicit conservative
estimates for a range of phases in Theorem~\ref{thm:nojumps}.

\begin{corollary}\label{cor:negative}
For Construction~\ref{con:four}, if $\ell=\log(1/\sqrt\e)\ge10^{16}$
and $\abs{\ell/8-(j+1/2)\pi}\le1/40$ for some integer $j$, then
$\ls\le-1/32$. In particular this holds for $\e=2^{-m}$ with
\[
 m=\left\lfloor\frac{16(j+1/2)\pi}{\log 2}+\frac12\right\rfloor,
 \qquad j\ge10^{15}.
\]
\end{corollary}
\begin{proof}
For the indicated powers the phase error from rounding is at most
$\log(2)/32<1/40$, and $\ell\ge 8(j+1/2)\pi-\log(2)/4$. We first
quantify the gap estimate, then use the phase restriction before
summing as in Lemmas~\ref{lem:gaps} and~\ref{lem:upper4}.

\step{Step 1. Constants for a single gap}
In \eqref{eq:beforebalance} one may use $C=10^3$ and $c=1$.
Indeed, \eqref{eq:Vchoice} gives $\norm V\le2$, hence $\norm E\le7$
in \eqref{eq:anti}. In \eqref{eq:integralanti} the term containing
$E$ has norm at most
$7\min(S,8)\E^{-(1-\e)S}$ by the integral and sine formulas.
In the first line of \eqref{eq:signinsertion} we can take
$C=8$. Indeed, writing
$C_\sigma=P_2 C_\sigma+(I-P_2)C_\sigma P_2$, we get the bounds
$2S$ by contractivity and $8\sqrt S$ by \eqref{eq:signenergy}
and Cauchy--Schwarz, since $\norm{C_\sigma}\le2$.
The second line of \eqref{eq:signinsertion} contributes at most
$2\E^{-(1-\e)S}$, so the insertion of $C_\sigma\otimes V$ costs
at most $16\min(S,\sqrt S)\E^{-(1-\e)S}$.
An insertion during $j=1$ contributes at most
$8R\min(S,1)\E^{-(1-\e)S}$, since the second component of
$\E^{h u D_0}e_1$ is bounded by $\min(u,1)\E^{-(1-\e)u}$.
These three estimates apply before multiplication by $\delta$.
Replacing $h$ by $1$ in the diagonal and the two leading
off-diagonal entries introduces an error of at most
\[
 10\e S(1+S)(\E^{-2S}+\delta\E^{-(1-\e)S})
\]
by differentiation, using $\abs h\le2$ and $\abs{h-1}=\e/8$.
This gives the stated constants. Also $\norm{T_{\sigma j}}\le14$
and $\norm{\E^{h S F}}\le3$ by the driven pairs in
\eqref{eq:virtual}. Thus \eqref{eq:oneinsertion} gives
$\norm B\le3+14\delta(S+R)\E^{-S/2}\le32(1+\delta R)$.

\step{Step 2. The phase restriction}
With $D=\E^{\ell/4}$ we claim
\begin{equation}\label{eq:costexplicit}
 \norm{\mathcal H B\mathcal J}\le
 \E^{0.08\e S}
 \left(1+10^9\e R^2/\ell+10^3\delta R\,{\bf1}_{\{R>D\}}\right).
\end{equation}
For $S=0$ use \eqref{eq:beforebalance} directly. For
$0<S\le\ell/2$, $R\le D$, the sum of the positive terms after
$1-S\E^{-2S}$ in \eqref{eq:beforebalance}, divided by $S\E^{-2S}$,
is at most
\[
 10^3\e(1+\ell)+10^4\E^{-\ell/4}<1,
\]
using $\delta\E^{(1+\e)S}\le2\E^{-\ell/2}$.
For larger $R$ we retain $10^3\delta R$ separately.

For $S\ge\ell/2$ put $L=S\E^{-2S}$ if $S\le\ell$, and
$L=\e S$ otherwise. The leading cosine term is at most
\[
 L\E^{-\abs{S-\ell}}\bigl(1/40+\abs{S-\ell}/8\bigr)<0.072 L
\]
by the phase hypothesis. The remaining errors independent of $R$
sum to less than $0.001 L$. Indeed their ratio to $L$ is at most
\[
 10^3\e(1+\ell)+
 2\cdot10^3\bigl(\e(1+\ell)+\sqrt{2/\ell}\bigr)
\]
using monotonicity of $(1+S)\E^{-(1-\e)S}$ for $S\ge\ell$.
For $\ell/2\le S\le\ell$ the term involving $R$ is at most
\[
 2000\delta R\E^{-S}
 \le \tfrac12 S\E^{-2S}+4\cdot10^6\e R^2/\ell .
\]
For $S\ge\ell$ it is at most
$2000\e R\le0.005\e S+2\cdot10^8\e R^2/\ell$.
Together these estimates give \eqref{eq:costexplicit}.

\step{Step 3. Integration and the scaled error}
In the kernels \eqref{eq:gapkernels} we take $a=\e/200$, use the
factor in parentheses in \eqref{eq:costexplicit} for $b_\e$ and
set $l(v)=100\E^{-(\nu+a)v}(1+\delta v)$. This bounds both exterior
gaps since $\norm{\mathcal H},\norm{\mathcal J}\le2$.
In $k$ the term $\nu\E^{-(\nu+a)v}$ has mass
$1-a/(\nu+a)\le1-\e/600$.
The remaining terms have total mass at most
\[
 2\cdot10^9\e/\ell+2000\delta(1+D)\E^{-D}<\e/600
\]
by $D\ge8\ell$. As $\int_1^2 k(v)\,dv\ge\E^{-6}$, the renewal
measure $\sum_{n\ge0} k^{*n}$ in \eqref{eq:renew} has mass at
most $\E^6<10^3$ on each unit interval.
Moreover
\[
 (l*l)(v)\le10^4 v(1+v)^2\E^{-v}\le10^7\E^{-v/2}.
\]
Using $\nu\le2$ and $\sum_{n\ge0}\E^{-n/2}<3$ gives the bound
$10^{11}$ in \eqref{eq:renew}. Restoring the scalar factors,
the fast-time rate of \eqref{eq:base4} is bounded above by
$(-g+0.08)\e+a+2\e^2$ with this prefactor.

Finally let $K'=\mathrm i g\e I+\delta I_2\otimes\mathcal V$,
$L'=(I+K')^{-1}$. The exact scaled generator minus the generator of
\eqref{eq:base4}, in order $(Z,Y)$, is
\[
 -\e\begin{pmatrix}L'K'&\sqrt\delta L'\\
             \delta^{-1/2}L'K'&L'-I\end{pmatrix}.
\]
Since $\norm{K'}\le3\delta$ and $\norm{L'}\le2$, this has norm at
most $20\e\sqrt\delta$. Variation of constants as in
Lemma~\ref{lem:upper4} yields
\[
 \ls\le-1/8+0.08+1/200+2\e+2\cdot10^{12}\sqrt\delta<-1/32 .
\]
\end{proof}
{}

\subsection{Undecidability without impulses}\label{sec:continuousdecision}
By alternating $C_+$ and $C_-$ for equal times as in
Sections~\ref{sec:four} and~\ref{sec:lower4}, we approximate the
flow for $\bar C=\diag(0,-1)$. We realize a discrete matrix
product on its neutral component. In \eqref{eq:six} the coefficient
of $D_{\sigma j}z$ in the slow equation is $\mathrm i I$ in place
of the matrix $K$ in \eqref{eq:continuousmodes}.

\begin{proof}[Proof of Theorem~\ref{thm:decision4}]
In \cite[proof of Theorem 6.2, Step 1, (6.4)--(6.5)]{Aligned},
two projections onto the diagonal alternate with a projection
onto the first summand to encode matrix products. Here we project
onto either of two graphs and then back onto the diagonal. For the
input $B_0,B_1$ of Lemma~\ref{lem:gate} define
\[
 Q_i(x,y)=(x,B_i x)\quad(i=0,1),\qquad Q_*(x,y)=(y,y).
\]
Since $Q_i Q_j=Q_i$ for $i,j\in\{0,1\}$ and $Q_*^2=Q_*$, we
can reduce a cyclic product to an alternating product or a single
projection without changing its nonzero eigenvalues. On the
diagonal each $Q_*Q_i$ acts by $B_i$. Hence some product of the
projections has spectral radius greater than one exactly when
some product of the $B_i$ does.

We use the six fast blocks and physical equations
\begin{equation}\label{eq:six}
 \begin{gathered}
 D_{\sigma j}=\mathrm i I+C_\sigma\otimes I+I_2\otimes(Q_j-I),
 \qquad j\in\{0,1,*\},\quad \sigma\in\{+,-\},\\
 \dot y=-y/2+\mathrm i D_{\sigma j}z,\qquad
 \e\dot w=D_{\sigma j}z,\qquad z=w+y .
 \end{gathered}
\end{equation}
As in Construction~\ref{con:four} the fast blocks are Hurwitz and
the real matrices are rational. Both slow exponents are $-1/2$.

\step{Case $\widehat\rho(B_0,B_1)>1$}
By \eqref{eq:discretebw} some input product has spectral radius
greater than one, so we can choose a projection product with this
property. Replacing each $Q_j$ by
$\E^{v(Q_j-I)}$ preserves the strict inequality for large enough $v$.
At $\e=0$ the mean $\bar C=\diag(0,-1)$ has a neutral first
component. As in Section~\ref{sec:lower4}, we fix the durations
and approximate the mean by finitely many alternations on each
dwell. At $\e=0$ the transfer of the resulting fixed word has
spectral radius greater than one. By continuity the spectral
radius still exceeds one by a fixed margin for all small $\e$.
Repetition gives $\ls\to+\infty$.

\step{Case $\widehat\rho(B_0,B_1)\le1$}
We take a maximal invariant flag for the real algebra generated
by the projections. All their products
are bounded on each block by \eqref{eq:trace}, since all products
have spectral radius at most one and we may use products for the
basis matrices. The corresponding flag, complexified and repeated
in each tensor component of $y,w$, is invariant in \eqref{eq:six}.
It suffices to bound rates on its diagonal blocks by
\eqref{eq:bw}. On one such block use
$Y=\e^{-1/2}(y-\e\mathrm i w)$ and $z$ in fast time.
Since $(1+\e\mathrm i)y=\sqrt\e\,Y+\e\mathrm i z$, the generator
differs by $O(\e^{3/2})$ from
\[
 Y'=-\e Y/2,\qquad
 z'=\bigl((\mathrm i-\e)I+
   (1+\mathrm i\e)(C_\sigma\otimes I+I_2\otimes(Q_j-I))\bigr)z .
\]
The tensor factor with $C_\sigma$ is bounded by $\E^{2\e^2 t}$
by the energy estimate of \eqref{eq:signenergy} with $g=1$ and
discount $2\e^2$. For the other tensor factor expand the evolution
by insertions of $(1+\mathrm i\e)Q_j$ after factoring out
$\E^{-(1+\mathrm i\e)t}$. Since projection products are bounded
by some $M$ on this block, the norm is at most
\[
 M\E^{-t}\sum_{k\ge0}\frac{(\abs{1+\mathrm i\e}t)^k}{k!}
   =M\E^{(\sqrt{1+\e^2}-1)t}.
\]
Thus the block diagonal evolution is bounded by $C\E^{-\e t/2}$
for small $\e$. Variation of constants for the error term gives
$\ls\le-1/2+O(\sqrt\e)$ in physical time. Lemma~\ref{lem:single}
gives the matching lower limit.

\step{(1)}
We take the direct sum of \eqref{eq:six} and the four modes of
Construction~\ref{con:four}, mapping the six labels onto the four
by a fixed surjection. Each component still admits every signal,
and both reductions have exponent $-1/2$. By Theorem~\ref{thm:nojumps},
the larger of the two exponents has an extended limit exactly when
$\widehat\rho(B_0,B_1)>1$.

\step{(2)}
For \eqref{eq:six} alone, $\lim_{\e\downarrow0}\ls=\lb=-1/2$
exactly when $\widehat\rho(B_0,B_1)\le1$.

\step{(3)}
For \eqref{eq:six}, eventual exponential stability holds exactly
when $\widehat\rho(B_0,B_1)\le1$.
\end{proof}
{}
\section{A single mode with arbitrary impulse times}\label{sec:timing}

In Appendix~\ref{sec:nojumps} we varied the flow while keeping
the state continuous. We now fix both the flow and the reset and
vary only the impulse times. As in Section~\ref{sec:setup}, a mark
triggers an impulse even when the label stays the same.

\begin{theorem}\label{thm:timing}
Consider \eqref{eq:original} with a single rational mode, $P_i=I$,
a Hurwitz fast block and an idempotent reset $R$ with $R\Pi_i=0$.
\begin{enumerate}
\item There is such a mode with $d=124$, $\ell_i=62$ and
$\lb=\lt=-1$ for which, with $\ell=\log(1/\sqrt\e)$,
\begin{equation}\label{eq:timing}
 \ls=-\tfrac18+P(\ell/8)+O(1/\ell).
\end{equation}
The supremum of periodic rates using at most two distinct spacings
between impulses also satisfies \eqref{eq:timing}. The spacings
can depend on $\e$ and the accuracy of approximation. With one
spacing the supremum is exactly $-1/8$ for $0<\e\le2^{-48}$.
\item With dimension allowed to vary, each of the following problems
is undecidable in this single-mode class under the indicated promise.
\begin{itemize}
\item Existence of the limit, given $\lb=\lt=-1/2$ and
$-1/2\le\lambda_-\le\lambda_+\le-1/4$.
\item Equality of the limit with $\lb$, given bounded $\Ss$,
$\lb=\lt=-1$ and $-1\le\lambda_*\le-3/4$.
\item Eventual exponential stability, given bounded $\Ss$,
$\lb=\lt=-1$ and $\lambda_*=0$, even when the alternative is
$\ls>0$ for all sufficiently small $\e>0$.
\end{itemize}
\end{enumerate}
\end{theorem}

We use two kinds of intervals. Subdivision into arbitrarily short
intervals recovers the auxiliary flow of Lemma~\ref{lem:realize}.
A dwell of fixed fast length $\tau=\log 3$ approximates the
projection. The upper bound must cover all intermediate lengths,
and the lower bound must account for the time spent on projections.

\subsection{Realizing a projection by a dwell}\label{sec:timerealization}

We use $B'_\e=F'+\e A'$ of size $k$ and $Q'=J'H'$ as in
Lemma~\ref{lem:realize}. Thus $\alpha(F')<1$ and $H'J'=I_l$,
where $l$ is the number of rows of $H'$. The following construction
uses two polynomials to weight the auxiliary flow and the projection.

\begin{construction}\label{con:timing}
Write
\begin{equation}\label{eq:weights}
 h(r)=\tfrac14 r(5-4r)(1-3r)^2=\sum_{j=1}^4 h_j r^j,\quad
 p(r)=\tfrac{27}4 r(1-r)^2=\sum_{j=1}^3 p_j r^j .
\end{equation}
Set $m=4k+3l$ and take block diagonal matrices $D,C$ of size $m$.
Their first four pairs of diagonal blocks are
$(F'-jI_k,A')$ for $1\le j\le4$, and the last three are
$(-jI_l,-I_l)$ for $1\le j\le3$. Let
\[
 \begin{aligned}
 J_0 v&=(v,v,v,v,H'v,H'v,H'v),\\
 H_0(x_1,\ldots,x_4,z_1,z_2,z_3)
       &=\sum_{j=1}^4 h_j x_j+\sum_{j=1}^3 p_j J' z_j .
 \end{aligned}
\]
On $y,w\in\R^m$ use the flow and reset
\begin{equation}\label{eq:timedmode}
 \begin{gathered}
 \dot y=-y+C(y+w),\qquad \e\dot w=D(y+w),\\
 R(y,w)=(0,J_0 H_0(y+w)).
 \end{gathered}
\end{equation}
\end{construction}

Since $h(1)=1$, $p(1)=0$, we have $H_0J_0=I_k$ and $R^2=R$.
The fast block $D$ is Hurwitz. On $w=-y$ the slow generator is $-I_m$
and the reset vanishes, so $\lb=\lt=-1$. Rational auxiliary data
give rational matrices.

Let $T_\e(s)$ denote the transfer from one mark to the next in
the coordinates $(0,J_0v)$ of $\im R$. In fast time the equations
for $y$ and $y+w$ are \eqref{eq:feed} with decay coefficient one.
Fix $0<\nu<1$ and write $r=\E^{-s}$. By Lemma~\ref{lem:leak},
for all sufficiently small $\e>0$ and every $s\ge0$ we have
\begin{equation}\label{eq:timetransfer}
 \begin{aligned}
 T_\e(s)&=h(r)\E^{s B'_\e}+p(r)\E^{-\e s}Q'+\Delta_\e(s),\\
 \norm{\Delta_\e(s)}&\le K\e^2\E^{-\nu\e s}\min(s^2,1).
 \end{aligned}
\end{equation}
Here $K$ is independent of $s,\e$. The two leading terms equal
$H_0\E^{s(D+\e C)}J_0$.
For $0\le r\le1$ both weights are nonnegative and
\[
 1-h(r)-p(r)=(1-r)^2(1-3r)^2 .
\]
At $\e=0$ the error vanishes. If the auxiliary products of
$\E^{sF'}$ and $Q'$ are bounded, so are products of $T_0(s)$,
by expansion with nonnegative coefficients of sum at most one.
The first fast flow is uniformly bounded and its reset maps into
$\im R$. Thus $\Ss$ is bounded in this case.

\subsection{The cost of the additional intervals}\label{sec:timecost}

The unused weight in \eqref{eq:timetransfer} vanishes at $s=\tau$,
so we use the factor $\E^{-\e s}$ to control the error. We also
need to know how many such dwells we can insert in a period without
losing the lower bound.
\begin{lemma}\label{lem:timing}
For Construction~\ref{con:timing} assume the auxiliary product
bound \eqref{eq:auxbound} with $L_\e=o(\e^{-1})$ and fix $\nu$
as in that bound.
Then for all sufficiently small $\e$,
\begin{equation}\label{eq:timeupper}
 \alpha(B'_\e)/\e\le\ls\le b_\e .
\end{equation}
Let $X_\e$ be any product of auxiliary flows and $n_\e$ copies of
$Q'$, with total physical flow time $t_\e$. Suppose
$n_\e\e\to0$ and $\max(b_\e,0)t_\e=O(1)$.
If $Y_\e$ is obtained by replacing each $Q'$ by $T_\e(\tau)$, then
\begin{equation}\label{eq:timelower}
 \begin{gathered}
 \rho(Y_\e)=\rho(X_\e)+o(1),\\
 \ls\ge\frac{\log\rho(Y_\e)}{t_\e+n_\e\e\tau}
           \qquad\text{when }t_\e+n_\e\e\tau>0.
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
We bound arbitrary products and approximate the auxiliary flows
by subdivision. To control the cost of replacing the projections
we then compare characteristic polynomials.

\step{Step 1. Upper bound}
We use the norm $N_\e$ defined by the supremum over discounted
auxiliary products in Lemma~\ref{lem:realize}. Thus
$\abs v\le N_\e(v)\le L_\e\abs v$. For the leading terms in
\eqref{eq:timetransfer}, the operator norm after discounting at
$b_\e\ge-\nu$ is at most $h(r)+p(r)\E^{-(1-\nu)\e s}$.
The difference from one is at least
\begin{equation*}\tag{\theequation a}\label{eq:timingslack}
 (1-r)^2(1-3r)^2+p(r)(1-\E^{-(1-\nu)\e s})
 \ \ge\ c\e\min(s^2,1)
\end{equation*}
for $0<\e\le1$ with $c>0$ independent of $s,\e$. Indeed,
$1-\E^{-v}\ge(1-\E^{-1})\min(v,1)$ for $v\ge0$ and
$(1-3r)^2+p(r)\ge1$ by \eqref{eq:weights}.
The discounted error is at most $K L_\e\e^2\min(s^2,1)$.
Hence $\norm{T_\e(s)}_{N_\e}\le\E^{b_\e\e s}$.
All nonzero eigenvalues of completed words occur on $\im R$.
The individual spectral abscissa tends to $-1$, which proves
the upper bound by \eqref{eq:bw}.

\step{Step 2. Rates of the approximating products}
Since $h'(1)=p'(1)=0$, \eqref{eq:timetransfer} gives
$T_\e(0)=I$ and $T_\e'(0)=B'_\e$. Therefore
$T_\e(s/j)^j\to\E^{sB'_\e}$ for fixed $\e,s$ as $j\to\infty$.
Thus we can realize or approximate each factor in $Y_\e$ on
$\im R$ at the indicated duration. Repeating the finite
approximations before passing to the limit gives the rate bound
in \eqref{eq:timelower}. A single auxiliary flow gives the lower
bound in \eqref{eq:timeupper}.

\step{Step 3. Comparison of spectral radii}
At $r=1/3$ the weights are $0,1$. Thus
$\norm{T_\e(\tau)-Q'}_{N_\e}\le 1-\E^{-\e\tau}+O(L_\e\e^2)
=O(\e)$. Each inserted factor has norm at most $1+O(\e)$ in
$N_\e$. Every intervening flow product is bounded at rate
$b_\e$. Telescoping therefore gives
\[
 \norm{Y_\e-X_\e}_{N_\e}\le
 K' n_\e\e\,\E^{\max(b_\e,0)t_\e+K'n_\e\e}=O(n_\e\e).
\]
Both products have bounded $N_\e$-norm. To avoid comparing $N_\e$ with
a fixed norm, we use traces. For $1\le j\le k$,
$\abs{\tr(Y_\e^j-X_\e^j)}\le k\norm{Y_\e^j-X_\e^j}_{N_\e}
=O(n_\e\e)$. By Newton's identities the characteristic coefficients
are bounded and differ by $O(n_\e\e)$. On compact sets of
coefficients the largest root modulus is uniformly continuous.
This proves the spectral assertion in \eqref{eq:timelower}.
\end{proof}

\subsection{Oscillation and decision problems}\label{sec:timeapplications}

To use \eqref{eq:timelower} for oscillation, we first repeat the
auxiliary period until its total physical duration is close to one.

\begin{proof}[Proof of Theorem~\ref{thm:timing}]
\step{(1)}
We apply Construction~\ref{con:timing} to $B_\e,J,H$ from
Section~\ref{sec:virtual}. Here $k=14$, $l=2$ and $m=62$.
Lemma~\ref{lem:virtualnorm} gives \eqref{eq:auxbound} with
$b_\e=q(\e)$ and $L_\e=3\e^{-1/2}$. Hence $\ls\le q(\e)$.
The logarithm estimate \eqref{eq:logcomparison} in the proof of
Theorem~\ref{thm:osc} gives $q(\e)\le-g+P(\ell/8)$.

By \eqref{eq:timeupper}, $-g=\alpha(B_\e)/\e\le\ls\le q(\e)\le1/4-g$
for small $\e$. Hence $\theta(0)=0$ by \eqref{eq:scaledlimit}.
At $\e=0$, since $h'(1)=p'(1)=0$ in \eqref{eq:weights},
\eqref{eq:timetransfer} gives $T_0(S/j)^j\to\E^{SF}$ for every
$S>0$. The limiting spectral radius is one, so $0\le\chi\le\theta(0)=0$.

\step{Uniform constants}
For the equal-spacing bound and Proposition~\ref{prop:timefinite}
we need explicit estimates for $0<\e\le2^{-48}$. Here
$\norm C\le9/8$ and $\norm{\E^{s(D+\e C)}}\le\E^{-s}$, so
we can use the flow estimates for \eqref{eq:feed} in the proof
of Proposition~\ref{prop:exactq}. The physical spectral abscissa is
at most $-1/2$. With $\nu=1/2$ the error coefficient for $z=y+w$
is $81$ before composition with $J_0$ and $H_0$. Since
$\norm{J_0}^2\le4+3\cdot3=13$ and
$\norm{H_0}^2\le\sum h_j^2+3\sum p_j^2<36^2$, we may take
\begin{equation*}\tag{\theequation b}\label{eq:timingconstant}
 K=2^{14}>81\norm{J_0}\norm{H_0}
 \quad\text{in \eqref{eq:timetransfer} for }0<\e\le2^{-48}.
\end{equation*}
In the norm of
Lemma~\ref{lem:virtualnorm} the discounted error at any rate
$b\ge-1/2$ is at most
\[
 3\cdot2^{14}\e^{3/2}\min(s^2,1)
 \le(\e/64)\min(s^2,1).
\]
Since $(1-\E^{-1})^2$ and $(1-\E^{-1})/2$ both exceed $1/4$,
we may take $c=1/4$ in \eqref{eq:timingslack} for $\nu=1/2$.
Hence $\ls\le q(\e)$ throughout this range.

\step{At most two spacings}
For $\phi=\ell/8$ choose a maximizer $u$ for $P(\phi)$. It is
bounded since $\E^{-u}\ge P(\phi)\ge r_*^2>0$ by
Corollary~\ref{cor:minimum}. Set $s=\ell+u$, $t=\e s$ and
$n=\lfloor 1/t\rfloor$. In Lemma~\ref{lem:timing} take
$X_\e=(Q\E^{sB_\e})^n$, so $n_\e=n$, $nt=1+O(t)$ and
$n\e=O(1/\ell)$. By \eqref{eq:compressed} the nonzero eigenvalues are
\[
 \mu_\pm=\left[\E^{-gt}
 \left(1+t(-\E^{-2u}\pm\E^{-u}\abs{\cos(\phi+u/8)})\right)\right]^n .
\]
In particular $\mu_+=\exp(-g+P(\phi)+O(t))$,
$0<\mu_-\le\exp(-g+O(t))$, and $\mu_+$ stays a fixed positive
distance from both $\mu_-$ and zero.

By the proof of Lemma~\ref{lem:timing}, the characteristic
coefficients of $Y_\e$ differ from those of $X_\e$ by $O(1/\ell)$.
For fixed $A>0$, $x=\mu_+-A/\ell$ and sufficiently large $\ell$,
\[
 x^{k-2}(x-\mu_-)(x-\mu_+)\le-c A/\ell
\]
with $c>0$ independent of $A$. The coefficient error contributes
at most $C/\ell$, also with $C$ independent of $A$, since $x$
stays in a fixed bounded interval. For $A>C/c$ the monic
characteristic polynomial of $Y_\e$ is negative at $x$, so it
has a real root greater than $x$. The denominator in \eqref{eq:timelower}
is $n(t+\e\tau)=1+O(1/\ell)$. Hence $\ls\ge-g+P(\phi)-O(1/\ell)$,
which proves \eqref{eq:timing}. We may use the same subdivision
into equal parts for every interval of length $s$. The only other
fast duration is $\tau$.

\step{Equal spacings}
We show that $\rho(T_\e(s))\le\E^{-g\e s}$ for every $s>0$
and $0<\e\le2^{-48}$. Put $V_\e(s)=\E^{s(B_\e+g\e I)}$
and $r=\E^{-s}$. By \eqref{eq:timetransfer} with $\nu=1/2$,
\begin{equation}\label{eq:equalspacing}
 \E^{g\e s}T_\e(s)
 =h(r)V_\e(s)+p(r)\E^{-(1-g)\e s}Q
    +\E^{g\e s}\Delta_\e(s)
\end{equation}
with $\E^{g\e s}\norm{\Delta_\e(s)}\le2^{14}\e^2\min(s^2,1)$.

For small $s$ write the auxiliary state as $(x,z)$, with $z$ the
six pairs other than $x$ in \eqref{eq:virtual}. The $x$ component
of $Q(x,z)$ is $x+Lz$ with $\norm L\le2$.
The matrix $V_\e(s)$ is block diagonal with identity on $x$ and
norm at most $\E^{-s/2}$ on $z$. Indeed the symmetric part on
each driven pair is at most $-I/2$ for $\e\le1$.
On the unit ball of $\max(\abs x,32\abs z)$, the two components
$(x',z')$ of the image under \eqref{eq:equalspacing} satisfy
\[
 \begin{aligned}
 \abs{x'}&\le h(r)+p(r)+p(r)/16+2^{15}\e^2 s^2,\\
 32\abs{z'}&\le h(r)\E^{-s/2}+32\cdot6p(r)+2^{20}\e^2 s^2,
 \end{aligned}
\]
since $\norm Q\le3$ and $\abs{(x,z)}\le2$. For
$0<s\le\eta=2^{-13}$ we have $p(r)\le7s^2$,
$1-h(r)-p(r)\ge3s^2/4$ and $\E^{-s/2}\le1-s/4$.
Thus both right sides are at most one.

For $s\ge\eta$ use $N_\e$ from Lemma~\ref{lem:virtualnorm}.
Since $q(\e)+g\le1/4$, the operator norm in \eqref{eq:equalspacing}
is at most
\[
 h(r)\E^{\e s/4}+p(r)\E^{-7\e s/8}+\e/64 .
\]
If $\abs{1-3r}\ge1/8$ then $1-h(r)-p(r)\ge\eta^2/256$
and $h(r)(\E^{\e s/4}-1)\le5\e s\E^{-3s/4}/4\le2\e$.
If $\abs{1-3r}<1/8$ then $1/2<s<2$, $h(r)\le1/16$ and
$p(r)\ge3/4$. Hence
\[
 h(r)(\E^{\e s/4}-1)-p(r)(1-\E^{-7\e s/8})
 \le \e s\bigl(h(r)/2-7p(r)/16\bigr)\le-\e s/4.
\]
In both cases the norm is at most one. Since
$T_\e(s)=I+s(B_\e+o(1))$ as $s\downarrow0$ for fixed $\e$,
$\log\rho(T_\e(s))/(\e s)\to\alpha(B_\e)/\e=-g$. This gives
the exact supremum.

\step{(2)}
We apply Construction~\ref{con:timing} to the three compressions
in Theorem~\ref{thm:boundeddecision}. Let $r=\widehat\rho(B_0,B_1)$.
For \eqref{eq:equalityprojection} and \eqref{eq:zeroprojection}
the unperturbed auxiliary products are bounded, so $\Ss$ is bounded
as well. When $r\le1$ in these two cases, we repeat the input flag
in every copy of $\R^n$. This gives a flag in each of the four
auxiliary and three compressed summands of both $y$ and $w$.
The maps $J',H'$ take corresponding subspaces into one another.
Hence $D,C,J_0,H_0$ preserve the resulting flags.

We use the following physical rates and prefactors in
\eqref{eq:auxbound} from the proof of Theorem~\ref{thm:boundeddecision}.
Each block estimate refers to the repeated flag.
\[
 \begin{array}{ccll}
 \text{Compression}&\text{Space}&b_\e&L_\e\\
 \hline
 \eqref{eq:combination}&\text{whole}&q(\e)+\gamma-5/8+\eta
                                &O_\eta(\e^{-1/2})\\
 \eqref{eq:equalityprojection}&\text{whole}&-3/4&O(1)\\
 &\text{block }(r\le1)&b>-1&O_b(1)\\
 \eqref{eq:zeroprojection}&\text{whole}&K\e&O(1)\\
 &\text{block }(r\le1)&-\delta\e^2&O(1)
 \end{array}
\]
Here $\eta>0$ and $b>-1$ are arbitrary fixed choices. In the last
two rows $K$ and $\delta$ are the constants of part (3) of that
proof. We use the rate from \eqref{eq:zeromargin} without a fixed
increase. In every row $L_\e=o(\e^{-1})$, as \eqref{eq:timeupper}
requires.

For the lower bounds we use $x_i$ from \eqref{eq:pick}.
Since $Q'=J'H'$, a product of compressions has the same nonzero
eigenvalues as the product $X_\e$ with a projection after each
flow, by cyclic permutation. In Lemma~\ref{lem:timing} the
replacement $Y_\e$ takes time $t_\e+n_\e\e\tau$, where $\tau=\log3$.

\step{Existence}
For \eqref{eq:combination} we keep the slow scalar of rate $-1/2$
and reset it to zero. The reset remains idempotent and
\eqref{eq:combinationupper} still holds. Along a sequence with
$\ell/8\to\phi$ modulo $\pi$, choose $u$ attaining $P(\phi)$.
For each fixed word of positive duration in \eqref{eq:gatematrix},
we use powers of $C'_\e(\ell+u)$ for the flow intervals and fixed
fast lengths $s_i=-\tfrac12\log x_i$ for the resets, as in the proof
of Theorem~\ref{thm:boundeddecision}(1).
Then $n_\e=O(1/(\e\ell))$, so $n_\e\e\tau=O(1/\ell)$.
The physical flow time $t_\e$ tends to the duration of the word
and $b_\e$ stays bounded. By \eqref{eq:timelower} we retain every
positive limiting spectral radius used for the lower bound.
Thus \eqref{eq:truncatedphase}
holds with $\gamma$ from \eqref{eq:gammagate}, giving
$\lambda_-=-1/2$ and $\lambda_+=-1/2+\max(0,\gamma)$.
The limit exists exactly when $r\le1$.

\step{Equality}
For \eqref{eq:equalityprojection}, \eqref{eq:timeupper} and
Theorem~\ref{thm:summary} give $-1=\lb\le\lambda_*\le-3/4$.
When $r\le1$ we let $b\downarrow-1$ in the block bounds to obtain
$\lambda_*=-1$.

For $r>1$, fix a product $B$ of the $B_i$ with $\rho(B)>1$.
For each factor $B_i$ take the fixed physical duration
$t_i=-c^{-1}\log x_i$. Both $t_\e$ and $n_\e$ are fixed.
By \eqref{eq:equalityprojection} and \eqref{eq:timelower},
$\E^{t_\e+n_\e\e\tau}\rho(Y_\e)\to\rho(B)>1$.
Hence $\lambda_*>-1$ for $r>1$, and equality with $\lb$
holds exactly when $r\le1$.

\step{Strict signs}
For \eqref{eq:zeroprojection}, \eqref{eq:timeupper} gives
$-\alpha_1/\e\le\ls\le K\e$ with $\alpha_1$ from
\eqref{eq:filterroots}. Thus $\lambda_*=0$. When $r\le1$
the block bounds give $\ls\le-\delta\e^2$ for small $\e$.

For $r>1$ we use the same input product $B$ with fast durations
$s_i=-\e^{-2}\log x_i$. The count $n_\e$ stays fixed and
$t_\e=T/\e$, where $T>0$ is the sum of $-\log x_i$ over the
factors. Since $b_\e=K\e$, we have $b_\e t_\e=KT$.
By \eqref{eq:filterselect} and \eqref{eq:timelower},
$\rho(Y_\e)\to\rho(B)>1$. Hence $\ls\ge c'\e$
for some $c'>0$. Thus eventual exponential stability holds exactly
when $r\le1$.
\end{proof}

If we allow $P_i\ne I$, we can diagonalize the reset. Choose a
rational basis matrix $S$ adapted to $\im R\oplus\ker R$. In
$X=S\widehat X$ the new data are $P_i=S$, $\Lambda_i S$ and
$S^{-1}RS=\diag(I,0)$, with $\ls$, $\lb$ and $\lt$ unchanged.

\subsection{A finite period with two spacings}\label{sec:timewitness}

For the mode of Theorem~\ref{thm:timing}(1), constant spacings
give negative rates throughout $0<\e\le2^{-48}$. Two distinct
spacings suffice for a positive rate at one parameter in this range.
\begin{proposition}\label{prop:timefinite}
At $\e=2^{-70}$ let $s=36\log2$ and $n=2^{140}$.
The period consisting of $n$ fast lengths $s/n$ followed by
one fast length $\tau=\log3$ has physical rate greater than $0.07$.
At $\e=2^{-109}$ we have $\ls<-1/16$.
\end{proposition}
\begin{proof}
\step{Two spacings at $\e=2^{-70}$}
Put
\[
 Y=T_\e(\tau)T_\e(s/n)^n,\qquad
 Y_0=\E^{-\e\tau} Q\E^{sB_\e},\qquad z=\E^{0.07\e(s+\tau)} .
\]
We compare the two characteristic polynomials at $z$. For
$v=s/n$ we have $1-h(\E^{-v})\le11v^2$ and $p(\E^{-v})\le7v^2$
by \eqref{eq:weights}. In \eqref{eq:timetransfer} we use
$K=2^{14}$ from \eqref{eq:timingconstant}. Since $\norm Q\le3$,
\[
 \norm{T_\e(v)-\E^{vB_\e}}\le
 (11+7\cdot3+2^{14}\e^2)v^2\le33v^2 .
\]
By \eqref{eq:driven} the flow is contractive, so
\[
 \norm{T_\e(v)^n-\E^{sB_\e}}
 \le(1+33v^2)^n-1\le66s^2/n .
\]
At $\tau$ the error relative to $\E^{-\e\tau} Q$ is at most
$2^{14}\e^2$. Thus $\norm{Y-Y_0}\le2^{20}\e^2$ since
$1/n=\e^2$ and $s<25$.

Write $Y_0=JL$ where $L=\E^{-\e\tau} H\E^{sB_\e}$. The
eigenvalues of $LJ$ are, by \eqref{eq:compressed},
\[
 \mu_\pm=\E^{-\e(\tau+gs)}
       \left(1+\e s\left(-\tfrac14\pm\tfrac12\abs{\cos(s/8)}\right)\right).
\]
Then $\mu_-<1-\e$ and $\mu_+>z+\e/8$. Indeed
$24.9<s<25$, $\tau<1.1$ and $\abs{s/8-\pi}<1/32$, so
\[
 \mu_+-z\ge \e\left(
  24.9(1/4-1/4096)-1.1-25/8-0.07\cdot26.1\right)-32\e^2>\e/8
\]
by $1-a\le\E^{-a}$ and $\E^a\le1+a+a^2$ for $0\le a\le1$.
The matrix $LJ$ is symmetric after conjugation by
$\diag(\sqrt\e,1)$. Hence
\[
 \norm{(zI-Y_0)^{-1}}
 =z^{-1}\norm{I+J(zI-LJ)^{-1}L}
 \le 1+24\e^{-3/2}.
\]
Multiplying this bound by $2^{20}\e^2$ gives a number less than
one. Along the segment from $Y_0$ to $Y$ the determinant at $z$
therefore retains the negative sign of $z^{12}(z-\mu_-)(z-\mu_+)$.
Thus $Y$ has a real eigenvalue greater than $z$.

\step{All signals at $\e=2^{-109}$}
The bounds $0.6931<\log2<0.6932$ and $3.1415<\pi<3.1416$
give $\abs{109\log(2)/16-3\pi/2}<1/64$.
The uniform bound $\ls\le q(\e)$ proved using
\eqref{eq:timingconstant} and \eqref{eq:timingslack} applies here.
As in Corollary~\ref{cor:minimum} we obtain
$\ls+1/8\le1/64+1/(8\E)<1/16$.
\end{proof}
{}
\section*{Use of AI}
OpenAI's ChatGPT and Codex (GPT-6.3 Astra) were used to assist in developing mathematical arguments, preparing and revising the manuscript, checking portions of the proofs, and preparing reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.

{}
\end{document}